\documentclass[11pt,reqno,a4paper,twoside]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage[a4paper,textwidth=444.6pt,textheight=633pt,
            inner=61.22pt,top=88pt,headheight=12pt,headsep=14pt]{geometry}
\usepackage{xcolor}
\definecolor{paperblue}{RGB}{20,58,142}
\usepackage[unicode,bookmarksnumbered,bookmarksdepth=3,colorlinks=true,
            linkcolor=paperblue,citecolor=paperblue,urlcolor=paperblue,
            linktoc=all]{hyperref}
\hypersetup{
  pdftitle={Holomorphic embeddings into the unit ball and curvature pinching on K\"ahler manifolds},
  pdfauthor={Jiwei Dai, Wenshuai Jiang, Gang Liu, Yincheng Yi},
  pdfsubject={Negative sectional curvature, bounded holomorphic functions and holomorphic embeddings}
}

\makeatletter
\def\@setauthors{\par\vskip 11pt\begingroup\centering\small\authors\par\endgroup}
\def\ps@paper{\ps@empty
  \def\@evenhead{\normalfont\scriptsize\thepage\hfil
    Holomorphic embeddings into the unit ball\hfil\phantom{\thepage}}%
  \def\@oddhead{\normalfont\scriptsize\phantom{\thepage}\hfil
    Curvature pinching on K\"ahler manifolds\hfil\thepage}}
\def\l@section{\@tocline{1}{1pt}{0pt}{0pt}{}}
\def\l@subsection{\@tocline{2}{0pt}{1.3em}{0pt}{}}
\renewcommand{\tocsection}[3]{\@ifnotempty{#2}{\ignorespaces#1 #2.\enspace}#3}

\newcommand{\appendixformat}{%
  \appendix
  \renewcommand{\thesection}{\Roman{section}}%
  \renewcommand{\theHsection}{\Roman{section}}%
  \renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
    {.7\linespacing \@plus .3\linespacing}{.35\linespacing}{\normalfont\bfseries}}%
  \renewcommand{\subsubsection}{\@startsection{subsubsection}{3}{\z@}%
    {.5\linespacing \@plus .3\linespacing}{-.5em}{\normalfont\itshape}}}
\makeatother
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\newcommand{\B}{\mathbb B}
\newcommand{\D}{\mathbb D}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\ii}{\mathrm i}
\newcommand{\db}{\bar\partial}
\newcommand{\LL}{\mathcal L}
\newcommand{\HH}{\mathcal H}
\newcommand{\VV}{\mathcal V}
\newcommand{\NN}{\mathcal N}
\newcommand{\eps}{\varepsilon}
\newcommand{\id}{\mathrm{id}}
\newcommand{\st}{\mathrm{st}}
\newcommand{\ang}[1]{\langle #1\rangle}
\DeclareMathOperator{\Ric}{Ric}
\DeclareMathOperator{\Rm}{Rm}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Vol}{Vol}
\DeclareMathOperator{\sech}{sech}
\DeclareMathOperator{\Dom}{Dom}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\dist}{dist}

\newcommand{\bibdoi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\archive}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\contact}[2]{\par\noindent\makebox[8.1em][l]{\textit{#1}}%
  \href{mailto:#2}{\texttt{#2}}\par}

\title[Holomorphic embeddings into the unit ball]{Holomorphic embeddings into the unit ball\\
  and curvature pinching on K\"ahler manifolds}
\author{Jiwei Dai, Wenshuai Jiang, Gang Liu, and Yincheng Yi}
\date{}

\begin{document}
\pagestyle{paper}
\begin{abstract}
Given $n\ge 2$ and $0<\eta<1$, we prove that a complete simply connected K\"ahler
$n$-manifold with sectional curvatures in $[-4-\delta,-1]$, for
$\delta=\delta(n,\eta)>0$ sufficiently small, admits a holomorphic embedding
into the unit ball. The embedding can send any prescribed point to the origin
with image containing the concentric ball of radius $1-\eta$. In every
dimension $n\ge2$ we also construct examples with only constant bounded
holomorphic functions and with two strictly negative sectional curvature bounds
independent of $n$. For all large $n$ such examples exist with curvatures
in $[-4-C(\log\log n)/\log n,-1]$. Thus the dependence on $n$ is necessary
even for the existence of one nonconstant bounded holomorphic function.
\end{abstract}
\maketitle
\thispagestyle{plain}
\pdfbookmark[1]{Contents}{contents}
\begingroup
  \small\hypersetup{linkcolor=black}
  \tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{sec:1}

Let $(M,g)$ be a complete simply connected Riemannian manifold of dimension at least two.
Suppose that for some $0<a\le b<\infty$,
\begin{equation}\label{eq:1.1}
  -b\le K_g(\Pi)\le -a
\end{equation}
for every real two-plane $\Pi$. In 1983, Anderson~\cite{ref1} and Sullivan~\cite{ref9}
independently solved the Dirichlet problem at infinity. Every continuous function on the
sphere at infinity has a bounded harmonic extension to $M$. In particular, $M$ admits
nonconstant bounded harmonic functions.

If $M$ is K\"ahler, must it also admit a nonconstant bounded holomorphic function?

Yau~\cite[Problem~38, p.~678]{ref13} asked this question in 1982 for a complete simply
connected K\"ahler manifold $(X^n,J,g)$ assuming only $K_g\le-1$. He also asked for a
branched immersion onto a bounded domain, which would supply such a function by coordinate
projection.

OpenAI~\cite[Theorem~1.1]{ref7} gave a counterexample to both questions. For some large $m$,
their domain $T\subset\C^m$ is diffeomorphic to $\R^{2m}$ and carries a complete K\"ahler
metric with $K\le -1$ and $\inf K=-\infty$. All bounded holomorphic functions on $T$ are
constant.

The threefold of OpenAI~\cite[Theorem~1.1]{ref6} satisfies \eqref{eq:1.1} and has two
independent bounded holomorphic functions. Every bounded holomorphic map to $\C^3$ has a
critical point. This rules out a biholomorphism onto a bounded domain but does not preclude
branching.

In complex dimension one, uniformization and the Ahlfors--Schwarz lemma give the unit disk.
For $n\ge 2$ the optimal pinching ratio $a/b=1/4$ is attained by complex hyperbolic
space~\cite{ref4}.

Our results are as follows. In each fixed dimension $n\ge 2$, we answer both of Yau's
questions affirmatively if $a/b$ is sufficiently close to $1/4$. Under \eqref{eq:1.1}
alone, we construct examples in every such dimension with no nonconstant bounded holomorphic
function. Their pinching ratios can approach $1/4$ as $n\to\infty$. Write $\B^n$ for the
unit ball in $\C^n$.

\pdfbookmark[2]{Theorem A. Holomorphic embedding into the unit ball}{result-A}
\begin{mainthm}[Main theorem]\label{thm:A}
Given $n\ge 2$ and $0<\eta<1$, there is a $\delta=\delta(n,\eta)>0$ with the following
property. Let $(X^n,J,g_{\rm in})$ be a complete simply connected K\"ahler manifold
satisfying \eqref{eq:1.1} with $b/a\le 4+\delta$. For every $o\in X$ there is a holomorphic
embedding $F:X\to\B^n$ such that
\begin{equation}\label{eq:1.2}
 F(o)=0,\qquad (1-\eta)\B^n\subset F(X)\subset\B^n.
\end{equation}
In particular, $F$ is injective and $\rank_{\C}dF=n$ everywhere.
\end{mainthm}

The components of $F$ give global bounded holomorphic coordinates.

The squeezing function $s_X(o)$ is the supremum of $r$ for which a holomorphic embedding
$F:X\to\B^n$ satisfies $F(o)=0$ and $r\B^n\subset F(X)$, or zero if none exists.
Theorem~\ref{thm:A} gives
\[
 \inf_{o\in X}s_X(o)\ge 1-\eta\qquad\text{if}\qquad b/a\le 4+\delta(n,\eta).
\]

Write $H^\infty(X)$ for the algebra of bounded holomorphic functions on $X$.

\pdfbookmark[2]{Theorem B. Examples in every dimension}{result-B}
\begin{mainthm}\label{thm:B}
There are constants $0<a_*\le b_*<\infty$ such that for every integer $n\ge2$ there is
a complete K\"ahler manifold $(X_n,J_n,g_n)$ diffeomorphic to the open real $2n$-ball
satisfying
\[
 -b_*\le K_{g_n}(\Pi)\le -a_*\quad\text{for every real two-plane }\Pi,
 \qquad H^\infty(X_n)=\C.
\]
\end{mainthm}

Here $K_{a_*g_n}=K_{g_n}/a_*\le -1$. Can a single $\delta>0$ in Theorem~\ref{thm:A}
guarantee $H^\infty(X)\ne\C$ in every dimension?

\newpage
\pdfbookmark[2]{Theorem C. Dependence on the dimension}{result-C}
\begin{mainthm}\label{thm:C}
There are numerical constants $C>0$ and $n_0$ such that for every $n\ge n_0$ there is
a complete K\"ahler manifold $(X^n,J,g)$ diffeomorphic to the open real $2n$-ball satisfying
\begin{equation}\label{eq:1.3}
 -4-C\frac{\log\log n}{\log n}\le K_g(\Pi)\le-1
 \quad\text{for every real two-plane }\Pi,\qquad H^\infty(X)=\C.
\end{equation}
In particular, for every $\delta>0$ and all sufficiently large $n$ there is such an example
with $-4-\delta\le K_g\le -1$.
\end{mainthm}

\medskip\noindent\textit{Related results.}
The examples in Theorems~\ref{thm:B} and~\ref{thm:C} combine the two-sided pinching
of~\cite{ref6} with the property $H^\infty=\C$ of~\cite{ref7}. They admit infinitely many
linearly independent bounded harmonic functions, yet every bounded real pluriharmonic
function $u$ is constant. Indeed, simple connectivity gives $u=\Re f$ for a holomorphic
$f$, so $e^f$ is bounded and hence constant.

We use Hartogs metrics of the type in~\cite{ref6} locally and, as in~\cite{ref7}, test
derivatives of bounded holomorphic functions on disks. Appendix~\ref{sec:I} uses a recursive
family of intersecting disks. Appendix~\ref{sec:II} compares fourth Taylor coefficients
along disks in directions with matching fourth moments. This yields the pinching
in Theorem~\ref{thm:C}.

Xia~\cite{ref12} constructed a simply connected non-Stein surface with pinched negative
holomorphic bisectional curvature and $H^\infty=\C$. Theorem~\ref{thm:B} answers the
questions in \cite[\S5]{ref12} on bounded holomorphic functions and bounded domain
realizations in complex dimension two under \eqref{eq:1.1}. The examples in
Theorems~\ref{thm:B} and~\ref{thm:C} are Stein.

\medskip
\pdfbookmark[2]{Idea of the proof of Theorem A}{outline-A}
\noindent\textit{Idea of the proof of Theorem~\ref{thm:A}.}
We start with a smooth diffeomorphism $Z:X\to\B^n$. The difficulty is to make the map
holomorphic while preserving injectivity on all of $X$. We change $Z$ by a sequence of
diffeomorphisms and estimate their compositions on every compact subset of $X$.

In Section~\ref{sec:2} we choose a complete K\"ahler--Einstein metric $g$ whose curvature
tensor is close to the complex hyperbolic one, with estimates on all covariant derivatives.
In the radial coordinates of $g$ we set
\[
 Z(\exp_o(r\theta))=\tanh r\,\theta.
\]
For the model this is a biholomorphism. As $\delta\to 0$ we have smooth convergence to the
model on each fixed ball. To work near infinity we use the Hessian of the distance function
to estimate the radial variation of $J$. In Section~\ref{sec:3} we construct almost complex
structures $A_R$ on
\[
 D_R=\{\,|Z|^2<1+e^{-2R}\,\}.
\]
They agree with $J$ where $1-|Z|^2\ge 2e^{-2R}$. The Nijenhuis tensor of $A_R$ and the
difference $A_{R+1}-A_R$ are small and supported near the sphere. In particular we do not
need a smooth extension of $J$ up to the sphere in the coordinates $Z$.

Put $R_j=R_0+j$. We start with $F_0=Z$, extended across the sphere to $D_{R_0}$. Given a
smooth embedding $F_j$ on $D_{R_j}$, we set
\[
 I_j=F_j^*J_{\st},\qquad F_{j+1}=F_j\circ\Phi_j^{-1}\qquad\text{on }D_{R_{j+1}}.
\]
We choose the diffeomorphism $\Phi_j$ to cancel the linear term in the difference between
$(\Phi_j)_*I_j$ and $A_{R_j}$ up to an error controlled by the Nijenhuis tensor of
$A_{R_j}$. Here $I_j$ is integrable. This allows us to solve a weighted $\db$ equation for
$I_j$ by H\"ormander's $L^2$ estimate in Section~\ref{sec:4}. An interior elliptic estimate
in Section~\ref{sec:5} gives the additional derivative needed to estimate the transformed
complex structure.

\pagebreak[3]
Let $e_j$ be the weighted norm of $I_j-A_{R_j}$ used in Section~\ref{sec:6}. We obtain
\[
 e_{j+1}\le C(e_j^2+\tau),
\]
where $\tau$ bounds the two errors in the construction of $A_R$. The ratio of two successive
weights is bounded, so the constant in this inequality is independent of $j$. For a small
$\gamma>0$, we choose $\tau$ so that $C(\gamma^2+\tau)<\gamma$. We first take $R_0$ large
and then $\delta$ small to obtain $e_0\le\gamma$ and the required error bounds.
Thus $e_j\le\gamma$ for all $j$.

This uniform estimate gives convergence in the interior. Indeed, on each compact subset of
$X$ the weight is eventually $e^{k(\log\cosh r-R_j)}$ for a fixed $k>0$. Thus $I_j\to J$
there and the displacements of $\Phi_j^{-1}$ are summable with their first derivatives.

In Section~\ref{sec:7} we prove that on each compact coordinate ball the limit is
$F_N\circ P_N$, where $P_N$ is the limit of the compositions starting at $N$ and tends
to the identity in $C^1$ as $N\to\infty$. This proves injectivity and full rank.
The convergence $I_j\to J$ gives holomorphicity.

The images $F_j(D_{R_j})$ are nested and lie in the ball of radius $\sqrt{1+e^{-2R_0}}$.
To bound the image from within, we estimate the whole composition on the coordinate ball of
radius $1-\eta/4$. Its distance from the identity can be made less than $\eta/32$. Brouwer
degree then gives the desired inner ball. Translation and rescaling give \eqref{eq:1.2}.

\medskip
\pdfbookmark[2]{Idea of the proof of Theorem B}{outline-B}
\noindent\textit{Idea of the proof of Theorem~\ref{thm:B}.}
In Appendix~\ref{sec:I} we start with a holomorphic disk in the smooth $2n$-ball. At each
point of a discrete set on this disk we insert $2^{n-1}$ new disks and repeat the construction
on each of them. For $F\in H^\infty(X)$ let $M$ be the supremum of the norms of its normal
derivatives at the disk centers in the coordinates of Section~\ref{sec:I.1}. Cauchy's
estimate gives $M<\infty$. At each intersection the normal derivatives on two new disks
control $dF$. Applying the residue theorem on each parent disk and taking the supremum gives
$M\le cM$. We choose the fiber radii at the marked points so that $c<1$. Thus $dF$ vanishes
at these points.

Let $P$ be the product in \eqref{eq:I.1}, with simple zeros at the marked points. Dividing
the derivative along each disk by $P$ and applying the maximum principle shows that $F$ is
constant on the disk. Subtract the common constant. If the first nonzero term in the normal
variables has degree $m$, the $2^{n-1}$ directions force vanishing to order at least $2m$ at
each intersection. The coefficients of degree $m$ are divisible by $P^m$, and the growth
estimate for the quotients forces them to vanish.

We realize these disks using a Hartogs metric as in~\cite{ref6}, with a disk as base.
Near the boundary of each marked fiber we make the metric complex hyperbolic to insert
the next disks. Totally geodesic slices with at most three complex fiber directions suffice
to estimate every real sectional curvature independently of $n$.

\newpage
\pdfbookmark[2]{Idea of the proof of Theorem C}{outline-C}
\noindent\textit{Idea of the proof of Theorem~\ref{thm:C}.}
In Appendix~\ref{sec:II} we use the increasing number of directions in the base $\B^{n-1}$.
The fiber is a disk of radius
\[
 (1-|z|^2)^{1/2}\,e^{-\eps u(z)},\qquad \eps\asymp\frac{\log\log n}{\log n}.
\]
Bounds on the mixed derivatives of $u$ through order four in ball coordinates keep the
curvature error of order $\eps$. On selected affine disks in directions $x$ we approximate
$u$ by harmonic polynomials with fourth order term $\Re(m(x)\zeta^4)$.

For a bounded holomorphic function, Cauchy's estimate in the fiber bounds its normal
derivative. On each disk we multiply this derivative by a holomorphic factor to remove the
harmonic terms in the weight. The fourth Taylor coefficient is $P_4(x)-\eps m(x)c$, where
$P_4$ is the homogeneous quartic term of a single holomorphic germ and $c$ is its value at
zero, the normalized derivative at the center. Two families of directions give the same
average for $P_4$, whereas their averages of $m$ differ by order $\log n$. Subtracting the
averages controls $c$. Sampling on successive disks forces the derivative to vanish along a
line. We repeat the construction near disjoint boundary circles to determine all positive
degree terms at zero.

\medskip\noindent\textit{Conventions.}
For a local potential $K$ we use
\[
 h_{i\bar j}=K_{i\bar j},\qquad
 g=2\Re\sum h_{i\bar j}\,dz_i\otimes d\bar z_j,\qquad
 \omega_g=g(J\cdot,\cdot)=i\partial\db K.
\]
For a real function $u$ and an almost complex structure $A$ set $d_A^c u=-du\circ A$.
Thus $dd_J^c u=2i\partial\db u$ for integrable $J$. Write $\D=\B^1$ and put
$\Delta=1-|Z|^2$ on the ball. In the proof of Theorem~\ref{thm:A} we use the potential
$-\tfrac12\log\Delta$, with holomorphic sectional curvature $-4$ and real sectional
curvatures in $[-4,-1]$. In the appendices we use $-\log\Delta$, with holomorphic
sectional curvature $-2$, before the final rescaling in Theorem~\ref{thm:C}. Our convention
for the inverse of a Hermitian matrix $H=(H_{i\bar j})$ is $\sum_b H_{i\bar b}H^{a\bar b}
=\delta_i^a$. The constants $c,C$ may change from line to line.

\medskip\noindent\textbf{Use of AI.}
The authors directed this research and used AI to develop and test arguments, identify gaps
in proofs, and prepare the manuscript. They have verified the proofs and take responsibility
for the mathematical content of the paper.

\clearpage
\addtocontents{toc}{\protect\medskip\noindent\textit{Proof of Theorem~\protect\ref{thm:A}.
Holomorphic embeddings in fixed dimension}\protect\par}

\section{Comparison with the complex hyperbolic metric}\label{sec:2}

We begin the proof of Theorem~\ref{thm:A} by choosing a metric for the radial coordinates
used in Section~\ref{sec:3}. We need estimates for derivatives of the metric and of the
distance spheres, uniformly in the choice of the center. Let $(X^n,J,g_{\rm in})$
satisfy the hypotheses of Theorem~\ref{thm:A} and put $g_0=a g_{\rm in}$, so that
$-4-\delta\le K_{g_0}\le-1$. We write $R_*(g,J)$ for the algebraic curvature tensor
of constant holomorphic sectional curvature $-4$ and put $c_E=2(n+1)$. In this
normalization the real Ricci tensor of the model is $-c_Eg$. We use complex traces
of Hermitian metrics.

\begin{lemma}\label{thm:2.1}
There is a complete K\"ahler--Einstein metric $g$ on $(X,J)$ with $\Ric(g)=-c_Eg$
such that, for every fixed integer $l\ge0$,
\begin{equation}\label{eq:2.1}
 \sup_X\big|\nabla_g^l\big(\Rm_g-R_*(g,J)\big)\big|_g=o_\delta(1).
\end{equation}
The convergence is uniform over the manifolds in Theorem~\ref{thm:A} for fixed $n$.
\end{lemma}

In Lemma~\ref{thm:2.2} we also obtain bounds for the derivatives of the Hessian of the
distance and compare its two tangential blocks with those of the model.

\smallskip
\noindent\textit{Idea of the proof.}
We first use the volume ratio and Royden's Schwarz lemma to compare $g$ with $g_0$.
The radial Jacobi equation identifies the metric limit of $g_0$, and compactness for
the Einstein metrics gives \eqref{eq:2.1}. The Riccati equation then gives the estimates
for the distance spheres.

\subsection{Comparison of the two metrics}\label{sec:2.1}
We prove Lemma~\ref{thm:2.1}. The main point is that the eigenvalues of $g_0$ relative
to $g$ tend uniformly to one. An upper bound for the trace and a lower bound for the
determinant suffice for this comparison.

\begin{proof}[Proof of Lemma~\ref{thm:2.1}]
Divide the curvature tensor in a $g_0$-unitary frame by four. Its sectional curvatures
lie in $[-1-\delta/4,-1/4]$. By \cite[Proposition~3.2]{ref4},
\[
 \|\Rm_{g_0}-R_*(g_0,J)\|_\infty\le \epsilon(\delta)\longrightarrow 0.
\]
For $\delta\le1$, the holomorphic sectional curvature of $g_0$ lies in $[-5,-1]$.
By \cite[Theorem~3]{ref11} (see also \cite[Theorem~3.1]{ref10}), there is a complete
K\"ahler--Einstein metric $g$, rescaled so that $\Ric(g)=-c_Eg$. The fixed curvature bounds
give uniform equivalence of $g$ and $g_0$ and uniform bounds on the curvature of $g$ and
all its covariant derivatives.

Write $\epsilon=\epsilon(\delta)$, $\omega_0=\omega_{g_0}$ and $u=\log(dV_g/dV_{g_0})$.
The formula for the Ricci form gives
\[
 i\partial\db u=c_E(\omega_g-\omega_0)+\rho_0,\qquad
 \rho_0=\Ric(\omega_0)+c_E\omega_0,\qquad
 -C\epsilon\omega_0\le\rho_0\le C\epsilon\omega_0.
\]
Uniform equivalence bounds $u$. Along an Omori--Yau maximum sequence for $u$ on $(X,g_0)$,
taking the complex trace gives
\[
 c_E(\tr_{g_0}g-n)=\Delta_{g_0}u-\tr_{\omega_0}\rho_0\le C\epsilon+o(1).
\]
By the arithmetic--geometric mean inequality,
$ne^{u/n}\le\tr_{g_0}g\le n+C\epsilon+o(1)$, so $\sup_X u\le C\epsilon$.
Royden's Schwarz lemma~\cite{ref8} applied to the identity $(X,g)\to(X,g_0)$ gives
\begin{equation}\label{eq:2.2}
 \tr_g g_0\le\frac{2nc_E}{(n+1)(4-C\epsilon)}=n+O(\epsilon).
\end{equation}
Indeed, $v=\tr_g g_0$ is bounded by uniform equivalence. As in \cite[proof of (6.6)]{ref11},
we have $\Delta_g\log v\ge -c_E+(n+1)(4-C\epsilon)v/(2n)$. Applying the Omori--Yau
maximum principle to $\log v$ gives~\eqref{eq:2.2}. The eigenvalues $\lambda_i$ of $g_0$
relative to $g$ satisfy $\prod_i\lambda_i=e^{-u}$. Hence
\[
 \sum_i(\lambda_i-1-\log\lambda_i)=\tr_g g_0-n+u\le C\epsilon.
\]
On the fixed compact subinterval of $(0,\infty)$ containing the eigenvalues, each
summand is at least $c(\lambda_i-1)^2$. Thus $(1-C\sqrt\epsilon)g\le g_0\le(1+C\sqrt\epsilon)g$.

Fix $L>0$. Identify the tangent spaces at the centers of $(X,g_0)$ and complex hyperbolic
space by a unitary map. In radial parallel frames $J$ is constant, so the coefficient
matrices $A,A_*$ in the transverse Jacobi equations differ by $O(\epsilon)$. Let $Y,Y_*$
be the solutions with initial value zero and initial derivative the identity.
Then $E=Y-Y_*$ satisfies
\[
 E''+AE=-(A-A_*)Y_*,\qquad E(0)=E'(0)=0.
\]
Since $\|Y_*(r)\|\le C_Lr$ and the homogeneous evolution is uniformly bounded on $[0,L]$,
variation of constants gives $\|E'(r)\|\le C_L\epsilon r^2$, hence $\|E(r)\|\le C_L\epsilon r^3$.
The least singular value of $Y_*(r)$ is at least $r$. By Cartan--Hadamard and the
Gauss lemma, the exponential maps thus identify the two balls with distortion factor
$1+O_L(\epsilon)$. Comparing on balls of radius $3L$ controls ambient distances on balls
of radius $L$. The metric comparison transfers this convergence and uniform lower volume
bounds for balls of fixed small radius to $g$.

The injectivity radius estimate of Cheeger--Gromov--Taylor~\cite{ref2} and the
Cheeger--Gromov compactness theorem now give smooth pointed subsequential limits for
the metrics $g$ along any sequence with $\delta\to0$, at arbitrary centers. The distance
comparison identifies the metric limit with complex hyperbolic space. The parallel
orthogonal complex structures subconverge smoothly. The holonomy $U(n)$ of the limit
implies that the limiting complex structure is the standard one up to sign. Both signs
give the same $R_*$. Choosing centers at which \eqref{eq:2.1} would fail proves the assertion.
\end{proof}

\subsection{The Hessian of the distance function}\label{sec:2.2}
To extend the complex structure near infinity we need the asymptotic shape of the distance
spheres. For small $\delta$ we have $-b_0^2\le K_g\le-a_0^2<0$ with fixed $a_0,b_0>0$.
Fix $o\in X$ and write
\[
 r=d_g(o,\cdot),\quad N=\nabla r,\quad S=\nabla^2r,\qquad
 s=\log\cosh r,\quad x=e^{-2s}=\sech^2 r.
\]
We also regard $S$ as an endomorphism. Off $o$ put $T=JN$,
$\VV=\operatorname{span}_{\R}\{N,T\}$ and $\HH=\VV^\perp$.

\begin{lemma}\label{thm:2.2}
For every fixed $l\ge0$, $\nabla^l S$ is uniformly bounded on $r\ge1$. The functions
$s,x$ are smooth on $X$, all positive order derivatives of $s$ are uniformly bounded, and
$i\partial\db s$ is uniformly equivalent to $\omega_g$. On $r\ge1$ we have, with orthogonal
projections,
\begin{equation}\label{eq:2.3}
 |S-S_*|\le C(e_g+e^{-cr}),\qquad
 S_*=\Pi_{\HH}+2\Pi_{\R T},\qquad
 e_g=\|\Rm_g-R_*(g,J)\|_\infty.
\end{equation}
\end{lemma}

The lower bound for $S$ on $N^\perp$ gives a contracting equation along each ray, both for
the highest derivatives of $S$ and for the difference $S-S_*$.

\begin{proof}
Hessian comparison bounds $S$ on $N^\perp$ between $a_0\id$ and $C\id$ for $r\ge1$,
and $SN=0$. Along a ray we have $\nabla_NS=-S^2-R_N$, where $R_N(U)=R(U,N)N$.
For the higher bounds assume the assertion in orders below $l$, with $l\ge1$. In a
parallel frame the tangential components of the covariant tensor $P=\nabla^l S$ satisfy
\begin{equation}\label{eq:2.4}
 \begin{aligned}
 (\nabla_NP)(X_1,\ldots,X_{l+2})
   &=-\sum_{\nu=1}^{l+2}P(X_1,\ldots,SX_\nu,\ldots,X_{l+2})+E_l,\\
   &\hspace{6em}|E_l|\le C_l.
 \end{aligned}
\end{equation}
The last two terms in the sum come from differentiating $S^2$. Each derivative slot
contributes one term from differentiating $N$ in $\nabla_N S$. Commutators involve
curvature derivatives, derivatives of $S$ of order at most $l-1$ and derivatives of
$N$ of order at most $l$. If one of the last two slots is $N$, differentiate
$S(N,\cdot)=0$. An $N$ in a derivative slot can be moved to the outermost position
by commuting derivatives, after which we use the radial equation one order lower.
This bounds all the remaining components. The homogeneous equation in \eqref{eq:2.4}
contracts at rate at least $(l+2)a_0$. The bounds at $r=1$ follow from bounded geometry
in exponential coordinates on a fixed ball. Integration proves the induction.

The even expansions at $o$ and absence of a cut locus give the smoothness of $s,x$.
In addition,
\[
 \nabla^2s=\sech^2 r\,dr^2+\tanh r\,S.
\]
On $N^\perp$ the lower bound $a_0\tanh r\coth(a_0r)$ stays positive even as $r\to0$.
Every complex line contains a real unit vector perpendicular to $N$, and the Hessian is
nonnegative. Taking its trace on the line gives the Levi bounds. The derivative estimates
follow from those for $S$ and the uniform bounds near $o$.

Finally, $S_*$ is parallel along the ray and $S_*^2=-R_{*,N}$. On $N^\perp$ the
difference $D=S-S_*$ satisfies
\[
 \nabla_ND=-SD-DS_*-(R_N-R_{*,N}).
\]
The two homogeneous factors contract there. Variation of constants from $r=1$ gives
\eqref{eq:2.3}.
\end{proof}

\section{Extension across the boundary of the ball}\label{sec:3}

To apply interior estimates to the solutions of the $\db$ equations in
Section~\ref{sec:4}, we work on a neighborhood of the closed ball. For each large $R$
we construct an almost complex structure $A_R$ there with a uniformly strictly
plurisubharmonic function $\sigma_R$. Lemma~\ref{thm:3.1} shows that both the Nijenhuis
tensor of $A_R$ and the change from $A_R$ to $A_{R+1}$ can be made uniformly small in
$C^{5,1/2}$.

Identify $T_oX$ unitarily with $\C^n$. The real coordinates
\begin{equation}\label{eq:3.1}
 Z(\exp_o(r\theta))=\tanh r\,\theta,\qquad Z(o)=0,\qquad x=1-|Z|^2
\end{equation}
identify $X$ diffeomorphically with $\B^n$. Enlarge the ball slightly in these coordinates
and continue $x$ by the same formula. For large $R$ put
\begin{equation}\label{eq:3.2}
 y=y_R=e^{2R}x,\qquad D_R(c)=\{y_R>-c\}\quad(0<c\le1),\qquad D_R=D_R(1).
\end{equation}
Since $e^{-2}<1/4$, we have $X\Subset D_{R+1}\Subset D_R(1/4)\Subset D_R$ in the
enlarged manifold. The sets $\{y_R\ge2\}$ increase to $X$.

Choose a smooth $h$ with $h(y)=1$ for $y\le1$, $h(y)=y$ for $y\ge2$, and $1\le h\le2$
in between. In the coordinates $(\theta,y)$ set
\begin{equation}\label{eq:3.3}
 A_R(\theta,y)=J(\theta,h(y)),\qquad
 H_R(\theta,y)=g(\theta,h(y)).
\end{equation}
We evaluate the tensors using the linear identification
$(V,a\partial_y)\mapsto(V,a\partial_y)$ in the product splitting. In particular no
factor $h'(y)$ occurs in this identification. The tensors define a compatible almost
complex structure and metric on $y>-2$, with the original tensors near $o$. This
requires no boundary regularity of $J$ or $g$ in the coordinates $Z$.

Choose $f\in C^\infty((-2,\infty))$ with $f'<0$, $f''>0$ and $f(y)=-\tfrac12\log y$
for $y\ge2$. We can extend the positive second derivative smoothly to the left and
integrate twice from $2$. Put
\[
 \sigma_R=R+f(y_R),\qquad \sigma_R=s\quad(y_R\ge2).
\]
On $\partial D_R$ we have $\sigma_R=\sigma_b=R+f(-1)$ and $d\sigma_R\ne0$.

Fix $m=5$ and $\alpha=1/2$. Write $\|\cdot\|_{l;U}$ for the supremum of local
$C^{l,\alpha}$ norms in the charts below. For an almost complex structure $A$ denote
the type projections by $\pi_A^{1,0},\pi_A^{0,1}$ and set
\[
 \NN_A(\bar X,\bar Y)=\pi_A^{1,0}[\bar X,\bar Y],
 \qquad \bar X,\bar Y\in T_A^{0,1}.
\]
This is a constant multiple of a component of the Nijenhuis tensor.

\begin{lemma}\label{thm:3.1}
Given $\tau>0$, one can first choose $R_0$ sufficiently large and then $\delta>0$
sufficiently small so that the following hold for every $R\ge R_0$.
\begin{enumerate}
\item The metrics $H_R$ admit interior and boundary charts of uniform size with uniform
ellipticity and $C^{m+6,\alpha}$ bounds for $H_R,H_R^{-1},A_R$ and $d\sigma_R$. The
Levi form $dd^c_{A_R}\sigma_R(V,A_RV)$ is uniformly positive on $H_R$-unit vectors.
For any integrable $I$ sufficiently close to $A_R$ in $C^1$ we have
\begin{equation}\label{eq:3.4}
 \omega_I=i\partial_I\db_I\sigma_R,\qquad
 cH_R\le g_I=\omega_I(\cdot,I\cdot)\le CH_R.
\end{equation}
\item On $D_{R+1}$ the metrics of consecutive levels are uniformly equivalent and the
chart transitions in both directions have uniform bounds to the required finite orders.
Moreover,
\begin{equation}\label{eq:3.5}
 \|\NN_{A_R}\|_{m;D_R}\le\tau,\qquad \|A_{R+1}-A_R\|_{m;D_{R+1}}\le\tau.
\end{equation}
Both tensors in \eqref{eq:3.5} are supported in $\{y_R\le2\}$.
\end{enumerate}
The geometric bounds can be fixed independently of decreases in $\tau$.
\end{lemma}

\smallskip
\noindent\textit{Idea of the proof.}
We use \eqref{eq:2.3} to choose coordinates on a strip inside the ball in which the
radial derivative of $J$ is small. Replacing the height $y$ by $h(y)$ in the coefficients
of $J$ then changes its integrability equation by a small term. For the Levi form, $f'$
gives positivity in directions orthogonal to $N,JN$, and $f''$ gives positivity on their
span. The same charts give the volume and weight estimates needed in Section~\ref{sec:4}.

\subsection{Product coordinates on the collar}\label{sec:3.1}
We first prove the chart bounds and \eqref{eq:3.5}. The product charts will have a radial
coordinate vector field $Y$ for which $\nabla Y$ almost commutes with $J$. Since $J$ is
parallel, the commutator controls the radial variation of its coefficients.

In the interior use normal charts for $g$ and Lemma~\ref{thm:2.2}. On the collar start
with the positive strip $e^{-2}/2\le y_R\le3e^2$ in $X$. Here $r=R+O(1)$ and
$|dy_R|_g=2y_R\tanh r$ is bounded above and away from zero. All higher derivatives
are bounded by Lemma~\ref{thm:2.2}. In normal coordinates at points of $y_R=1$ write
this level as a graph by the quantitative implicit function theorem. Extend the coordinates
on the graph along the flow of
\[
 Y=\frac{\nabla y_R}{|\nabla y_R|^2}=\lambda N,\qquad
 \lambda=-\frac{1}{2y_R\tanh r}.
\]
The flow preserves $\theta$ and satisfies $Yy_R=1$. The flow times are bounded on the
strip, and the differentiated flow equation bounds the derivatives of the flow and its
inverse. This gives product charts with $Y=\partial_y$. In these charts \eqref{eq:3.3}
extends the bounds for the coefficients to $-1\le y\le2$ and slightly beyond. We obtain
boundary charts by restricting the last coordinate. At consecutive levels the height
changes by $y_{R+1}=e^2y_R$. The angular transitions are independent of height, so
comparison on the positive strip containing both reference levels gives uniform bounds
in both directions. Slightly enlarging the strips controls the overlaps with interior
charts as well.

Write $t=\tanh r$ and $E_R=e_g+e^{-cR}$, decreasing $c$ if needed. Since $\nabla J=0$,
\[
 \partial_y J=\LL_YJ=[J,\nabla Y],\qquad
 \nabla Y=\lambda S+\lambda' dr\otimes N,\qquad
 \lambda'/\lambda=2t-\sech^2r/t,
\]
where the prime denotes $r$ differentiation. By \eqref{eq:2.3}, $\nabla Y$ is within
$O(E_R)$ of $\lambda(\Pi_{\HH}+2\Pi_{\VV})$, which commutes with $J$. Hence
$\partial_y J=O(E_R)$ in the product charts. The higher derivatives are uniformly
bounded. Interpolation on slightly smaller charts yields $\|\partial_y J\|_{C^{m,\alpha}}=o(1)$
as $R_0\to\infty$ and $\delta\to0$, uniformly on the strip in use.

At $u=h(y)$ the first jet of $A_R$ differs from the transported first jet of $J$ only by
$(h'-1)\partial_y J$ in the last slot. Integrability of $J$ and the coordinate formula
for the Nijenhuis tensor give the first estimate of \eqref{eq:3.5}, including its derivatives.
In the level $R$ splitting, $A_{R+1}$ evaluates the same tensor at height $e^{-2}h(e^2y)$.
Both evaluation heights on the region of change lie in the positive strip. Integrating
$\partial_y J$ between the two heights and differentiating the integral gives the second
estimate. For $y\ge2$ the two structures equal $J$.

\subsection{A lower bound for the Levi form}\label{sec:3.2}
We finish the proof of Lemma~\ref{thm:3.1} by establishing \eqref{eq:3.4}. The term
with $f'$ controls $\HH$, while strict convexity of $f$ gives the lower bound on $\VV$.
We compare the Levi form at $y$ with the one at $u=h(y)$ using the product identification.

By $d_A^cy=-dy\circ A$,
\begin{equation}\label{eq:3.6}
 dd^c_{A_R}y=(dd^c_Jy)|_u+(1-h')dy\wedge(dy\circ\partial_y J)|_u.
\end{equation}
The last term is $O(E_R)$, including where $h'=0$. At height $u$ the first and second
radial derivatives of $y_R$ are $-2ut$ and $4ut^2-2u\sech^2r$. Compute $(dd^c_Jy)(V,JV)$
by adding the Hessians on $V$ and $JV$. By \eqref{eq:2.3} the horizontal coefficient is
$-4u+O(E_R)$, and on $\VV$ the sum of the radial and $T$ coefficients is
\[
 4ut^2-2u\sech^2r-4ut+O(E_R)=O(E_R).
\]
Also $dy(V)^2+dy(A_RV)^2=4u^2t^2|V_{\VV}|^2$. Thus on $-1\le y\le2$,
\begin{equation}\label{eq:3.7}
 dd^c_{A_R}\sigma_R(V,A_RV)
 =-4u f'(y)|V_{\HH}|^2+4u^2t^2 f''(y)|V_{\VV}|^2+O(E_R)|V|^2.
\end{equation}
The norms and splitting on the right are taken at the transported point. Both leading
coefficients have a uniform positive lower bound. In the interior use Lemma~\ref{thm:2.2}.
Continuity in the first jet gives \eqref{eq:3.4}. We can fix all chart and ellipticity
bounds at one coarse tolerance before requiring smaller errors. This proves Lemma~\ref{thm:3.1}.

\clearpage
\subsection{Volume growth and the local norms}\label{sec:3.3}
For the estimates of Section~\ref{sec:4} we need an exponential volume bound independent
of $R$ and weights comparable on adjacent levels. We prove the volume bound by counting
charts along curves, and the weight comparison follows from the change of height.

Use smaller concentric charts of fixed radii with bounded overlap of their enlargements.
A maximal separated set gives such covers by the uniform volume bounds for small balls,
including boundary half-balls. Dividing fixed coordinate cutoffs by their sum gives
partitions of unity with uniform derivative bounds. Let $d_R$ be the intrinsic length
distance of $H_R$ on $D_R$. There are constants $C,\kappa$ independent of $R$ such that
\begin{equation}\label{eq:3.8}
 \Vol_{H_R}\{q:d_R(p,q)\le t\}\le Ce^{\kappa t}\qquad(t\ge0).
\end{equation}
Choose the separation scale so small that balls of ten times that radius fit in enlarged
charts. Join centers at distance at most four times the separation. Disjoint small balls
bound the degree uniformly. Subdivision of a curve of length at most $t+1$ places the
relevant centers within $C(t+1)$ edges of the initial center. Counting vertices and using
the upper volume bound on charts proves \eqref{eq:3.8}.

For $k>0$ to be fixed below set
\begin{equation}\label{eq:3.9}
 w_R(p)=e^{k(\sigma_R(p)-R)},\qquad
 \|u\|_{l,w_R;U}=\sup_{p\in U}\frac{\|u\|_{C^{l,\alpha}(U_p\cap U)}}{w_R(p)}
\end{equation}
in uniform charts $U_p$ centered at $p$. On domains separated by a fixed margin we
decrease the chart radii within that margin. These changes affect only constants. Since
$d\sigma_R$ is bounded, $w_R$ is comparable to its center value on each chart, with
constants allowed to depend on $k$. It is bounded above on $D_R$ and bounded below by a
positive constant on $-1\le y_R\le2$. In the interior $w_R=e^{k(s-R)}$. On the common
domain of consecutive levels the ratio
\[
 \frac{w_R}{w_{R+1}}=\exp\big(k[f(y)-f(e^2y)]\big)
\]
is bounded above and below uniformly in $R$. It equals $e^k$ for $y\ge2$. Finally
$D_R(c')\Subset D_R(c)$ has uniform positive separation for any fixed $0<c'<c\le1$ by the
bound on $|dy_R|_{H_R}$ on the collar.

\section{Weighted estimates on the holomorphic tangent bundle}\label{sec:4}

We construct solution operators for the two $\db$ equations used in the correction of the complex
structure. We need a local $L^2$ bound at every point with the same weight as the data, uniformly
in the size of the domain.

Fix one level and abbreviate $D=D_R$, $H=H_R$, $A=A_R$, $\sigma=\sigma_R$ and $w=w_R$.
Let $I$ be a smooth integrable structure on a neighborhood of $\overline D$ with
$\|I-A\|_{m;D}$ below a fixed small threshold. Equip $D$ with $g_I$ from \eqref{eq:3.4}.
Its coefficients are uniformly bounded in $C^{m-1,\alpha}$ since they involve only first
derivatives of $I$ and second derivatives of $\sigma$.

Let $E=T_I^{1,0}D$. On $E$-valued $(0,q)$-forms write $D_q=\db_{I,q}$ for the maximal
distributional realization in the Hilbert norm
\[
  \|v\|_w^2=\int_D |v|_{g_I}^2 w^{-2}\,dV_{g_I},\qquad
  w^{-2}=e^{-2k(\sigma-R)}.
\]
Use $D_q^*$ for its Hilbert space adjoint and $D_n=0$.

\clearpage
\begin{proposition}\label{thm:4.1}
One can fix $k$ uniformly and choose bounded linear operators $T_q$, $q=1,2$, lowering the
form degree by one, such that
\[
  D_0 T_1a+T_2D_1a=a,\qquad D_0^*T_2D_1a=0\qquad (a\in\Dom D_1).
\]
For every $p\in D$ the same operators satisfy
\[
  \|T_q a\|_{L^2(U_p\cap D,g_I)}\le Cw(p)\sup_D\frac{|a|_{g_I}}{w}.
\]
\end{proposition}

\noindent\textit{Idea of the proof.}
The weight gives a curvature lower bound growing linearly in $k$. We use this bound to
construct the minimal solutions. To obtain the local estimate we test their defining
equation with an exponentially decreasing multiplier centered at $p$. Its decay can be
chosen to dominate the volume growth in \eqref{eq:3.8}.

\subsection{H\"ormander's \texorpdfstring{$L^2$}{L\texttwosuperior} estimate}\label{sec:4.1}
We first obtain a lower bound for the quadratic form in every positive degree. We pass to
forms of top holomorphic degree to apply the $L^2$ estimate with the metric $g_I$, and then
use orthogonal projection onto the closed forms.

\begin{lemma}\label{thm:4.2}
There is a uniform $C_0\ge0$ such that for $k\ge\max(1,C_0)$, with $\lambda_k=2k-C_0$, every
$a\in\ker D_q$, $1\le q\le n$, has a primitive $u$ satisfying $D_{q-1}u=a$ and
$\|u\|_w\le(q\lambda_k)^{-1/2}\|a\|_w$. On $\Dom D_q\cap\Dom D_{q-1}^*$ we have
\begin{equation}\label{eq:4.1}
  Q_q(v)=\|D_qv\|_w^2+\|D_{q-1}^*v\|_w^2\ge q\lambda_k\|v\|_w^2\ge k\|v\|_w^2.
\end{equation}
\end{lemma}

\begin{proof}
Use the natural isometry with $(n,q)$-forms valued in $G=E\otimes K_I^{-1}$, where $K_I$ is the
canonical bundle. In a local holomorphic frame $\Omega$ of $K_I$ it takes $v$ to
$(v\wedge\Omega)\otimes\Omega^{-1}$ and commutes with $\db_I$. The induced metric $h_0$ on
$G$ has Nakano curvature bounded below by $-C_0\omega_I\otimes\id_G$ since the curvature
of $g_I$ is uniformly bounded. For $h_k=w^{-2}h_0$ the added curvature is
$2k\omega_I\otimes\id_G$. Let $\Lambda_I$ be adjoint to $\omega_I\wedge$. On $(n,q)$-forms
$[\omega_I\wedge,\Lambda_I]=q\,\id$, whence
\[
  [i\Theta(G,h_k),\Lambda_I]\ge q\lambda_k\,\id.
\]
The manifold $(D,I)$ admits the complete K\"ahler metric
\begin{equation}\label{eq:4.2}
  \widehat\omega_I=\omega_I+i\partial_I\db_I[-\log(\sigma_b-\sigma)].
\end{equation}
Indeed its length bounds the variation of $\log(\sigma_b-\sigma)$ up to a fixed factor,
and $\overline D$ is compact. H\"ormander's $L^2$ estimate in the form of
\cite[Chapter VIII, Theorem~6.1]{ref3} applies with \eqref{eq:4.2} furnishing completeness
and $\omega_I$ used in the norm and the curvature operator. The inverse curvature bound
gives the asserted primitive.

Write $v=v_0+v_1$, with $v_0$ the orthogonal projection onto $\ker D_q$. For a primitive
$u$ of $v_0$ as above we have $\|v_0\|_w^2=(D_{q-1}^*v,u)_w$. Hence
$q\lambda_k\|v_0\|_w^2\le\|D_{q-1}^*v\|_w^2$. If $q<n$, then $v_1$ is the minimal norm
primitive of $D_qv$. The estimate in degree $q+1$ gives
$(q+1)\lambda_k\|v_1\|_w^2\le\|D_qv\|_w^2$. If $q=n$ we have $v_1=0$.
This proves \eqref{eq:4.1}.
\end{proof}

\clearpage
\subsection{Minimal solutions and localization}\label{sec:4.2}
We prove the identities and the local bound in Proposition~\ref{thm:4.1}. We identify
the differentials of the solution operators with orthogonal projections. To localize the
estimate we use the product rules for $D_q$ and $D_{q-1}^*$ on the form domain.

\begin{proof}[Proof of Proposition~\ref{thm:4.1}]
Let $N_q$ be the bounded inverse defined by the closed coercive form $Q_q$, so
$Q_q(N_qa,t)=(a,t)_w$ in polarized notation. Put $T_q=D_{q-1}^*N_q$. We claim that for
$a\in\Dom D_1$,
\begin{equation}\label{eq:4.3}
  U=T_1a,\qquad b=T_2D_1a,\qquad D_0U=a-b,\qquad D_1b=D_1a,\qquad D_0^*b=0.
\end{equation}
In fact $D_{q-1}T_qa$ is the orthogonal projection $P_q^ca$ onto $\ker D_q$.
For $t\in\Dom D_{q-1}^*$, $t-P_q^ct$ is perpendicular to $\operatorname{ran}D_{q-1}$.
Thus $P_q^ct$ lies in the form domain and $D_{q-1}^*P_q^ct=D_{q-1}^*t$.
Testing with $P_q^ct$ gives
\[
  (T_qa,D_{q-1}^*t)_w=(a,P_q^ct)_w=(P_q^ca,t)_w.
\]
Also $T_qa\perp\ker D_{q-1}$. It follows that $a-D_0U$ and $T_2D_1a$ are both the minimal
norm primitive of $D_1a$, proving \eqref{eq:4.3}.

For $q=1,2$ we now prove
\begin{equation}\label{eq:4.4}
  \|T_q a\|_{L^2(U_p\cap D,g_I)}\le Cw(p)\sup_D\frac{|a|_{g_I}}{w}.
\end{equation}
Choose $\beta>0$ with $2\beta>\kappa$ in \eqref{eq:3.8}. Let $v=N_qa$,
$\chi(z)=\exp(-\beta d_R(p,z))$. By \eqref{eq:3.4},
$|\db_I\chi|_{g_I}^2\le C_\chi\beta^2\chi^2$ almost everywhere. Real bounded Lipschitz
multipliers with bounded differential preserve both domains in \eqref{eq:4.1}. For the
adjoint this follows by duality from the maximal product rule. Testing with $\chi^2v$ gives
\begin{equation}\label{eq:4.5}
  Q_q(\chi v)=\Re(a,\chi^2v)_w+\int_D|\db_I\chi|_{g_I}^2|v|_{g_I}^2 w^{-2}\,dV_{g_I}.
\end{equation}
Indeed, the commutators with $D_q,D_{q-1}^*$ are exterior multiplication by $\db_I\chi$ and
the negative of its adjoint contraction. The cross terms cancel in the difference of the
two quadratic expressions. The sum of the squares of the commutators gives the last integral.

Fix $k\ge\max(1,C_0,2C_\chi\beta^2)$. Using \eqref{eq:4.1} and then \eqref{eq:4.5} once
more with the adjoint product rule yields
\[
  \|\chi v\|_w\le 2k^{-1}\|\chi a\|_w,\qquad
  \|\chi T_qa\|_w\le Ck^{-1/2}\|\chi a\|_w.
\]
If $|a|_{g_I}\le Mw$, summing over unit annuli and applying \eqref{eq:3.8} and
\eqref{eq:3.4} gives
\[
  \|\chi a\|_w^2\le CM^2\sum_{\ell\ge0}e^{(\kappa-2\beta)\ell}\le C'M^2.
\]
On $U_p\cap D$ we have $\chi\ge c$ and $w\asymp w(p)$, which proves \eqref{eq:4.4}.
Only the multiplier depends on $p$ in this argument.
\end{proof}

\clearpage
\section{Correction of the complex structure by a diffeomorphism}\label{sec:5}

In this section we construct the change of coordinates used at one step of the iteration.
We retain the notation and the fixed weight of Section~\ref{sec:4}. The error after the
change of coordinates is quadratic in $I-A$, up to the error in integrability of $A$.

\begin{proposition}\label{thm:5.1}
Put $e=\|I-A\|_{m,w;D}$ and $\nu=\|\NN_A\|_{m,w;D}$. If $e,\nu$ are sufficiently small,
there is a smooth diffeomorphism $\Phi$ of $D$ onto itself equal to the identity near
$\partial D$, with inverse $\Psi$, such that
\begin{align*}
  \|\Phi-\id\|_{m+1,w;D}+\|\Psi-\id\|_{m+1,w;D}&\le C(e+\nu),\\
  \|\Phi_*I-A\|_{m,w;D_R(1/4)}&\le C(e^2+\nu).
\end{align*}
Here differences of maps are measured in a common enlarged chart. The constants are uniform
in $R$ and independent of derivatives of $I$ above order $m$.
\end{proposition}

\noindent\textit{Idea of the proof.}
We represent $T_I^{0,1}$ as a graph over $T_A^{0,1}$. Its graph map satisfies a first-order
equation with a small right-hand side. We first solve an equation on the integrable structure
$I$ using Proposition~\ref{thm:4.1}. This gives an approximate correction with $m$ derivatives.
A local Dirichlet problem with coefficients depending only on $A,H$ supplies one more
derivative. Finally we estimate the transformed graph at the image of each point, keeping the
original graph map evaluated at that point.

\subsection{Equations for the graph of the complex structure}\label{sec:5.1}
We derive the equations controlling the graph map and the error in the linearized correction.
The composition $L_1L_0$ below has order at most one, and $L_1$ applied to the graph map is
quadratic up to $\NN_A$. These facts follow, respectively, from the Jacobi identity and
integrability of $I$.

Put $P=\pi_A^{1,0}$ and $\bar P=1-P$. For $\bar X,\bar Y$ of type $(0,1)$ for $A$, a
section $V$ of $T_A^{1,0}$ and a $T_A^{1,0}$-valued $(0,1)$-form $u$, define
\begin{equation}\label{eq:5.1}
  \begin{aligned}
    L_0V(\bar X)&=P[\bar X,V],\\
    L_1u(\bar X,\bar Y)&=P[\bar X,u(\bar Y)]-P[\bar Y,u(\bar X)]-u(\bar P[\bar X,\bar Y]).
  \end{aligned}
\end{equation}
The expressions are tensorial in the test fields $\bar X,\bar Y$. When $A$ is integrable
they are the Dolbeault operators on its holomorphic tangent bundle. For general $A$ the
Jacobi identity gives
\begin{equation}\label{eq:5.2}
  \begin{aligned}
    L_1L_0V(\bar X,\bar Y)
      &=P[\NN_A(\bar X,\bar Y),V]-\NN_A(\bar X,\bar P[\bar Y,V])\\
      &\quad+\NN_A(\bar Y,\bar P[\bar X,V]).
  \end{aligned}
\end{equation}
In particular the right-hand side involves at most first derivatives of $V$ and of $\NN_A$
in uniformly controlled frames.

Write the graph in the form
\[
  T_I^{0,1}=\{\bar X+\mu(\bar X):\bar X\in T_A^{0,1}\},\qquad
  \epsilon=\|\mu\|_{m,w;D},\qquad B=\nu+\epsilon^2.
\]
For small errors $\epsilon\asymp e$ by projection and inversion of a matrix near the identity.
By integrability of $I$ the $P$ component of $[\bar X+\mu\bar X,\bar Y+\mu\bar Y]$ equals
$\mu$ applied to its $\bar P$ component. Expanding the bracket gives
\begin{align*}
  L_1\mu(\bar X,\bar Y)&=-\NN_A(\bar X,\bar Y)-P[\mu\bar X,\mu\bar Y]\\
  &\quad+\mu\bar P\big([\bar X,\mu\bar Y]+[\mu\bar X,\bar Y]+[\mu\bar X,\mu\bar Y]\big).
\end{align*}
Since $w^2\le Cw$ and $w$ varies by a bounded factor on each chart,
\begin{equation}\label{eq:5.3}
  \|L_1\mu\|_{m-1,w;D}\le CB.
\end{equation}

\subsection{An approximate solution for the graph map}\label{sec:5.2}
We seek $V_0$ with $\|V_0\|_{m,w}\le C(\epsilon+\nu)$ and $\|\mu-L_0V_0\|_{m-1,w}\le CB$
on $D_R(4/5)$. We transfer $\mu$ to the bundles for $I$, apply \eqref{eq:4.3}, and estimate
the remainder before estimating the primitive.

Let $\mathcal P_q$ project the vector factor to $T_I^{1,0}$ and restrict the covariant
factors to $T_I^{0,1}$ after extending them by zero on $T_A^{1,0}$. Since $I$ is close to
$A$, these maps are invertible. Put $\widetilde D_q=\mathcal P_{q+1}^{-1}D_q\mathcal P_q$
for $q=0,1$. By the bracket formulas \eqref{eq:5.1}, the coefficients of $\widetilde D_q-L_q$
depend smoothly on the first jets of $I,A$ and vanish when these jets agree. Their
$C^{m-1,\alpha}(U_p)$ norms are therefore bounded by
$C\|I-A\|_{C^{m,\alpha}(U_p)}\le C\epsilon w(p)$. Since $w^2\le Cw$, we obtain
\begin{equation}\label{eq:5.4}
  \|(\widetilde D_q-L_q)t\|_{m-1,w}\le C\epsilon\|t\|_{m,w}.
\end{equation}
Apply \eqref{eq:4.3} to $a=\mathcal P_1\mu$. By \eqref{eq:5.3} and \eqref{eq:5.4},
$\|a\|_{m,w}\le C\epsilon$ and $\|D_1a\|_{m-1,w}\le CB$. Then \eqref{eq:4.4} gives
on each uniform chart
\[
  \|U\|_{L^2}\le C\epsilon w(p),\qquad \|b\|_{L^2}\le CBw(p).
\]

We record the interior estimate used here. For the systems $\mathcal D=D_0$ on sections
and $\mathcal D=(D_1,D_0^*)$ on $(0,1)$-forms, on nested charts and for $l\ge1$ we use
\begin{equation}\label{eq:5.5}
  \|t\|_{C^{l+1,\alpha}(U')}\le C\big(\|\mathcal D t\|_{C^{l,\alpha}(U)}+
  \|t\|_{L^2(U)}\big),\qquad U'\Subset U.
\end{equation}
For either system the principal symbol of $\mathcal D^*\mathcal D$ is scalar and uniformly
positive on unit real covectors. On forms this uses both exterior multiplication and
contraction. Apply the interior Schauder estimates to
$\mathcal D^*\mathcal D t=\mathcal D^*(\mathcal D t)$ and interpolate the lower norms
on nested balls. In local frames the leading second order operator acts componentwise.
For a system $A^j\partial_j+B'$ it suffices to have $C^{l,\alpha}$ control of $A^j,B'$ and
of the bundle metrics in the adjoint. The coefficients of the second order equation are
then bounded in $C^{l-1,\alpha}$. Interpolation absorbs the lower order terms. The same
elliptic equations give interior smoothness of weak solutions for smooth data.

In projected frames the principal and zeroth order coefficients of $D_q$ are controlled
in $C^{m,\alpha}$ and $C^{m-1,\alpha}$, respectively. Those of $D_0^*$ are controlled in
$C^{m-1,\alpha}$ and $C^{m-2,\alpha}$ by the formula for $g_I$ in \eqref{eq:3.4}.
On a chart centered at $p$ we may multiply the weighted density by $w(p)^2$. This leaves
the formal adjoint unchanged and gives uniform bounds for the density and its reciprocal
through the required orders. The weight enters through $d\log w=k\,d\sigma$.
Apply \eqref{eq:5.5} with $l=m-2$ to $(D_1,D_0^*)b=(D_1a,0)$ and then with
$l=m-1$ to $D_0U=a-b$. We obtain
\[
  \|b\|_{m-1,w;D_R(9/10)}\le CB,\qquad
  \|U\|_{m,w;D_R(4/5)}\le C(\epsilon+B).
\]
With $V_0=\mathcal P_0^{-1}U$ this yields on $D_R(4/5)$
\begin{equation}\label{eq:5.6}
  \begin{aligned}
    r_0&=\mu-L_0V_0=\mathcal P_1^{-1}b+(\widetilde D_0-L_0)V_0,\\
    \|V_0\|_{m,w}&\le C(\epsilon+\nu),\qquad \|r_0\|_{m-1,w}\le CB.
  \end{aligned}
\end{equation}

\clearpage
\subsection{Interior regularity of the correction}\label{sec:5.3}
The differential of the change of coordinates enters the transformed complex structure.
We therefore need a displacement with $m+1$ derivatives and a remainder controlled
through order $m$.

\begin{proposition}\label{thm:5.2}
On $D_R(3/5)$ there is a smooth section $V$ of $T_A^{1,0}$ such that
\begin{equation}\label{eq:5.7}
  \|V\|_{m+1,w}\le C(\epsilon+\nu),\qquad
  \|\mu-L_0V\|_{m,w}\le C(\epsilon^2+\nu).
\end{equation}
The constant is independent of derivatives of $I$ above order $m$.
\end{proposition}

We correct $V_0$ locally so that its remainder lies in the kernel of the formal adjoint of
$L_0$. Equation \eqref{eq:5.2} controls the other part of the elliptic system for the
remainder. When we patch the local solutions together, the derivatives of the cutoffs
multiply only the small corrections.

\begin{proof}
Choose concentric coordinate balls $U_i'\Subset U_i''\Subset U_i\Subset D_R(4/5)$ with
fixed positive margins, the $U_i'$ covering $D_R(2/3)$ and the $U_i$ having bounded overlap.
Write $p_i$ for their centers and $w_i=w(p_i)$. All formal adjoints $L_j^\dagger$ in this
proof use the unweighted reference metric $H$. On $U_i$ solve the weak Dirichlet problem
\begin{equation}\label{eq:5.8}
  L_0^\dagger L_0W_i=L_0^\dagger r_0,\qquad W_i|_{\partial U_i}=0.
\end{equation}
The principal symbol of $L_0^\dagger L_0$ is $|\xi^{0,1}|_H^2\,\id$ for real covectors
$\xi$. On small balls $\|v\|_{H^1}\le C\|L_0v\|_{L^2}$ for $v\in H_0^1$.
Indeed, for constant principal coefficients this follows by extending by zero and taking
Fourier transforms. Choose the radius uniformly small to absorb the oscillation of the
leading coefficients, then use Poincar\'e's inequality to absorb the zeroth order terms.
Lax--Milgram and testing with $W_i$ yield
\[
  \|W_i\|_{H^1(U_i)}\le C\|r_0\|_{L^2(U_i)}\le CBw_i.
\]
The interior second-order Schauder estimate for \eqref{eq:5.8} uses $L_0^\dagger r_0$
in $C^{m-2,\alpha}$ and gives
\begin{equation}\label{eq:5.9}
  \|W_i\|_{C^{m,\alpha}(U_i'')}\le CBw_i.
\end{equation}
Here the $L^2$ bound controls the lower norm by interior interpolation.

Put $V_i=V_0+W_i$, $r_i=\mu-L_0V_i$. On $U_i$ we have exactly
\[
  L_0^\dagger L_0V_i=L_0^\dagger\mu,\qquad L_0^\dagger r_i=0,\qquad
  L_1r_i=L_1\mu-L_1L_0V_i.
\]
The first equation and \eqref{eq:5.6} give
$\|V_i\|_{C^{m+1,\alpha}(U_i'')}\le C(\epsilon+\nu)w_i$ by the interior second order
estimate. For the last equation \eqref{eq:5.2} and \eqref{eq:5.3} give
$\|L_1r_i\|_{C^{m-1,\alpha}(U_i'')}\le CBw_i$. In particular no second derivatives of
$V_i$ occur in \eqref{eq:5.2}. Moreover $r_i=r_0-L_0W_i$ is already bounded by $CBw_i$
in $C^{m-1,\alpha}(U_i'')$. Apply the interior estimate to
\[
  (L_0L_0^\dagger+L_1^\dagger L_1)r_i=L_1^\dagger(L_1\mu-L_1L_0V_i).
\]
The principal symbol is again $|\xi^{0,1}|_H^2\,\id$ by the exterior algebra identity.
The right-hand side is controlled in $C^{m-2,\alpha}$, so $\|r_i\|_{C^{m,\alpha}(U_i')}\le CBw_i$.

Choose a uniform smooth partition of unity $\{\chi_i\}$ subordinate to $U_i'$ on a
neighborhood of $\overline{D_R(3/5)}$. Define $V=\sum_i\chi_iV_i=V_0+\sum_i\chi_iW_i$.
The bounds for $V_i$ give the first estimate of \eqref{eq:5.7}. Since $\sum_i d\chi_i=0$,
\begin{equation}\label{eq:5.10}
  \mu-L_0V=\sum_i\chi_i r_i-\sum_i(\db_A\chi_i)\otimes W_i,\qquad
  \db_A\chi_i=(d\chi_i)^{0,1}_A.
\end{equation}
Equation \eqref{eq:5.9} and the bounds for $r_i$ give the second estimate. Only $A,H$
enter the coefficients of the local equations.
\end{proof}

\subsection{The error after the change of coordinates}\label{sec:5.4}
We complete the proof of Proposition~\ref{thm:5.1}. The real vector field with $(1,0)$
part $-V$ gives a displacement whose linear contribution to the graph is $-L_0V$ up to
a term involving $\NN_A$. We estimate the nonlinear terms by Taylor expansion of the
exponential map and the projection $P$.

\begin{proof}[Proof of Proposition~\ref{thm:5.1}]
Take a smooth cutoff $\zeta$ in the height equal to one on $D_R(1/2)$ and compactly
supported in $D_R(3/5)$. Put
\begin{equation}\label{eq:5.11}
  W=-\zeta(V+\bar V),\qquad \Phi(p)=\exp_p^H W(p),\qquad \Psi=\Phi^{-1},
\end{equation}
extending the maps by the identity near $\partial D$. For small $\epsilon,\nu$ these
formulas define a diffeomorphism of $D$ onto itself. Indeed $\exp_p^H(tW(p))$,
$0\le t\le1$, stays in $D$ by the uniform margin and gives orientation preserving local
diffeomorphisms by $C^1$ smallness. Each map is proper and the compactly supported homotopy
gives degree one, hence both surjectivity and injectivity. The derivative bounds for the
exponential map on small charts, the formulas for derivatives of the inverse and weight
comparability yield
\begin{equation}\label{eq:5.12}
  \|\Phi-\id\|_{m+1,w;D}+\|\Psi-\id\|_{m+1,w;D}\le C(\epsilon+\nu).
\end{equation}
The separation of the domains ensures $\Psi(D_R(1/4))\subset D_R(1/2)$.

It remains to prove
\begin{equation}\label{eq:5.13}
  \|\Phi_*I-A\|_{m,w;D_R(1/4)}\le C\big(\|I-A\|_{m,w;D}^2+\nu\big).
\end{equation}
Let $Y$ be a member of a uniformly bounded smooth frame for $T_A^{0,1}$. At
$p\in\Psi(D_R(1/4))$ expand in real coordinates. The projection on the left is at the image
point, while $\mu$ is evaluated at $p$. We obtain
\begin{equation}\label{eq:5.14}
  \begin{aligned}
    P_{\Phi(p)}d\Phi_p(Y+\mu Y)
      &=\mu Y+P(dW)Y+(dP)(W)Y+\mathcal R(Y)\\
      &=\mu Y+P[Y,W]+\mathcal R(Y)\\
      &=(\mu-L_0V)Y-\NN_A(Y,\bar V)+\mathcal R(Y).
  \end{aligned}
\end{equation}
The second identity uses the derivative of $PY=0$ in direction $W$. For the last one
$\zeta=1$ on a neighborhood of the input. In the charts $\exp_p^H W=p+W+B(p,W)[W,W]$
with uniformly bounded coefficients and derivatives to the orders used. Taylor's formula
for $P$ and the product rule give
\[
  \|\mathcal R\|_{m,w}\le C\big(\|W\|_{m+1,w}^2+\|\mu\|_{m,w}\|W\|_{m+1,w}\big)
  \le C'(\epsilon+\nu)^2.
\]
This uses $w^2\le Cw$ and no derivatives of $\mu$ above order $m$. The corresponding
$\bar P_{\Phi(p)}$ component in the chosen frames is an invertible matrix close to the
identity. Multiply \eqref{eq:5.14} on the right by its inverse and compose with $\Psi$
to obtain the graph of the pushforward relative to $A$. The inverse has uniformly bounded
$C^{m,\alpha}$ norm. By \eqref{eq:5.7} and \eqref{eq:5.12} the resulting graph has weighted
norm at most $C(\epsilon^2+\nu)$. This proves \eqref{eq:5.13}.
\end{proof}

\clearpage
\section{Iteration of the embeddings}\label{sec:6}

We use Section~\ref{sec:5} to construct smooth embeddings on a decreasing sequence of
neighborhoods of $X$ whose induced complex structures converge to $J$ in the interior.
From here on $D_j$ denotes a domain. Write $R_j=R_0+j$, $D_j=D_{R_j}$, and retain
the value of $k$ fixed in Section~\ref{sec:4}.

\begin{proposition}\label{thm:6.1}
For any sufficiently small $\gamma>0$, one can first take $R_0$ sufficiently large
and then $\delta>0$ sufficiently small to obtain smooth embeddings $F_j$ into $\C^n$
on neighborhoods of $\overline{D_j}$, starting with $F_0=Z$. There are diffeomorphisms
$\Psi_j$ of $D_j$ onto itself with $F_{j+1}=F_j\circ\Psi_j$ on $D_{j+1}$.
With $I_j=F_j^*J_{\st}$ one has
\[
  \|I_j-A_{R_j}\|_{m,w_{R_j};D_j}\le\gamma,\qquad
  \|\Psi_j-\id\|_{m+1,w_{R_j};D_j}\le C\gamma.
\]
On every compact $K\Subset X$ the corresponding unweighted norms of $I_j-J$ and
$\Psi_j-\id$ are $O_K(\gamma e^{-kR_j})$ for large $j$.
\end{proposition}

\noindent\emph{Idea of the proof.}
To estimate the initial error we compare $Z$ with the usual ball coordinates of
the complex hyperbolic model at a fixed large $R_0$. In the induction step the
quadratic estimate absorbs the cost of changing levels. The decay of the weight
on compact subsets then gives the summability needed in Section~\ref{sec:7}.

\subsection{The initial map}\label{sec:6.1}
To start the iteration, extend the real coordinate map $F_0=Z$ of \eqref{eq:3.1}
across the sphere to a neighborhood of $\overline{D_{R_0}}$. Its image on
$D_{R_0}$ is the ball of radius $\sqrt{1+e^{-2R_0}}$. Put $I_0=F_0^*J_{\st}$.

\begin{lemma}\label{thm:6.2}
For every $\gamma>0$ and fixed $k$ one may first choose $R_0$ sufficiently large
and then $\delta>0$ sufficiently small to have
\begin{equation}\label{eq:6.1}
  \|I_0-A_{R_0}\|_{m,w_{R_0};D_{R_0}}\le\gamma.
\end{equation}
\end{lemma}

In the model we rescale the angular coordinates separately in the contact and
circle directions. This gives an estimate in uniform charts which we transfer to
$X$ by Lemma~\ref{thm:2.1}.

\begin{proof}
In complex hyperbolic space $Z$ is the usual ball coordinate. Write $\ell=e^{-2R_0}$
and $T_0(\theta)=i\theta$. Since $Z=\sqrt{1-\ell y}\,\theta$ on the collar, we have
\[
  I_0\partial_y=-\frac{\ell}{2(1-\ell y)}T_0,\qquad
  I_0T_0=\frac{2(1-\ell y)}{\ell}\partial_y.
\]
On the contact distribution of the sphere $I_0$ acts by multiplication by $i$.
Replacing $y$ by $h(y)$ gives $A_{R_0}$ in the model. Rotate the angular center to
the north pole and take, for small $u\in\C^{n-1}$ and $t\in\R$,
\begin{equation}\label{eq:6.2}
  \theta=e^{i\ell t}\big(\sqrt\ell\,u,\sqrt{1-\ell|u|^2}\big),\qquad
  \frac{\lambda}{\ell}=dt+\Im\sum_{a=1}^{n-1}\bar u_a\,du_a,
\end{equation}
where $\lambda=\Im\ang{d\theta,\theta}$ and $\partial_t=\ell T_0$. In particular
the horizontal projection has bounded coefficients and derivatives. At $y=1$ the
tangential part of the ball metric is
\[
  \sinh^2 r\,g_{\mathrm{hor}}+\sinh^2 r\cosh^2 r\,\lambda^2,\qquad
  g_{\mathrm{hor}}=|d\theta|^2-\lambda^2.
\]
Here $g_{\mathrm{hor}}/\ell$ on the $u$ variables is Euclidean up to $O(\ell)$ in
every fixed derivative order, and $\cosh^2 r=1/\ell$. Thus these are uniform charts,
also after extension along the rays. In the frame using $\ell T_0$ the two height
dependent coefficients change by $O(\ell)$ in $C^{m,\alpha}$ when $y$ is replaced
by $h(y)$. The error is supported in the collar, where the weight is bounded below.
Choose $R_0$ large enough that the model error is less than $\gamma/2$.

Keep this $R_0$ fixed. The smooth pointed convergence in the proof of
Lemma~\ref{thm:2.1} holds in exponential coordinates with the chosen unitary frame
at $o$ by smooth dependence of geodesics and their variations on fixed balls and
absence of conjugate points. It gives convergence on $y\ge1$ and, by \eqref{eq:3.3},
on the enlarged domain. The weight on the whole domain now has a positive lower
bound depending on $R_0$. Taking $\delta$ small proves \eqref{eq:6.1} uniformly
in the center.
\end{proof}

\subsection{Uniform estimates for the embeddings}\label{sec:6.2}
We prove Proposition~\ref{thm:6.1} by showing that the bound $\gamma$ is preserved
when passing from $D_j$ to $D_{j+1}$. The change of reference structure contributes
an error supported in a collar where both weights have uniform positive lower
bounds.

\begin{proof}[Proof of Proposition~\ref{thm:6.1}]
Suppose that $F_j$ is a smooth embedding on a neighborhood of $\overline{D_j}$ and put
\[
  I_j=F_j^*J_{\st},\qquad e_j=\|I_j-A_{R_j}\|_{m,w_{R_j};D_j}.
\]
The structure $I_j$ is integrable. For small $e_j$ its graph over the prescribed type
spaces is defined. Apply \eqref{eq:5.11} and set
\begin{equation}\label{eq:6.3}
  F_{j+1}=(F_j\circ\Psi_j)|_{D_{j+1}},\qquad
  I_{j+1}=\big((\Phi_j)_*I_j\big)|_{D_{j+1}}.
\end{equation}
Both formulas extend to a neighborhood of the next closure since
$D_{j+1}\Subset D_{R_j}(1/4)$. Each $F_j$ remains an embedding and
$F_j(D_j)\subset F_0(D_0)$.

Require the two errors in \eqref{eq:3.5} to be at most $\tau$ in their weighted norms
at the respective levels. For the first error the support satisfies $-1\le y_{R_j}\le2$.
For the second, on $D_{j+1}$ we have $-e^{-2}\le y_{R_j}\le2$ on its support and
hence $-1\le y_{R_{j+1}}\le2e^2$. The relevant weights are bounded below there by
fixed positive constants. In particular, on the second support
$w_{R_{j+1}}\ge(2e^2)^{-k/2}$ since $f$ is decreasing. Local comparability gives a
uniform lower bound on all charts meeting the supports. We can thus achieve the
required bounds by decreasing the unweighted tolerance in Lemma~\ref{thm:3.1}.
By \eqref{eq:5.13}, \eqref{eq:5.12} and the comparison following \eqref{eq:3.9},
there is $C_*\ge1$ such that
\begin{equation}\label{eq:6.4}
  e_{j+1}\le C_*(e_j^2+\tau),\qquad
  \|\Psi_j-\id\|_{m+1,w_{R_j};D_j}\le C_*(e_j+\tau).
\end{equation}
This constant includes the full cost of changing levels, in particular the factor
$e^k$ in the interior.

First fix the geometric bounds of Lemma~\ref{thm:3.1} and the chart radii, then
$\beta>\kappa/2$ and $k$ as in Proposition~\ref{thm:4.1}. These choices fix $C_*$
and all smallness thresholds. Choose $\gamma>0$ below these thresholds, accounting
for the uniform upper bound on $w_{R_j}$, with $C_*\gamma\le1/4$. Take
$0<\tau\le\gamma/(4C_*)$. We then choose $R_0$ large, including the requirements
of Section~\ref{sec:7}, and finally take $\delta>0$ small.
Lemmas~\ref{thm:3.1} and~\ref{thm:6.2} give the weighted error bounds and
$e_0\le\gamma$. If $e_j\le\gamma$ then $e_{j+1}\le\gamma/2$, so \eqref{eq:6.3}
is defined for all $j$.

On any compact $K\Subset X$ we have $A_{R_j}=J$, $H_{R_j}=g$ and
$w_{R_j}=e^{k(s-R_j)}$ on a fixed neighborhood for all large $j$. Consequently
\begin{equation}\label{eq:6.5}
  \|I_j-J\|_{C^{m,\alpha}(K)}+\|\Psi_j-\id\|_{C^{m+1,\alpha}(K)}
    \le C_K(\gamma+\tau)e^{-kR_j}.
\end{equation}
Summability on $K$ follows from the decay of $w_{R_j}$ there. The recursion only
needs the uniform bound $e_j\le\gamma$.
\end{proof}

\section{The limiting map and proof of Theorem A}\label{sec:7}

We complete the proof of Theorem~\ref{thm:A}. For each prescribed $o\in X$ and
$0<\eta<1$ we will obtain a holomorphic embedding $F:X\to\B^n$ with
\[
  F(o)=0,\qquad (1-\eta)\B^n\subset F(X)\subset\B^n.
\]

\noindent\emph{Idea of the proof.}
First we show that on every compact coordinate ball the limit of $F_j$ is the
composition of a fixed embedding with a map close to the identity in $C^1$. This
gives injectivity and full rank. We then estimate the displacement on one ball of
radius depending on $\eta$ and apply Brouwer degree to bound the image from within.

\subsection{Injectivity on compact subsets}\label{sec:7.1}
We show that $F_j$ converges in $C^1$ on compact subsets to a holomorphic embedding
$F_\infty$ with image in the closed ball of radius $\sqrt{1+e^{-2R_0}}$. To separate
two points we estimate the composition of the maps $\Psi_j$ starting at an index
chosen after fixing a compact ball containing both points.

Put $\Omega_u=Z^{-1}(u\B^n)$ for $0<u<1$. Fix $0<r_1<r_2<1$. For $l>N$ write
\begin{equation}\label{eq:7.1}
  P_{N,l}=\Psi_N\circ\Psi_{N+1}\circ\cdots\circ\Psi_{l-1},\qquad F_l=F_N\circ P_{N,l}
\end{equation}
on $D_l$. By \eqref{eq:6.5} the numbers
\[
  a_j=\|Z\circ\Psi_j\circ Z^{-1}-\id\|_{C^2(r_2\B^n)}
\]
are defined for all sufficiently large $j$ and summable. Take $N$ so large that
$\Sigma_N=\sum_{j\ge N}a_j<(r_2-r_1)/4$. Use the real coordinates $Z$ on source and
target in the following estimates. Starting on the closed ball of radius $r_1$, all
intermediate images stay in the ball of radius $r_2$. This also holds on the ball
of radius $(r_1+r_2)/2$.

Put $L_N=\exp(\Sigma_N)$. The chain rule gives
\[
  \|dP_{N,l}\|\le L_N,\qquad \|dP_{N,l}-\id\|\le L_N-1,\qquad
  \|d^2P_{N,l}\|\le L_N^3\Sigma_N.
\]
For the last bound a term with the second derivative of $\Psi_j$ has one product
of outer first derivatives and two products of inner first derivatives, each bounded
by $L_N$. From $P_{N,l+1}=P_{N,l}\circ\Psi_l$ and the estimates on the slightly
larger ball we obtain
\[
  \|P_{N,l+1}-P_{N,l}\|_{C^1(r_1\B^n)}\le C a_l.
\]
Thus $P_{N,l}$ converges in $C^1$ on the closed smaller ball to $P_N$, and
$P_N\to\id$ there in $C^1$ as $N\to\infty$. Take $N$ with $\|dP_N-\id\|<1/2$.
Integration on line segments in the convex coordinate ball gives
\begin{equation}\label{eq:7.2}
  |P_N(z)-P_N(z')|\ge\tfrac12|z-z'|,\qquad |z|,|z'|\le r_1.
\end{equation}
It follows from \eqref{eq:7.1} that $F_\infty=\lim_l F_l=F_N\circ P_N$ is
injective with invertible real differential on $\Omega_{r_1}$. Here $F_N$ is a fixed
embedding on a neighborhood of the image of the closed smaller ball. No lower bound
for its smallest singular value uniform in $N$ is needed.

The limits agree on overlapping compact sets and every pair of points belongs
to some $\Omega_{r_1}$. Thus $F_\infty$ is globally injective. Passing to the
limit in $dF_l\circ I_l=J_{\st}\circ dF_l$ using \eqref{eq:6.5} gives holomorphicity.
The differential has complex rank $n$ everywhere, so the local holomorphic inverses
give a global holomorphic inverse on the image. Since $F_l(D_l)\subset F_0(D_0)$,
the image of $F_\infty$ lies in the closed ball of radius $\sqrt{1+e^{-2R_0}}$.

\subsection{Size of the image}\label{sec:7.2}
We now prove the inclusions in Theorem~\ref{thm:A} after translating and rescaling
$F_\infty$. It suffices to bound the displacement from $Z$ by $\eta/32$ on the closed
coordinate ball of radius $1-\eta/4$. For this ball we estimate the composition
from the initial index $N=0$ by taking $R_0$ sufficiently large.

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Fix $0<\eta<1$ and put
\[
  t=1-\eta/4,\qquad t'=(1+t)/2,\qquad t''=(1+t')/2.
\]
Impose $e^{2R_0}(1-(t'')^2)>2$ when choosing $R_0$. Then $H_{R_j}=g$ and
$A_{R_j}=J$ on $\Omega_{t''}$ for every $j$. The auxiliary metric $g_{I_j}$ is
uniformly comparable to $g$ there by \eqref{eq:3.4}. A curve starting in $\Omega_{t'}$
and reaching $\partial\Omega_{t''}$ has $H_{R_j}$-length at least
\[
  d_\eta=\operatorname{arctanh}(t'')-\operatorname{arctanh}(t')>0
\]
up to the first exit. For $p\in\Omega_{t'}$,
$w_{R_j}(p)\le(1-(t')^2)^{-k/2}e^{-kR_j}$. Thus \eqref{eq:6.4} gives
\[
  d_{R_j}(p,\Psi_j(p))\le C(n,t',k)(\gamma+\tau)e^{-kR_j}.
\]
Choose $R_0$ so large that the last bound is less than $d_\eta/4$ already for $j=0$.
Then these images lie in $\Omega_{t''}$ with a fixed positive margin.

On the fixed $g$-ball $\Omega_{t''}$ the coordinate map $Z$ and its inverse have
uniform $C^3$ bounds in geometric charts by Lemma~\ref{thm:2.1} and comparison of
the exponential maps on fixed balls. Using smaller charts within the margin, Taylor's
formula and \eqref{eq:6.4} give
\begin{equation}\label{eq:7.3}
  \sum_{j\ge0}\|Z\circ\Psi_j\circ Z^{-1}-\id\|_{C^2(t'\B^n)}
    \le C(n,\eta,k)(\gamma+\tau)\frac{e^{-kR_0}}{1-e^{-k}}.
\end{equation}
Increase $R_0$ until the right-hand side is less than $\min\{(t'-t)/4,\eta/32\}$
and $\sqrt{1+e^{-2R_0}}\le1+\eta/32$. All these requirements precede the final
choice of $\delta$ for Lemmas~\ref{thm:3.1} and~\ref{thm:6.2}.

Apply the composition estimate with $N=0$ on $t\B^n$. Since $F_0=Z$,
\[
  \sup_{|z|\le t}|F_\infty(Z^{-1}(z))-z|<\eta/32.
\]
For $|q|<t-\eta/32$ the straight line homotopy from the identity to $F_\infty\circ Z^{-1}$
avoids $q$ on $|z|=t$. Its Brouwer degree at $q$ is one. Hence
$(t-\eta/32)\B^n\subset F_\infty(X)$ and $|F_\infty(o)|<\eta/32$. Set
\[
  F=\frac{F_\infty-F_\infty(o)}{1+\eta/8}.
\]
The outer radius is at most $(1+\eta/16)/(1+\eta/8)<1$ and the inner radius is
at least $(1-5\eta/16)/(1+\eta/8)>1-\eta$. The choices are independent of $o$.
This proves Theorem~\ref{thm:A}.
\end{proof}

\clearpage
\appendixformat
\addtocontents{toc}{\protect\setcounter{tocdepth}{2}}
\section{Examples in every dimension and proof of Theorem B}\label{sec:I}

We show that two strictly negative bounds on the sectional curvature, independent of the
dimension, are compatible with the constancy of all bounded holomorphic functions. More
precisely, for each $n\ge2$ we construct a complex structure $J_n$ and a complete
K\"ahler metric $g_n$ on the open real $2n$-ball $X_n$ such that
\[
 -b_*\le K_{g_n}\le-a_*<0,\qquad H^\infty(X_n,J_n)=\C,
\]
where $a_*,b_*$ are independent of $n$.

\smallskip
\noindent\textit{Idea of the proof.}
We first give a criterion for constancy in terms of holomorphic neighborhoods
of a family of disks. The criterion specifies the fiber radii we need at a discrete set of points
and on a sequence of circles. We then construct a metric on one ball which realizes both
estimates and agrees with the complex hyperbolic metric in the regions used to insert further
balls. Finally we prove that the successive insertions preserve completeness and the required
holomorphic neighborhoods.

\subsection{A criterion for the constancy of bounded holomorphic functions}\label{sec:I.1}

We first give a sufficient condition for $H^\infty(X)=\C$ in terms of a family of holomorphic
disks in $X$. At each marked point of a disk we attach $2^{n-1}$ further disks in the directions
specified by \eqref{eq:I.4} and \eqref{eq:I.5}. For the family described below,
Proposition~\ref{thm:I.1} gives $H^\infty(X)=\C$ as soon as the weight at the marked points is
sufficiently small in the sense of \eqref{eq:I.8} and \eqref{eq:I.11}. The smallness required
is independent of the dimension. The proof uses the residue theorem for the first derivatives
and an estimate for the order of vanishing for the higher derivatives.

Throughout this appendix write $q=n-1$ and $\psi(z)=-\log(1-|z|^2)$. We use Euclidean
norms and Hermitian products linear in the first variable. Fix
\[
 Q=64,\qquad S=10,\qquad \alpha_0=\tfrac14,\qquad \eta_0=\tfrac1{10}.
\]
For a sufficiently large integer $k$, put
\begin{equation}\label{eq:I.1}
 k_j=kQ^j,\quad P(z)=\prod_{j=0}^\infty (1-e^S z^{k_j}),\quad
 r_j=e^{-S/k_j},\quad R_j=e^{-1/k_j}.
\end{equation}
Let $A_j$ be the set of $k_j$ zeros of the $j$-th factor on $|z|=r_j$, and let
$A=\bigcup_j A_j$. To compare the values of a holomorphic function at $0$ and on $A$,
we will prove
\begin{align}
 ce^{8(j+1)}&\le |P(z)|\le Ce^{11(j+1)} &&(|z|=R_j),\label{eq:I.2}\\
 ck_je^{8j}&\le |P'(a)|\le Ck_je^{11j} &&(a\in A_j),\label{eq:I.3}
\end{align}
with constants independent of $k,j$.

For unit vectors in $\C^{q+1}$ use the projective distance
\[
 d_{\mathrm{pr}}([v],[w])=\|vv^*-ww^*\|_{\mathrm{op}}=\sqrt{1-|\ang{v,w}|^2}.
\]
The operator norm gives the triangle inequality. Write $p=(p^0,p')\in\C\oplus\C^q$.
Fix $0<\omega_0<1/4$, $s=\omega_0/4$ and $N=2^q$. We require unit vectors
$p_1,\ldots,p_N$ such that
\begin{equation}\label{eq:I.4}
 |p_\nu^0|<\omega_0,\qquad d_{\mathrm{pr}}([p_\nu],[p_\mu])>s
 \qquad(\nu\ne\mu).
\end{equation}
We also require that for all integers $m\ge1$ and $0\le l<2m$, a homogeneous polynomial $H$ of
degree $l$ in $q+1$ variables vanishes identically if
\begin{equation}\label{eq:I.5}
 \partial^\beta H(p_\nu)=0\qquad (|\beta|<m,\ 1\le\nu\le N).
\end{equation}
To obtain these directions, we will use the following bound on the multiplicities of a nonzero
polynomial $R$ in $q$ variables,
\begin{equation}\label{eq:I.6}
 \sum_{x\in\{0,1\}^q}\operatorname{ord}_x R\le2^{q-1}\deg R .
\end{equation}

Let $\phi$ be smooth and real on $\D$, equal to $\psi$ near zero. Suppose that for some
$\eps,C_0>0$,
\begin{align}
 \sup_{|z|=R_j}e^{\phi(z)/2}&\le C_0 k_j^{\eta_0/2} e^{11\alpha_0(j+1)},\label{eq:I.7}\\
 e^{\phi(a)/2}&\le C_0\eps^{\alpha_0}k_j^{\eta_0/2}e^{11\alpha_0j}
 \qquad (a\in A_j).\label{eq:I.8}
\end{align}
For $0<d\le1$ set
\[
 T_d=\{(z,w)\in\D\times\C^q:|w|<de^{-\phi(z)/2}\}.
\]
Choose complex linear isometries $V_\nu:\C^q\to p_\nu^\perp$ onto the indicated hyperplanes.
Consider a rooted tree whose children at each vertex $i$ are $i(a,\nu)$ for $a\in A$
and $1\le\nu\le N$. Suppose that a connected complex $n$-manifold $X$ admits holomorphic
open embeddings $\iota_i:T_d\to X$, one at each vertex, with the same $d>0$.
Call $\iota_i(\D\times\{0\})$ the central disk of $i$. Near $\iota_i(a,0)$
assume that there are common holomorphic coordinates $(u,v)$ in which the parent embedding is
\begin{equation}\label{eq:I.9}
 u=\lambda_a(z-a),\qquad v=e^{b_a(z)}w,\qquad
 \lambda_a\ne0,\quad 2\Re b_a(a)=\phi(a),
\end{equation}
where $b_a$ is holomorphic. In the same coordinates the child embeddings near their centers are
required to be
\begin{equation}\label{eq:I.10}
 (u,v)=p_\nu z'+V_\nu w',\qquad 1\le\nu\le N.
\end{equation}

\begin{proposition}\label{thm:I.1}
For the family of disks above, there is a numerical constant $C_1$, independent of $q,d$,
such that
\begin{equation}\label{eq:I.11}
 C_1 C_0\eps^{\alpha_0} k^{\eta_0/2}<s
\end{equation}
implies $H^\infty(X)=\C$.
\end{proposition}

\smallskip
\noindent\textit{Idea of the proof.}
For $F\in H^\infty(X)$, let $M$ be the supremum of $\|d_w(F\circ\iota_i)(0,0)\|$ over the
vertices $i$. At a mark, the normal derivatives at two child centers control the full differential.
Applying the residue theorem on the parent disk gives
\[
 M\le C_1 s^{-1} C_0\eps^{\alpha_0} k^{\eta_0/2}M.
\]
The small factor $\eps^{\alpha_0}$ comes from the weight at the marks. Once $M=0$, division
by $P$ shows that $F$ is constant on every central disk. Subtract the common constant. If
the least degree in the normal variables is $m$, all $2^q$ directions together give order at
least $2m$ at each mark. This permits division of the degree $m$ term by $P^m$, and the same
growth estimate forces this term to vanish.

\subsubsection{Growth of the product on the disk}\label{sec:I.1.1}
For the residue calculation we need the lower bounds in \eqref{eq:I.2} and \eqref{eq:I.3}.
The upper bounds will give \eqref{eq:I.7} and \eqref{eq:I.8} for the weight constructed in
Section~\ref{sec:I.3}. Both follow by separating the factors in \eqref{eq:I.1} at the index $j$.

For $0<r<1$ the sum $\sum_j e^S r^{k_j}$ is finite. Thus the product converges normally on
compact subsets of $\D$ and $P(0)=1$. All its zeros are simple and $r_j<R_j<r_{j+1}$.
On $|z|=R_j$, the first $j+1$ factors have modulus between $e^9-1$ and $1+e^{10}$.
The tail is bounded above and away from zero since $\sum_{\ell\ge1}e^{10-64^\ell}<1/2$.
This proves \eqref{eq:I.2}. At $a\in A_j$ the earlier factors satisfy the same bounds since
$S-S/Q>9$. The derivative of the vanishing factor has modulus $k_j/|a|$, and the tail estimate
improves. This proves \eqref{eq:I.3}.

\subsubsection{Directions and orders of vanishing}\label{sec:I.1.2}
We choose the directions through a marked point so that a bound on two restrictions of a
linear form controls its norm, and vanishing to order $m$ along all the lines implies vanishing
to order $2m$ at the point. For the second assertion we first use the multiplicity form of the
Schwartz--Zippel lemma on a grid. The Baire category theorem then allows us to impose the
separation condition \eqref{eq:I.4} as well.

\begin{lemma}\label{thm:I.2}
For every $0<\omega_0<1/4$ and $q\ge1$ one can choose $N=2^q$ unit vectors satisfying
\eqref{eq:I.4} for which \eqref{eq:I.5} implies $H=0$ simultaneously for all $m\ge1$ and
$0\le l<2m$.
\end{lemma}
\begin{proof}
We prove uniqueness first at the directions of the grid $\{0,1\}^q$. A density argument then
allows us to impose \eqref{eq:I.4}.

Estimate \eqref{eq:I.6} is the multiplicity form of the Schwartz--Zippel lemma
\cite[Lemma~2.7]{ref5}. We include the proof for this grid. For $q=1$ count the roots.
In higher dimension write $R(X,t)=\sum_{j=0}^r R_j(X)t^j$ with $R_r\ne0$.
For fixed $x\in\{0,1\}^{q-1}$ put $a_x=\operatorname{ord}_x R_r$.
Choose an $X$-derivative of order $a_x$ nonzero on $R_r$ at $x$. Applied to $R$ at $X=x$,
this gives a polynomial of degree $r$ in $t$ whose order at $b$ is at least
$\operatorname{ord}_{(x,b)}R-a_x$. Hence
\[
 \operatorname{ord}_{(x,0)} R+\operatorname{ord}_{(x,1)} R\le r+2a_x.
\]
Sum over $x$ and apply induction to $R_r$, using $\deg R_r\le\deg R-r$.
This gives \eqref{eq:I.6}.

Take the unit vectors proportional to $(1,x)$ for $x\in\{0,1\}^q$. By homogeneity,
\eqref{eq:I.5} implies that $R(X)=H(1,X)$ has order at least $m$ at each grid point.
If $H\ne0$ then $R\ne0$, contradicting $2^qm>2^{q-1}l$ and \eqref{eq:I.6}.
For each fixed $(m,l)$, the linear map in \eqref{eq:I.5} therefore has a minor of full
column rank at this configuration. Its squared modulus is real analytic on the connected
product of $N$ unit spheres. The nonvanishing set is open and dense. By the Baire category
theorem the maps are simultaneously injective on a dense set.

It remains to see that \eqref{eq:I.4} defines a nonempty open set. For normalized spherical
measure, $|p^0|^2$ has density $q(1-t)^{q-1}$ on $[0,1]$, as follows by normalizing a complex
Gaussian vector. Thus $|p^0|<\omega_0$ holds on a set of measure
$1-(1-\omega_0^2)^q\ge\omega_0^2$. By unitary invariance a closed projective ball of
radius $s$ has preimage of measure $s^{2q}$. Since $Ns^{2q}=(\omega_0^2/8)^q<\omega_0^2$,
we can choose the vectors successively outside the closed balls already excluded. Intersect
the resulting open set with the dense set above.
\end{proof}

\begin{lemma}\label{thm:I.3}
Let $p_\nu$ be as in Lemma~\ref{thm:I.2}. If a complex linear form $\ell$ satisfies
$\|\ell|_{p_\nu^\perp}\|\le M$ for $\nu=1,2$, then $\|\ell\|\le3M/s$.
If a holomorphic germ $G$ at zero belongs to $I(\C p_\nu)^m$ for every $\nu$, where
$I$ denotes the ideal of the line, then $\operatorname{ord}_0G\ge2m$.
\end{lemma}
\begin{proof}
Write the vector representing $\ell$ as $ap_1+v$, with $v\perp p_1$. Then $|v|\le M$.
Projection onto $p_2^\perp$ gives $s|a|\le2M$, proving the first assertion.
For the second write $G=\sum_l H_l$ in homogeneous terms. For $|\beta|<m$ we have
$\partial^\beta G(tp_\nu)=0$ near $t=0$. Comparing coefficients of $t^{l-|\beta|}$
gives \eqref{eq:I.5} for each $H_l$, since derivatives of order greater than $l$ vanish
automatically. Apply Lemma~\ref{thm:I.2} to $l<2m$.
\end{proof}

\subsubsection{Vanishing of the normal derivatives}\label{sec:I.1.3}
We now prove Proposition~\ref{thm:I.1}. The first step gives zero differential at every mark.
In the residue sum the number of marks on the $j$-th circle cancels the factor $k_j$ in
\eqref{eq:I.3}. The remaining exponential decay also controls division by $P^m$ in the
higher order argument.

\begin{proof}[Proof of Proposition~\ref{thm:I.1}]
For $F\in H^\infty(X)$ set $F_i=F\circ\iota_i$ and $f_i(z)=d_wF_i(z,0)\in(\C^q)^*$.
Cauchy's inequality on each complex line in the fiber gives
$M=\sup_i\|f_i(0)\|\le d^{-1}\|F\|_\infty$. At $\iota_i(a,0)$ the restriction of
$dF$ in $(u,v)$ to $p_\nu^\perp$ has norm $\|f_{i(a,\nu)}(0)\|$ by \eqref{eq:I.10}.
Lemma~\ref{thm:I.3} and \eqref{eq:I.9} give the first estimate below. The second follows
by the same fiberwise Cauchy inequality.
\begin{equation}\label{eq:I.12}
 \|f_i(a)\|\le(3/s)e^{\phi(a)/2}M,\qquad
 \|f_i(z)\|\le d^{-1}e^{\phi(z)/2}\|F\|_\infty.
\end{equation}
Integrate $f_i(z)/(zP(z))$ on $|z|=R_j$. By \eqref{eq:I.2}, \eqref{eq:I.7} and
\eqref{eq:I.12}, the norm of the integral tends to zero since
$\vartheta=8-11\alpha_0-(\eta_0/2)\log Q>0$. At the poles, \eqref{eq:I.3},
\eqref{eq:I.8} and \eqref{eq:I.12} give
\[
 \sum_{a\in A_j}\left\|\frac{f_i(a)}{aP'(a)}\right\|
 \le Cs^{-1} C_0\eps^{\alpha_0} k^{\eta_0/2} e^{-j\vartheta}M.
\]
Here there are $k_j$ terms and the numbers $|a|$ have a common positive lower bound.
By the residue theorem and absolute convergence,
\[
 f_i(0)=-\sum_{a\in A}\frac{f_i(a)}{aP'(a)},\qquad
 M\le C_1 s^{-1} C_0\eps^{\alpha_0} k^{\eta_0/2}M.
\]
Thus $M=0$ by \eqref{eq:I.11}, and Lemma~\ref{thm:I.3} gives $dF=0$ at every mark.

Set $A_i^F(z)=F_i(z,0)$. Then $(A_i^F)'/P$ is holomorphic on $\D$. Its modulus on
$|z|=R_j$ is bounded by $C\|F\|_\infty k_j e^{-8(j+1)}$ by Cauchy's inequality on the
disk and \eqref{eq:I.2}. Since $\log Q<8$, the maximum principle shows that $A_i^F$ is
constant. Each child meets its parent, so we can subtract a common constant from $F$.

Suppose $F$ is still nonzero. Expand $F_i(z,w)=\sum_{l\ge1}F_{i,l}(z,w)$ in homogeneous
terms of degree $l$ in $w$. Let $m\ge1$ be the least degree with a nonzero term at some
vertex. It exists by the identity theorem. Along every central disk $F$ belongs locally
to the $m$-th power of the ideal of the disk. At a mark apply Lemma~\ref{thm:I.3} to
the child lines in \eqref{eq:I.10}. Since \eqref{eq:I.9} is invertible, this gives
\begin{equation}\label{eq:I.13}
 \operatorname{ord}_{(a,0)}F_i\ge2m.
\end{equation}
Each coefficient of $F_{i,m}$ therefore vanishes to order at least $m$ in $z-a$.
For every unit vector $e\in\C^q$, $F_{i,m}(z,e)/P(z)^m$ is holomorphic.
On $|z|=R_j$, Cauchy's estimate on $w=\zeta e$ bounds its modulus by
\[
 \|F\|_\infty
 \left(\frac{C_0 k_j^{\eta_0/2} e^{11\alpha_0(j+1)}}{cd\,e^{8(j+1)}}\right)^m
 \longrightarrow0.
\]
The maximum principle gives $F_{i,m}=0$ for every $i$, a contradiction.
\end{proof}

\subsection{Real sectional curvature of a Hartogs metric}\label{sec:I.2}

We give a sufficient condition for the Hartogs metric below to have negative real sectional
curvature. Lemma~\ref{thm:I.4} expresses this condition in terms of two functions on the
disk and the fiber variable $t$. Lemma~\ref{thm:I.5} reduces the curvature bounds in
arbitrary dimension to the case of at most three complex fiber directions.

For smooth real functions $\beta,\phi$ on $\D$ consider
\begin{equation}\label{eq:I.14}
 K(z,w)=\beta(z)-\log(1-t),\qquad t=e^{\phi(z)}|w|^2<1,\qquad w\in\C^q.
\end{equation}
Write $\LL=\partial_z\partial_{\bar z}$ and assume $G=\LL\beta>0$, $h=\LL\phi>0$.
We can choose $\beta$ locally for a given $G$. Put
\[
 p=G/h,\quad x=t/(1-t),\quad U=x(1+x),\quad H=G+xh,\quad Dw=dw+w\phi_z\,dz.
\]
Differentiating \eqref{eq:I.14} gives the Hermitian form
\begin{equation}\label{eq:I.15}
 H|dz|^2+\frac{e^\phi}{1-t}|Dw|^2+\frac{e^{2\phi}}{(1-t)^2}|\ang{Dw,w}|^2.
\end{equation}

\begin{lemma}\label{thm:I.4}
Suppose $p\ge1$. A sufficient condition for strictly negative sectional curvature at
a point, for every $q\ge1$, is
\begin{equation}\label{eq:I.16}
 p\frac{\LL\log G}{h}+x\frac{\LL\log h}{h}
 -\frac{|\partial_z\log p|^2}{2h}-1+\frac{x^3}{p+x}>0.
\end{equation}
\end{lemma}

\smallskip
\noindent\textit{Idea of the proof.}
A holomorphic change in the fiber removes the pure first and second derivatives of $\phi$
at the base point. After rotating the fiber, the mixed curvature distinguishes only the
direction of $w$. We express the negative of the real curvature numerator as a quadratic
form on Hermitian matrices. Completing squares in the vertical and off-diagonal blocks leaves
one scalar coefficient. Estimate \eqref{eq:I.16} gives its positivity. A totally geodesic
slice then reduces quantitative curvature bounds to fiber dimensions at most three.

\subsubsection{Curvature in the horizontal and vertical directions}\label{sec:I.2.1}
To estimate the real sectional curvature we need the component formulas in \eqref{eq:I.17}.
We will derive them directly from the potential after a holomorphic change of the fiber
coordinates. Write $C=-R$ in complex components. With $(g_{i\bar j})$ the Hermitian
matrix of \eqref{eq:I.15}, we have
\[
 C_{i\bar j k\bar l}=K_{ik\bar j\bar l}-
 \sum_{a,b} K_{ik\bar b}g^{a\bar b} K_{a\bar j\bar l}.
\]
Changing $w$ to $e^{b(z)}w$ for a holomorphic $b$ replaces $\phi$ by $\phi-2\Re b$.
Arrange $\phi=\phi_z=\phi_{zz}=0$ at the base point and rotate the fiber to
$w=(\sqrt t,0,\ldots,0)$. Use the horizontal vector $\partial_z$ of length $\sqrt H$
and the unitary vertical frame $(1-t)\partial_{w_1},\ \sqrt{1-t}\,\partial_{w_j}$ for
$j>1$. At $t=0$ any first direction works. Up to the K\"ahler symmetries and conjugation,
the only possibly nonzero components are
\begin{equation}\label{eq:I.17}
\begin{aligned}
 C_{z\bar z z\bar z}&=A=H\LL\log H+2Uh^2,\\
 C_{z\bar z z\bar j}&=B\delta_{1j},\qquad
 B=\sqrt U\,\frac{Gh}{H}\partial_z\log(h/G),\\
 (C_{z\bar z i\bar j})_{i,j=1}^q&=\mathcal D=\operatorname{diag}(D,E,\ldots,E),\\
 D&=h\left(1+2x-\frac{U}{p+x}\right),\qquad E=h(1+x),\\
 C_{i\bar j k\bar l}&=\delta_{ij}\delta_{kl}+\delta_{il}\delta_{kj}
 \qquad (i,j,k,l\text{ vertical}).
\end{aligned}
\end{equation}
Here $\LL\log H$ differentiates $G+xh$ at fixed $x$. We verify these identities by first
separating the terms with only vertical derivatives.

Over the chosen base point $K_z=\beta_z$ and $K_{zz}=\beta_{zz}$ as functions on the
whole fiber. All their vertical derivatives vanish. Thus $C_{z\bar i z\bar j}=
C_{z\bar i j\bar k}=0$ for vertical indices, and the vertical curvature is that of the ball.
Before setting $\phi_z=0$ we have
\[
 K_{z\bar z}=G+xh+U|\phi_z|^2,\qquad x_z=U\phi_z.
\]
At the point $x_{z\bar z}=Uh$. The terms $xh$ and $U|\phi_z|^2$ each contribute $Uh^2$
to the fourth derivative, giving
\[
 K_{zz\bar z}=G_z+xh_z,\qquad K_{zz\bar z\bar z}=\LL G+x\LL h+2Uh^2.
\]
The mixed components in the coordinate frame are
\[
 C_{z\bar z z\bar j}=x_{\bar j}\left(h_z-\frac{(G_z+xh_z)h}{H}\right),
 \qquad C_{z\bar z i\bar j}=hx_{i\bar j}-\frac{h^2}{H}x_i x_{\bar j}.
\]
In the unitary vertical frame $\partial x$ has components $(\sqrt U,0,\ldots,0)$ and its
Levi matrix has diagonal $(1+2x,1+x,\ldots,1+x)$. Substitution proves \eqref{eq:I.17}.

\subsubsection{Negativity of the real sectional curvatures}\label{sec:I.2.2}
We now prove Lemma~\ref{thm:I.4}. The main estimate is a lower bound for the horizontal
coefficient after the other blocks have been eliminated. We keep the dependence on the fiber
height $x$ in this estimate to obtain a condition on the base alone.

\begin{proof}[Proof of Lemma~\ref{thm:I.4}]
For real vectors $U_1=Z+\bar Z$ and $U_2=T+\bar T$ with $(1,0)$ parts $Z,T$, put
$Y^{i\bar j}=\ii(Z^i\overline{T^j}-T^i\overline{Z^j})$. The K\"ahler type symmetries give
\begin{equation}\label{eq:I.18}
 -g(R(U_1,U_2)U_2,U_1)=\sum_{i,j,k,l} C_{i\bar j k\bar l}Y^{i\bar j}Y^{k\bar l}.
\end{equation}
Indeed the first two entries in the curvature tensor contribute
$Z^i\overline{T^j}-T^i\overline{Z^j}$, and the reversed last pair contributes
$T^k\overline{Z^l}-Z^k\overline{T^l}$. Their product is $Y^{i\bar j}Y^{k\bar l}$.
In a unitary frame a real orthonormal pair has $|Z|^2=|T|^2=1/2$ and $\Re\ang{Z,T}=0$, so
\[
 \|Y\|_{\mathrm{HS}}^2=\tfrac12+2|\ang{Z,T}|^2\in[1/2,1].
\]

In the frame of \eqref{eq:I.17} write
\[
 Y=\begin{pmatrix}a&\xi^*\\ \xi&W\end{pmatrix},\qquad
 a\in\R,\quad \xi\in\C^q,\quad W=W^*.
\]
Since $Y^{z\bar1}=\bar\xi_1$, the right side of \eqref{eq:I.18} equals
\begin{equation}\label{eq:I.19}
 Aa^2+2a\tr(\mathcal D W)+(\tr W)^2+\tr(W^2)
 +2\xi^*\mathcal D\xi+4a\Re(B\bar\xi_1).
\end{equation}
Let $\Pi_1$ be the projection onto the first vertical direction.
Since $\mathcal D=EI+(D-E)\Pi_1$, the three terms involving $W$ equal
\[
 (\tr W+aE)^2+\tr\big((W+a(D-E)\Pi_1)^2\big)-a^2\big(E^2+(D-E)^2\big).
\]
This identity holds also for $q=1$. Since $D-E=hx(p-1)/(p+x)\ge0$ and $E>0$, the terms
involving $\xi$ are at least $-2a^2|B|^2/D$ by completing the square.
For $a=0$ the form is positive for $Y\ne0$. Thus it suffices to prove
\begin{equation}\label{eq:I.20}
 A-E^2-(D-E)^2-2|B|^2/D>0.
\end{equation}
At fixed $x$ we have
\[
 H\LL\log H=G\LL\log G+xh\LL\log h+\frac{xGh}{H}|\partial_z\log p|^2.
\]
After dividing the left side of \eqref{eq:I.20} by $h^2$, the coefficient
of $|\partial_z\log p|^2/h$ is
\[
 \frac{xp(x^2-p)}{(p+x)((1+2x)p+x^2)}\ge-\frac{x}{1+2x}\ge-\frac12.
\]
The remaining algebraic terms are
\[
 2U-\frac{E^2+(D-E)^2}{h^2}=-1+\frac{x^3}{p+x}+\frac{x^2(px+2p-1)}{(p+x)^2}.
\]
The last fraction is nonnegative, so \eqref{eq:I.16} proves \eqref{eq:I.20}.
\end{proof}

For fixed $b_0,C>0$, a sufficient condition on the base for \eqref{eq:I.16} at every height is
\begin{equation}\label{eq:I.21}
 \frac{\LL\log G}{h}\ge b_0,\quad
 \frac{\LL\log h}{h}\ge-C,\quad
 \frac{|\partial_z\log p|^2}{h}\le b_0 p,\quad p\ge p_*(b_0,C).
\end{equation}
Indeed for $x\le p$ the loss $Cx-x^3/(2p)$ is at most $C'\sqrt p$.
For $x\ge p$ use $x^3/(p+x)\ge x^2/2$. In either range $b_0p/2$ absorbs the loss and
the constant in \eqref{eq:I.16} for sufficiently large $p$.

\subsubsection{Bounds independent of the fiber dimension}\label{sec:I.2.3}
To obtain the same curvature interval for every $q$, we reduce estimates on real planes
to estimates on slices. We will also use this reduction after changing the potential in
Section~\ref{sec:I.4}.

\begin{lemma}\label{thm:I.5}
Suppose a potential on a domain invariant under the unitary action in the fibers depends
only on $z$ and $|w|^2$. Positivity of its Levi form and comparison with another such form
can be checked on the intersections with $\C\oplus L$, where $L\subset\C^q$ is a complex
linear subspace of dimension at most two. For a positive form, every real sectional curvature
occurs on such a slice with $\dim_\C L\le3$.
\end{lemma}
\begin{proof}
The slice must contain the point and the tangent vectors in question. For a tangent
vector at $(z,w)$, take the complex span of $w$ and the vertical component of that vector.
For a real plane take the span of $w$ and the vertical components of two generators. Enlarge
the zero space to a line if necessary. Restriction to the domain in $\C\oplus L$ gives the
original form on these vectors. This submanifold is totally geodesic, since it is the fixed
point set of the isometry acting by $-I$ on $L^\perp$ and by the identity on $\C\oplus L$.
The restricted potential has the same scalar expression.
\end{proof}

\subsection{Construction of the metric on one ball}\label{sec:I.3}

Our purpose is to realize the weight estimates \eqref{eq:I.7} and \eqref{eq:I.8}
by a negatively pinched metric.
We work on the smooth unit ball with coordinates $(z,\omega)\in\C\oplus\C^q$.
Give it complex coordinates $(z,w)$ by the diffeomorphism onto $T_1$ defined by
\begin{equation}\label{eq:I.22}
 w=e^{(\psi(z)-\phi(z))/2}\omega .
\end{equation}
Fix four radii $1/2<\rho_0<\rho_1<\rho_2<\rho_3<1$.
We will choose their values in Section~\ref{sec:I.5}.
Write $g_0=\LL\psi=(1-|z|^2)^{-2}$ for the disk coefficient.

\begin{proposition}\label{thm:I.6}
There are numerical constants $0<\gamma<1$, $\Lambda>1$ and $\sigma>0$ with
the following properties. For all sufficiently small $\eps>0$ depending on the radii,
one can choose $G$ and $\phi$ in \eqref{eq:I.14}, with $G\ge cg_0>0$ and
$h=\LL\phi>0$, so that
\begin{enumerate}
\item[\textup{(i)}] On $|z|\le\rho_1$ the complex structure is standard and the metric
has potential $-\log(1-|z|^2-|\omega|^2)$.
\item[\textup{(ii)}] The metric has two-sided strictly negative sectional curvature bounds
independent of $q$ for the fixed parameters.
\item[\textup{(iii)}] With $k$ as in \eqref{eq:I.24}, the weight satisfies \eqref{eq:I.7}
and \eqref{eq:I.8} with $C_0$ independent of $q,\eps$ for the fixed radii.
\item[\textup{(iv)}] At each $a\in A_j$, in the coordinate $\xi=k_j(z-a)/\eps$ on
$|\xi|<\sigma$, the function $\phi+\log(1-\alpha_0|\xi|^2)$ is harmonic.
The coefficient $G^{(\xi)}=G|dz/d\xi|^2$ has a uniform $C^4$ bound on this disk
independent of the radii.
\end{enumerate}
\end{proposition}

\noindent\textit{Idea of the proof.}\enspace
Away from the marks, adding $\alpha_0\log|P|^2$ to a radial weight gives the
required growth on the circles $|z|=R_j$ without changing its Levi form there.
Near a zero use $y=k_j(z-a)$ and replace $\log|y|^2$ by $\log(|y|^2+\eps^2)$.
This supplies the factor $\eps^{\alpha_0}$ at the mark but adds a term of order
$\eps^{-2}$ to $h^{(y)}$. We add a small multiple of the same logarithm to $\log G$,
choosing the size of $G$ so that \eqref{eq:I.21} holds and $G^{(\xi)}$ stays bounded.
A final change on the $\xi$-disk gives the harmonicity in (iv).
It is this uniform disk that we will use to insert a new ball.

\subsubsection{The metric away from the marks}\label{sec:I.3.1}
We first obtain the standard metric on $|z|\le\rho_1$ and verify \eqref{eq:I.16}
outside the marked disks. We vary the base coefficient before decreasing the Levi
form of the radial weight. This makes the ratio $p=G/h$ large by the time the
weight starts to change.

Choose a smooth radial $h_b$ between $\eta_0g_0$ and $g_0$, equal to $g_0$
through radius $\rho_2$ and to $\eta_0g_0$ from radius $\rho_3$ onwards.
Solve $\LL\phi_b=h_b$ radially with $\phi_b=\psi$ on $|z|\le\rho_2$.
Integration of the radial equation gives
\begin{equation}\label{eq:I.23}
 \phi_b=\eta_0\psi+C_2+C_3\log|z|\qquad (|z|\ge\rho_3).
\end{equation}
Here $C_2,C_3$ may depend on the radii. For $0<\gamma<1$ and $\Lambda>1$,
to be fixed below, put
\begin{equation}\label{eq:I.24}
 L=\log(\Lambda\eps^{-2-2\gamma}),\qquad k=\lceil L^2\rceil,\qquad G_b=g_0e^{Lf},
\end{equation}
where
\[
 f(z)=\begin{cases}
  0,& |z|\le\rho_1,\\
  \exp\big(4/(1-\rho_1^2)-4/(|z|^2-\rho_1^2)\big),& |z|>\rho_1 .
 \end{cases}
\]
This smooth function equals one at $|z|=1$ and satisfies $\LL f\ge0$ and
$f\LL f\ge|\partial_z f|^2/2$. Indeed, in the variable $v=|z|^2-\rho_1^2>0$
one has $ff''/(f')^2=1-v/2$ and $\LL f=f'+|z|^2 f''$.

Choose a smooth radial cutoff $\chi_0$ equal to zero through $\rho_2$ and one
from $\rho_3$ onwards. Away from the disks specified below set
\begin{equation}\label{eq:I.25}
 \phi=\phi_b+\alpha_0\chi_0\log|P|^2,\qquad G=G_b .
\end{equation}
For small $\eps$ the marks lie beyond $\rho_3$, and $\log|P|^2\to0$ in $C^4$
on $|z|\le\rho_3$ by uniform convergence to zero on a slightly larger fixed disk
and harmonicity there. On $|z|\le\rho_1$ we have $w=\omega$ and can take $\beta=\psi$.
Formula \eqref{eq:I.14} then gives the potential in (i).

On $|z|\le\rho_2$, we have $h=g_0$, $p=e^{Lf}$, and
\[
 e^{Lf}L\LL f\ge L^2|\partial_z f|^2/2 .
\]
This follows from $e^{Lf}\ge Lf$. Since $\LL\log g_0=2g_0$, the left side of
\eqref{eq:I.16} is at least $2p-1$. On the remaining region of \eqref{eq:I.25},
$h=h_b$ up to an error tending to zero in $C^2$ on the fixed transition annulus. Thus
\[
 h\asymp g_0,\quad \LL\log h\ge-Ch,\quad \LL\log G\ge2g_0,\quad
 |\partial_z\log p|^2/h\le C(1+L^2).
\]
As $\eps\to0$ with the radii fixed, $p\ge c\exp(Lf(\rho_2))$ gives \eqref{eq:I.21}.

\subsubsection{Regularization near the zeros of the product}\label{sec:I.3.2}
Near each zero we need a smooth weight with the harmonicity in (iv) and a positive
Levi form throughout the transition. We first remove the logarithmic singularity
on the $y$-disk. On the smaller $\xi$-disk the further change of weight will have
small second derivatives.

For $a\in A_j$ put $y=k_j(z-a)$, $r=|y|$. The disks $r\le1$ are disjoint for
large $k$, lie beyond $\rho_3$ and miss every circle $|z|=R_i$. In units of $1/k_j$,
the same-circle spacing tends to $2\pi$, the radial gap to the next marks tends
to $S(1-1/Q)$, and the gaps to the two adjacent integration circles tend to
$Q-S$ and $S-1$, omitting the first gap for $j=0$. The errors are $O(1/k_j)$.

For a metric coefficient $F$ write $F^{(y)}=F(z)|dz/dy|^2$, and use the same
convention in other coordinates. In particular $g_0^{(y)}=k_j^{-2}g_0(z)$.
The identity
\begin{equation}\label{eq:I.26}
 k_j(1-|z|^2)=k_j(1-e^{-2S/k_j})-2\Re(\bar a y)-|y|^2/k_j
\end{equation}
gives numerical positive lower and upper bounds for $g_0^{(y)}$ and bounds
on all fixed orders of its derivatives. With the radii fixed,
\[
 \|L(f-1)\|_{C^4_y}\le C_\rho L/k\longrightarrow0
\]
uniformly in $j,a$. In particular, we can require the left side to be at most
one by taking $\eps$ sufficiently small after choosing the radii.

Let $\chi$ be smooth, equal to one on $[0,1/3]$, zero on $[2/3,\infty)$ and
between zero and one. In each marked disk replace \eqref{eq:I.25} by
\begin{align}
 \log G&=\log G_b+\gamma\chi(r)\log(r^2+\eps^2),\label{eq:I.27}\\
 \phi&=\phi_b+\alpha_0\log|P|^2+\alpha_0\chi(r)\log(1+\eps^2/r^2).\label{eq:I.28}
\end{align}
For $r<1/3$ the last two terms in \eqref{eq:I.28} combine to give the smooth function
$\alpha_0\log|P/y|^2+\alpha_0\log(r^2+\eps^2)$. On $1/3\le r\le2/3$ the last term
of \eqref{eq:I.28} is $O(\eps^2)$ in $C^4_y$. The derivatives through order two of
$\chi(r)\log(r^2+\eps^2)$ are bounded on this annulus.
Here $\LL_y=\partial_y\partial_{\bar y}$. Since $\LL_y\log G_b^{(y)}\ge2g_0^{(y)}$,
we can fix $\gamma>0$ so small that $\LL_y\log G^{(y)}\ge g_0^{(y)}$ there.

Set $\xi=y/\eps$ and take a smooth cutoff $\chi_1(|\xi|)$ equal to one through
radius $\sigma$ and zero from $2\sigma$ onwards, by dilation of a fixed function.
Add to \eqref{eq:I.28} on its support
\begin{equation}\label{eq:I.29}
 \chi_1(|\xi|)\big[-\log(1-\alpha_0|\xi|^2)
 -\alpha_0\log(1+|\xi|^2)+\phi_b(a)-\phi_b(z)\big].
\end{equation}
The sum of the logarithmic terms vanishes to fourth order at zero. After cutoff
its $C^2_\xi$ norm is $O(\sigma^2)$. By \eqref{eq:I.23} and \eqref{eq:I.26} the
other terms after cutoff have $C^4_\xi$ norm at most $C_\sigma(\eps+|C_3|\eps/k_j)$.
Before this change the coefficient on $|\xi|\le2\sigma$ is
\[
 h^{(\xi)}=\alpha_0(1+|\xi|^2)^{-2}+\eps^2\eta_0g_0^{(y)} .
\]
Fix $\sigma>0$ independently of the radii, then take $\eps$ small, to keep
$h^{(\xi)}$ bounded below by a positive numerical constant and bounded in $C^2_\xi$.
For $|\xi|<\sigma$ we have
\[
 \phi+\log(1-\alpha_0|\xi|^2)=\phi_b(a)+\alpha_0\log|P/y|^2+\alpha_0\log\eps^2.
\]
This is harmonic. In these coordinates \eqref{eq:I.27} gives
\[
 G^{(\xi)}=\eps^2e^L\eps^{2\gamma}g_0^{(y)}e^{L(f-1)}(1+|\xi|^2)^\gamma.
\]
The first three factors have product $\Lambda$. The bounds following \eqref{eq:I.26}
now give the assertion about $G^{(\xi)}$ in (iv) once we fix $\Lambda$.

\subsubsection{Bounds on the sectional curvatures}\label{sec:I.3.3}
We prove the two-sided bounds in (ii). First we verify \eqref{eq:I.21} on the
marked disks by comparing both $h^{(y)}$ and $\LL_y\log G^{(y)}$ with the Levi
derivative of the regularized logarithm. We then separate bounded fiber heights
from the limit $t\to1$ in the curvature formula.

Set $J_\eps=\eps^2/(r^2+\eps^2)^2$. We claim that on $r\le1$,
\begin{align}
 c(1+J_\eps)&\le h^{(y)}\le C(1+J_\eps),&
 \LL_y\log h^{(y)}&\ge-Ch^{(y)},\label{eq:I.30}\\
 \LL_y\log G^{(y)}&\ge c(1+J_\eps),&
 G^{(y)}&\ge c\Lambda\eps^{-2},\label{eq:I.31}\\
 |\partial_y\log p|&\le C/\eps .&&\label{eq:I.32}
\end{align}
The constants depend only on the fixed cutoffs, $\gamma,\sigma$ and the numerical
parameters, once $\eps$ is sufficiently small for the chosen radii and $\Lambda$.

Outside the support of \eqref{eq:I.29} and for $r<1/3$,
$h^{(y)}=\eta_0g_0^{(y)}+\alpha_0 J_\eps$. For a sum of positive terms
the logarithmic Levi derivative equals the weighted average of their logarithmic
Levi derivatives plus the nonnegative variance of their logarithmic first derivatives,
with weights proportional to the terms. Apply this identity with $\LL_y\log J_\eps=-2J_\eps$.
On $|\xi|\le2\sigma$, \eqref{eq:I.30} follows by rescaling the bounds for $h^{(\xi)}$.
The outer annulus has a uniform positive lower bound for $h^{(y)}$ and bounded derivatives.
These arguments also give $|\partial_y\log h^{(y)}|\le C/\eps$. For \eqref{eq:I.31}
use $\LL_y\log(r^2+\eps^2)=J_\eps$ where $\chi=1$, and the choice of $\gamma$ on
the transition. The exponential of the added term in \eqref{eq:I.27} is at least
$\eps^{2\gamma}$, and $e^{Lf}\ge e^{L-1}$. Differentiating \eqref{eq:I.27} gives
\eqref{eq:I.32}.

Consequently
\[
 p\ge c\Lambda,\qquad \frac{\LL_y\log G^{(y)}}{h^{(y)}}\ge b_0>0,\qquad
 \frac{|\partial_y\log p|^2}{h^{(y)}}\le \frac C\Lambda p .
\]
Fix $\Lambda$ large enough for \eqref{eq:I.21} with a strict margin.
This choice is independent of the radii. Lemma~\ref{thm:I.4} now applies on
the whole ball. The construction also gives $G\ge cg_0$ there.

It remains to bound the sectional curvatures away from zero and from $-\infty$,
uniformly in $q$. By Lemma~\ref{thm:I.5} we may assume $1\le q\le3$.
For fixed admissible parameters, $p$ is bounded above and
\[
 \frac{\LL\log G}{h},\qquad \frac{\LL\log h}{h},\qquad
 \frac{\partial_z\log p}{\sqrt h}
\]
are bounded by the preceding formulas, including on the exterior where $\log|P|^2$
is harmonic off its zeros. For bounded $x$, \eqref{eq:I.16} has a uniform positive margin.
In a unitary frame the varying coefficients in \eqref{eq:I.17} are
$A/H^2,B/H^{3/2},D/H,E/H$. Since $D/H$ stays positive and $H/h=p+x$ is bounded
on this range, the completed squares in the proof of Lemma~\ref{thm:I.4} give
a positive definite form on the compact closure of these data.

As $x\to\infty$, uniformly in the base,
\begin{equation}\label{eq:I.33}
 \frac A{H^2}\to2,\qquad \frac B{H^{3/2}}\to0,\qquad
 \frac DH=1-\frac{p(p-1)}{(p+x)^2}\to1,\qquad \frac EH\to1 .
\end{equation}
The limiting form in \eqref{eq:I.19} in the unitary frame is
$(\tr Y)^2+\tr(Y^2)$, which is positive definite. The bounds on $\|Y\|_{\mathrm{HS}}$
following \eqref{eq:I.18} therefore give common two-sided negative bounds
in these three dimensions, hence for every $q$.

\subsubsection{Growth of the weight on the circles and at the marked points}\label{sec:I.3.4}
We finish the proof of Proposition~\ref{thm:I.6} by checking (iii).
Both estimates follow from the same radial growth. At a mark we use the derivative
of the product in place of its value, keeping the factor supplied by regularization.

\begin{proof}[Conclusion of the proof of Proposition~\ref{thm:I.6}]
For $a\in A_j$ and $|z|=R_j$ we have $1-|a|^2\asymp k_j^{-1}$ and
$1-|z|^2\asymp k_j^{-1}$, respectively. The changes leave the integration
circles unaffected. Equations \eqref{eq:I.2}, \eqref{eq:I.23} and \eqref{eq:I.25}
give \eqref{eq:I.7}. Since $P/y$ takes the value $P'(a)/k_j$ at $a$,
\eqref{eq:I.28} and \eqref{eq:I.29} give the exact identity
\begin{equation}\label{eq:I.34}
 e^{\phi(a)/2}=e^{\phi_b(a)/2}
 \left(\eps\,\frac{|P'(a)|}{k_j}\right)^{\alpha_0}.
\end{equation}
Thus \eqref{eq:I.3} gives \eqref{eq:I.8} with $C_0$ independent of $q,\eps$
for fixed radii. Parts (i), (iv) and (ii) were proved in
Sections~\ref{sec:I.3.1}, \ref{sec:I.3.2} and~\ref{sec:I.3.3}, respectively.
\end{proof}

\subsection{Regions with the complex hyperbolic metric}\label{sec:I.4}

To insert a new ball at each marked point we need a region on which the metric is
exactly complex hyperbolic. We show that the size of this region in the coordinates
$(u,v)$ below can be fixed independently of the dimension and of the four radii.

For $|\xi|<\sigma$ put $u=\sqrt{\alpha_0}\xi$. By \eqref{eq:I.29},
\[
 \phi=2\Re b_a-\log(1-|u|^2),\qquad
 2\Re b_a=\phi_b(a)+\alpha_0\log\left|\frac{P(z)}{k_j(z-a)}\right|^2
                       +\alpha_0\log\eps^2 .
\]
The quotient extends holomorphically and is nonvanishing here, so $b_a$ exists.
Set $v=e^{b_a(z)}w$. These are the coordinates in \eqref{eq:I.9}, and the entire
fiber region is
\begin{equation}\label{eq:I.35}
 |u|<\sqrt{\alpha_0}\sigma,\qquad \Delta_a=1-|u|^2-|v|^2>0 .
\end{equation}
In these coordinates the potential is $-\log\Delta_a+B_a(u)$ with
$B_a(u)=\beta(z(u))+\log(1-|u|^2)$.

\begin{lemma}\label{thm:I.7}
There are $b_1,\tau>0$ independent of $q$ and the four radii such that for all
sufficiently small $\eps$ the metric can be changed, keeping its complex
structure, to the ball metric with potential $-\log\Delta_a$ on
\[
 |u|<b_1,\qquad 0<\Delta_a<\tau
\]
at every mark. The change is supported in $|v|>1/2$. The resulting metric
is uniformly equivalent to the preceding one and has two-sided negative
sectional curvature bounds for the fixed parameters, uniformly in $q$.
\end{lemma}

\noindent\textit{Idea of the proof.}\enspace
We choose a local potential for the base coefficient with a uniform $C^4$ bound,
then cut off the resulting $B_a$ near the boundary. In coordinates given by a ball
automorphism, each derivative of the base variable contributes a small factor
as $\Delta_a\to0$. We make derivatives of the remaining cutoff small by taking
a long interval in $-\log\Delta_a$.

\begin{proof}
The potentials depend only on $u$ and $|v|^2$ in \eqref{eq:I.35}.
By Lemma~\ref{thm:I.5} it suffices to check positivity and metric comparison
in fiber dimensions one and two, and curvature in dimensions one, two and three.
We choose all constants for these three dimensions at once.

In the $u$ coordinate, \eqref{eq:I.27} gives exactly
\begin{equation}\label{eq:I.36}
 G^{(u)}=\frac{\Lambda}{\alpha_0}g_0^{(y)}e^{L(f-1)}(1+|u|^2/\alpha_0)^\gamma .
\end{equation}
By \eqref{eq:I.26} with $y=\eps u/\sqrt{\alpha_0}$, the right side converges in $C^4$,
uniformly over the marks for fixed radii, to
\[
 \frac{\Lambda}{4S^2\alpha_0}(1+|u|^2/\alpha_0)^\gamma .
\]
Thus its eventual bound is independent of the radii. The smallness threshold for $\eps$
may depend on them. The identity $\eps^2 e^L\eps^{2\gamma}=\Lambda$ in \eqref{eq:I.36}
allows us to fix the region of agreement before choosing the radii.

Multiply \eqref{eq:I.36} by a fixed cutoff supported in the $u$-disk of \eqref{eq:I.35}
and equal to one on a smaller disk. We solve the Poisson equation on the smaller
disk by convolving this function with $\pi^{-1}\log|u|^2$ in planar area measure.
The result is a local potential for $G^{(u)}$, since
$\partial_u\partial_{\bar u}(\pi^{-1}\log|u|^2)=\delta_0$.
Move derivatives to the cutoff coefficient to bound its $C^4$ norm.
Use this choice for $\beta(z(u))$ in $B_a$ before making any changes.
This fixes the harmonic freedom in $\beta$ and gives $\|B_a\|_{C^4}\le C_\Lambda$
on a fixed disk.

Choose $b_1$ so small that $|u|\le3b_1$ lies in this disk and $3b_1<1/2$.
Take a smooth cutoff $\chi_2$ equal to one on $|u|\le b_1$ and zero on $|u|\ge2b_1$.
Take a smooth $\theta$ equal to zero on $(-\infty,0]$ and one on $[1,\infty)$.
For $T,T_1\ge1$ use the new potential
\begin{equation}\label{eq:I.37}
 -\log\Delta_a+
 \left[1-\chi_2(u)\theta\left(\frac{-\log\Delta_a-T}{T_1}\right)\right]B_a(u).
\end{equation}
The change extends by zero across the sides of the chart.

After rotation, a ball automorphism centered at a point of norm $\rho$ is given
for $Z=(Z_1,Z')$ by
\[
 Z\longmapsto
 \left(\frac{\rho+Z_1}{1+\rho Z_1},
              \frac{\sqrt{1-\rho^2}\,Z'}{1+\rho Z_1}\right).
\]
At the origin its positive order derivatives through order four are $O(\sqrt{1-\rho^2})$.
The pullback of $-\log\Delta_a$ is a constant plus $-\log(1-|Z|^2)+2\log|1+\rho Z_1|$.
Where $\Delta_a\le e^{-T}$, the derivatives of orders one through four of the second
term of \eqref{eq:I.37} at the center are bounded by $C_\Lambda(e^{-T/2}+T_1^{-1})$.
Indeed, each differentiated factor $B_a$ or $\chi_2$ contributes $O(e^{-T/2})$.
Each positive order derivative of the composite with $\theta$ has a factor $T_1^{-1}$,
since the nonconstant terms in the pullback of $-\log\Delta_a$ have uniformly bounded
derivatives. The unmodified $B_a$ satisfies the same bound without $T_1^{-1}$.
This calculation uses only derivatives at the center, so the automorphism is needed
only locally.

Choose $T,T_1$ large enough that both metrics and their curvatures stay uniformly
close to the ball model in these coordinates wherever a change occurs.
Increasing $T$ ensures $|v|>1/2$ there. Take $\tau=e^{-T-T_1}$.
The other regions have the bounds of Proposition~\ref{thm:I.6}.
\end{proof}

\subsection{The recursive construction and completeness}\label{sec:I.5}
We now construct a manifold carrying the disks of Proposition~\ref{thm:I.1}.
The result of this section is Theorem~\ref{thm:B}. For every $n\ge2$ we obtain
a complete K\"ahler metric on a smooth open $2n$-ball with $H^\infty=\C$ and
\[
 -b_*\le K\le-a_*<0
\]
on all real two-planes, with the same $a_*,b_*$ in every dimension.

\medskip
\noindent\textit{Idea of the proof.}\enspace
At each mark the directions $p_\nu$ specify disjoint regions near the boundary
of \eqref{eq:I.35}. In each region we replace the metric and complex structure by
those of a copy of the ball of Sections~\ref{sec:I.3} and~\ref{sec:I.4}. They agree
on a band of fixed positive width. The location of the marks ensures that the
replacements are locally finite, and crossing the bands gives completeness.
Only the outer part of a child ball is inserted. To obtain the entire central
disk and a holomorphic neighborhood of it, we use the parent coordinates for the
inner part. This will give the common $d>0$ required by Proposition~\ref{thm:I.1}.

\subsubsection{Inserting the child disks}\label{sec:I.5.1}
We first choose the parameters so that all the regions to be replaced have disjoint
relative closures in the part with the ball metric. The order of choice matters.
We use the uniformity of Lemma~\ref{thm:I.7} to fix the angular separation before
choosing the radii and then $\eps$.

Fix the cutoffs, $\gamma,\sigma,\Lambda$ in Section~\ref{sec:I.3} that are independent
of the radii. Obtain $b_1,\tau$ from Lemma~\ref{thm:I.7} and choose
$0<\omega_0<\min(b_1/4,1/4)$, $s=\omega_0/4$.
In each dimension take the directions of Lemma~\ref{thm:I.2} and the corresponding
isometries $V_\nu$ of Section~\ref{sec:I.1}. Choose $1/2<\rho_0<1$ so close to one that
\begin{equation}\label{eq:I.38}
\begin{gathered}
 2\sqrt{1-\rho_0^2}<s,\qquad \omega_0+\sqrt{1-\rho_0^2}<b_1,\\
 1-\rho_0^2<\tau,\qquad \rho_0^2-b_1^2>1/4 .
\end{gathered}
\end{equation}
In the unit ball of the coordinates $Z=(u,v)$, consider the relatively closed sets
\begin{equation}\label{eq:I.39}
 |\ang{Z,p_\nu}|\ge\rho_0,\qquad 1\le\nu\le N .
\end{equation}
On such a set $d_{\mathrm{pr}}([Z],[p_\nu])\le\sqrt{1-\rho_0^2}$, so the sets
are disjoint by \eqref{eq:I.4} and the triangle inequality.
Decomposing $Z$ along $\C p_\nu$ and its orthogonal complement gives
$|u|\le\omega_0+\sqrt{1-\rho_0^2}<b_1$. Also
$|v|^2\ge\rho_0^2-b_1^2>1/4$ and $\Delta_a\le1-\rho_0^2<\tau$.
Thus the sets lie with strict margins in the region where Lemma~\ref{thm:I.7}
gives the ball metric.

Fix $\rho_0<\rho_1<\rho_2<\rho_3<1$ and the radial profiles.
Choose a single $\eps$ sufficiently small for Sections~\ref{sec:I.3}
and~\ref{sec:I.4} and for \eqref{eq:I.11}. This is possible since $C_0$ is now
fixed and $\eps^{\alpha_0}\lceil L^2\rceil^{\eta_0/2}\to0$ by \eqref{eq:I.24}.
At every mark, throughout $|u|<b_1$, we can also arrange
\begin{equation}\label{eq:I.40}
 |z|>\rho_3,\qquad \frac{1-|z|^2}{1-|u|^2}<\frac12
\end{equation}
because $|z-a|=O(\eps/k_j)$ and $k\to\infty$. These scalar choices are
independent of $q$ and of the generation.

At each mark use the unitary coordinates
\[
 (u,v)=p_\nu z'+V_\nu\omega' .
\]
The open set $|z'|>\rho_0$ in the ball includes each entire fiber $|\omega'|^2<1-|z'|^2$
over this annulus. In this set replace the metric and complex structure by those of
the ball of Sections~\ref{sec:I.3} and~\ref{sec:I.4} in its smooth coordinates
$(z',\omega')$. They agree with the parent on $\rho_0<|z'|<\rho_1$ since
both structures are the standard ball ones there. The sets for distinct directions
have disjoint relative closures, and distinct marks lie in disjoint base disks.
Repeat the replacements in every new piece. By \eqref{eq:I.40} all regions for the
next step lie inside the inserted portion of that piece. Throughout we change tensors
on a fixed smooth open ball.

\subsubsection{Local finiteness}\label{sec:I.5.2}
The replacements must give smooth tensors on the whole open ball. We show that
every compact set meets only finitely many of the regions used in the construction.
We first bound the depth there by comparing the defining functions of the two balls.

In smooth ball coordinates put $\Delta_{\mathrm{par}}=1-|z|^2-|\omega|^2$
and $\Delta_{\mathrm{ch}}=1-|z'|^2-|\omega'|^2=\Delta_a$. Equations
\eqref{eq:I.22}, \eqref{eq:I.35} and \eqref{eq:I.40} give
\begin{equation}\label{eq:I.41}
 \Delta_{\mathrm{par}}=(1-|z|^2)(1-t)
 =\frac{1-|z|^2}{1-|u|^2}\Delta_{\mathrm{ch}}\le\tfrac12\Delta_{\mathrm{ch}}.
\end{equation}
This comparison of smooth functions remains valid after all later replacements.
A region at depth $m$ satisfies $\Delta_{\mathrm{root}}\le2^{-m}$.
At a point with $\Delta_{\mathrm{root}}\ge c>0$, the corresponding defining
functions of all ancestor balls are at least $c$. In a given piece only finitely many
marked disks can meet $1-|z|^2\ge c$. Induction over the finitely many possible
depths proves local finiteness on compact sets.

The charts in \eqref{eq:I.35} contain the relative closures in \eqref{eq:I.39}.
Thus the tensors locally stabilize and agree on open sets at every insertion.
The resulting complex structure is integrable and the metric is K\"ahler.
At every point the two sectional curvature bounds are those of the same fixed piece.

\subsubsection{Completeness}\label{sec:I.5.3}
We show that a curve escaping every compact subset has infinite length.
On a single ball we use a proper exhaustion with bounded differential.
We pass first to finitely many generations and then bound the depth reached by
any curve of finite length using the unchanged bands.

On one piece before \eqref{eq:I.37}, the metric \eqref{eq:I.15} dominates
$cg_0|dz|^2$ and controls $d[-\log(1-t)]$, since on real vectors
\[
 dt=2e^\phi\Re\ang{Dw,w},\qquad
 \frac{|dt|}{1-t}\le\frac{2e^\phi|\ang{Dw,w}|}{1-t}.
\]
Hence $-\log\Delta_{\mathrm{par}}=\psi-\log(1-t)$ is a proper exhaustion
with bounded differential. This proves completeness of one piece, also after
\eqref{eq:I.37} by uniform equivalence.

Every insertion leaves the band $\rho_0<|z'|<\rho_1$ unchanged.
All its descendants have $|z'|>\rho_3$. Crossing the band costs at least a
fixed length $\ell>0$, since the ball metric dominates a fixed Euclidean metric.
The bands of nested insertions are disjoint. Within the open parent ball the
only boundary of an inserted region is $|z'|=\rho_0$. Indeed the chart
contains its relative closure by \eqref{eq:I.38}, and \eqref{eq:I.41}
sends $\Delta_{\mathrm{ch}}\to0$ to $\Delta_{\mathrm{par}}\to0$.

Consider finitely many generations and argue by induction. A curve of finite length
eventually staying in a first generation region converges in the complete child ball
by the induction hypothesis. Its limit has $|z'|\ge\rho_0$ and corresponds to an
interior point of the parent by the chart across the band. Otherwise, except possibly
for the initial segment, each excursion into one of these regions reaching
$|z'|\ge\rho_1$ costs at least $\ell$. Only finitely many such excursions can occur.
The tail then has the original metric of the root and cannot escape. This proves
the induction even with countably many regions in one generation.

In the full construction prepend a path from the root origin to the start of a
putative finite-length escaping curve. Reaching depth $m$ costs at least $(m-1)\ell$
by the disjoint ancestor bands. The entire curve therefore has bounded depth and
the same length in a finite truncation. This proves completeness.

\subsubsection{Holomorphic neighborhoods of the central disks}\label{sec:I.5.4}
To apply Proposition~\ref{thm:I.1} we must extend each child disk through its
center in the parent and keep an open neighborhood of uniform fiber size.
We construct the required embeddings $\iota_i:T_d\to X$ by a single smooth
formula and verify holomorphicity separately in the parent and child charts.

Choose $d>0$ so that
\begin{equation}\label{eq:I.42}
 d<1/2,\qquad \omega_0+d<b_1,\qquad \sqrt{1-s^2}+d<\rho_0 .
\end{equation}
This is possible by \eqref{eq:I.38}. In one piece the image of $T_d$ in smooth
coordinates satisfies $t<d^2$ and $|\omega|<d\sqrt{1-|z|^2}$. In every marked chart,
$|v|^2=t(1-|u|^2)<d^2$. Thus the image misses all regions \eqref{eq:I.39}
of that piece and their descendants. The complex coordinates of the root give
the required embedding for its disk.

For a nonroot vertex only $|z'|>\rho_0$ of the corresponding ball has been inserted.
Use the parent chart \eqref{eq:I.35} to define a smooth map on the entire $T_d$ by
\begin{equation}\label{eq:I.43}
 (u,v)=p_\nu z'+V_\nu\omega',\qquad \omega'=e^{(\phi(z')-\psi(z'))/2}w' .
\end{equation}
The bound $|\omega'|<d\sqrt{1-|z'|^2}$ puts the image in the ball, and
$|u|<\omega_0+d<b_1$. For $\mu\ne\nu$ we have
\[
 |\ang{(u,v),p_\mu}|\le|\ang{p_\nu,p_\mu}|+d\le\sqrt{1-s^2}+d<\rho_0 .
\]
Thus the image misses every sibling region and all other marked charts of this parent.
In a marked chart of the inserted piece, the vertical component again has norm
less than $d$, excluding the insertion regions there. If the parent itself has a parent,
the portion $|u|<b_1$ of its marked chart lies entirely in its inserted part by
\eqref{eq:I.40}.

On $|z'|>\rho_0$, the right side of \eqref{eq:I.43} describes the inverse
of the coordinate change \eqref{eq:I.22} in the inserted piece.
It is holomorphic for that complex structure and its image misses all later changes
there. On $|z'|<\rho_1$ we have $\omega'=w'$, and the parent complex structure is
unchanged along this part of the image. The two descriptions are holomorphic on open
sets covering $T_d$ and coincide on $\rho_0<|z'|<\rho_1$. The unitary map and
positive fiber rescaling give open image and the smooth inverse
\[
 z'=\ang{(u,v),p_\nu},\qquad w'=e^{(\psi(z')-\phi(z'))/2}V_\nu^*(u,v).
\]
In this formula $(u,v)$ are smooth coordinates on the whole image. Near the child
center they are holomorphic, and the expressions for parent and child are exactly
\eqref{eq:I.9} and \eqref{eq:I.10}.

\begin{proof}[Proof of Theorem~\ref{thm:B}]
The resulting manifold is diffeomorphic to the open real $2n$-ball and is
complete by the preceding argument. At each point its metric is locally that
of a single piece. Lemma~\ref{thm:I.5} applies to that piece, including the
change in Lemma~\ref{thm:I.7}, before further insertions. The three curvature
intervals for $q=1,2,3$ therefore have a common enclosing interval
$[-b_*,-a_*]\subset(-\infty,0)$ valid in all dimensions. No global unitary
action is needed after insertion.

The embeddings just constructed satisfy the hypotheses of Proposition~\ref{thm:I.1}
by \eqref{eq:I.7}, \eqref{eq:I.8} and the choice of $\eps$. The estimate for $M$
used just two directions. All higher orders use exact vanishing in \eqref{eq:I.5},
so no norm of an inverse interpolation map enters the constants. This proves
$H^\infty(X_n)=\C$.
\end{proof}

\begin{remark}
The deterioration of the pinching in this construction can be seen on the root disk.
At $w=0$, $|z|=R_j$, the plane spanned by a horizontal and a vertical real unit
vector has $-K_g=h/(2G)=\eta_0e^{-Lf}/2$ by \eqref{eq:I.17}, whereas the vertical
complex line has $-K_g=2$. These points are unaffected by the insertions.
Letting $j\to\infty$ gives $a/b\le\eta_0e^{-L}/4$ for any bounds in \eqref{eq:1.1}.
This upper bound tends to zero as $\eps\to0$. Theorem~\ref{thm:B} uses a single
fixed $\eps$ in all dimensions.
\end{remark}

\clearpage
\section{Pinching in large dimensions and proof of Theorem C}\label{sec:II}

We show that the dependence on $n$ in Theorem~\ref{thm:A} is necessary even for the
existence of one nonconstant bounded holomorphic function. For all sufficiently large
$n$ we construct a complete K\"ahler metric on the open real $2n$-ball with a complex
structure for which
\[
 -4-C\frac{\log\log n}{\log n}\le K_g\le-1,\qquad H^\infty(X)=\C.
\]

\noindent\emph{Idea of the proof.}
We first choose directions with matching fourth moments and arrange affine disks in
these directions inside $\B^{n-1}$. We use the disks to construct a weight $u$ for
which the growth condition
\[
 \sup_{\B^{n-1}}(1-|z|^2)^{1/2}e^{-\eps u(z)}|f(z)|<\infty
\]
forces a holomorphic function $f$ to vanish on a given disk. We next estimate the
curvature of the corresponding Hartogs metric. Finally we apply the vanishing result
to normal derivatives along a countable family of lines.

\subsection{Fourth moments and sampling on disks}\label{sec:II.1}

We first construct a real function $U$ on $\C^d$ whose mixed derivatives through order
four are bounded on each fixed ball independently of $d$. For $x$ in either of two
finite sets of directions, we approximate $U(\zeta x)$ by $\Re(m(x)\zeta^4)$ with
uniformly bounded error for $|\zeta|\le1$. The averages of $m$ on the two sets differ
by at least $\tfrac12\log d$, whereas every homogeneous holomorphic quartic has the
same average on both sets. We also prove a sampling estimate on the disk. In
Section~\ref{sec:II.3} we apply it to the holomorphic functions $G_x$ and subtract
the two averages of their fourth Taylor coefficients to eliminate the common quartic term.

We use new notation for the proof of Theorem~\ref{thm:C}. The base is the unit ball in
$\C^q$, where $q=n-1$. On a ball of any dimension we write $h(z)=1-|z|^2$. Hermitian
products are linear in the first argument. For multilinear forms we use the supremum
over tuples of unit vectors. In particular, we will estimate the curvature tensor on
vectors, so the constants in our estimates will be independent of the number of its
components.

For a large integer $l$ put
\begin{equation}\label{eq:II.1}
 d=2^l,\qquad T=\log d,\qquad L=(\log T)^2,\qquad
 \lambda=\frac{c_*}{L},\qquad \eps=\frac{M_*\sqrt L}{T}.
\end{equation}
We fix $c_*=10^{-8}$ and choose the numerical constant $M_*$ in Section~\ref{sec:II.3}.
We assume $4L<T$, $L\ge4$ and $T\ge16$. All constants $c,C$ below are independent of
the dimensions and of the initial sampling radius. We indicate any dependence on
$M_*$ when it is relevant.

For a finite nonempty set $\mathcal E$ write
$\operatorname{av}_{\mathcal E}f=|\mathcal E|^{-1}\sum_{v\in\mathcal E}f(v)$.
We first specify the directions.

\begin{lemma}\label{thm:II.1}
There are two sets $\mathcal A,\mathcal B$ of $d^2$ real unit vectors each in
$\R^d\subset\C^d$ such that any two distinct vectors in their union have absolute
inner product at most $1/2$, and
\begin{equation}\label{eq:II.2}
 \operatorname{av}_{\mathcal A}P=\operatorname{av}_{\mathcal B}P
 \quad\text{for every homogeneous holomorphic quartic }P\text{ on }\C^d\text{.}
\end{equation}
Moreover,
\begin{equation}\label{eq:II.3}
 \sum_{v\in\mathcal A}|\ang{Z,v}|^4\le3|Z|^4,\qquad
 \max_{v\in\mathcal A,\ x\in\mathcal B}|\ang{x,v}|\le C\sqrt{T/d}.
\end{equation}
\end{lemma}

Using these directions, define for $Z\in\C^d$ and $x\in\mathcal A\cup\mathcal B$
\begin{align}
 U(Z)&=\Re\sum_{v\in\mathcal A}\ang{Z,v}^4\log(1+d|\ang{Z,v}|^2),\label{eq:II.4}\\
 m(x)&=\sum_{v\in\mathcal A}\ang{x,v}^4\log(1+d|\ang{x,v}|^2).\label{eq:II.5}
\end{align}
A mixed derivative contains at least one holomorphic and one antiholomorphic
differentiation.

\begin{lemma}\label{thm:II.2}
On each fixed ball, the derivatives of $U$ of order $0\le j\le4$ have norm at most
$CT|Z|^{4-j}$. For mixed derivatives the bound is $C|Z|^{4-j}$. The constant may
depend on the radius, and the zeroth power is one. Uniformly for $|\zeta|\le1$ and
$x\in\mathcal A\cup\mathcal B$,
\begin{equation}\label{eq:II.6}
 U(\zeta x)=\Re(\zeta^4 m(x))+O(1),\qquad
 \operatorname{av}_{\mathcal A}m-\operatorname{av}_{\mathcal B}m\ge T/2 .
\end{equation}
\end{lemma}

For the sampling estimate fix a small numerical $\kappa>0$. Given $0<\rho<1/8$, set
\begin{equation}\label{eq:II.7}
 \begin{gathered}
 S_\rho=\bigcup_{j\ge0}
 \bigl\{\sqrt{1-t_j}\,e^{2\pi i k/N_j}:0\le k<N_j,\ k\in\mathbb Z\bigr\},\\
 t_j=\rho(1-\kappa)^j,\qquad N_j=\left\lceil\frac{2\pi}{\kappa t_j}\right\rceil .
 \end{gathered}
\end{equation}
\begin{lemma}\label{thm:II.3}
If $G$ is holomorphic on $\D$ and $\sup_{\D}\sqrt h\,|G|<\infty$, then
\begin{equation}\label{eq:II.8}
 \sup_{|\zeta|\le1/2}|G(\zeta)|
 \le C\rho^{-1/2}\sup_{\zeta\in S_\rho}\sqrt{h(\zeta)}\,|G(\zeta)|.
\end{equation}
In particular, if $G$ vanishes on $S_\rho$, then $G=0$.
\end{lemma}

\noindent\emph{Idea of the proof.}
We will choose $\mathcal A$ so that only pairings of indices contribute to its fourth
moments. Changing the coordinate signs simultaneously for all the vectors will
preserve all these moments and separate $\mathcal B$ from $\mathcal A$. The logarithm in
\eqref{eq:II.5} gives a large contribution when $x=v$. The separation makes the
logarithms much smaller on $\mathcal B$. Finally, the mesh in \eqref{eq:II.7} allows
us to use Cauchy's estimate at the scale $h(\zeta)$.

\subsubsection{Two families of directions}\label{sec:II.1.1}
We prove Lemma~\ref{thm:II.1}. To obtain \eqref{eq:II.2} and \eqref{eq:II.3} with only
$d^2$ vectors in each set, we evaluate an additive character of $\mathbb F_d$ on the
polynomials $at+bt^3$. Orthogonality of characters will give both the separation
inside $\mathcal A$ and the required formula for its fourth moments.

\begin{proof}[Proof of Lemma~\ref{thm:II.1}]
Index the coordinates by the finite field $\mathbb F_d$. With $\operatorname{Tr}$
denoting the trace to $\mathbb F_2$, let
\[
 \mathcal A=\{v_{a,b}:a,b\in\mathbb F_d\},\qquad
 v_{a,b}(t)=d^{-1/2}(-1)^{\operatorname{Tr}(at+bt^3)} .
\]
For $(a,b)\ne(0,0)$ we claim that the sum of the unnormalized signs has absolute
value at most $2\sqrt d$. If $b=0$, the sum vanishes by orthogonality. For $b\ne0$,
square the sum and write the two indices as $t,t+y$. The terms depending on $t$ in
the trace are $by t^2+by^2t$. Since $\operatorname{Tr}(ct^2)=\operatorname{Tr}(c^{d/2}t)$,
the inner sum over $t$ vanishes unless $(by)^{d/2}+by^2=0$. Squaring this identity
gives $by+b^2 y^4=0$, which has at most four roots in $y$. Each inner sum has modulus
at most $d$. Thus the squared sum is at most $4d$. Applying this bound to the
difference of two pairs of indices shows that the vectors are distinct and their
pairwise absolute inner products are at most $2/\sqrt d$.

For $(a,b)$ uniform in $\mathbb F_d^2$, the expectation of a product of four
unnormalized signs vanishes unless
\[
 \sum_{i=1}^4 t_i=\sum_{i=1}^4 t_i^3=0.
\]
Substitute $t_4=t_1+t_2+t_3$ in the second equation. It becomes
$(t_1+t_2)(t_1+t_3)(t_2+t_3)=0$. Thus the indices occur in pairs, in which case the
product is one. In the expansion of the first sum in \eqref{eq:II.3}, take absolute
values of the surviving terms and cover them by the three possible pairings. Each
pairing contributes at most $|Z|^4$, since the normalization $d^{-2}$ cancels the
number $d^2$ of vectors.

A common diagonal change of signs preserves each fourth moment just computed. Choose
the diagonal signs independently and uniformly and let $\mathcal B$ be the image
of $\mathcal A$. This gives \eqref{eq:II.2}. For any fixed pair of original indices
the inner product between the first vector and the image of the second has the
distribution of the mean of $d$ independent signs. Hoeffding's inequality, or the
exponential moment estimate $\cosh t\le e^{t^2/2}$, bounds the probability that its
absolute value exceeds $s$ by $2e^{-ds^2/2}$. Taking $s=4\sqrt{T/d}$ and summing over
$d^4$ pairs gives an exceptional probability at most $2d^{-4}$. For large $d$,
$s<1/2$, and one choice of signs has all the required properties.
\end{proof}

\subsubsection{Mixed derivatives and restrictions to lines}\label{sec:II.1.2}
We next prove Lemma~\ref{thm:II.2}. The point is that a mixed derivative of $U$ loses
the factor $T$, while the difference of the averages in \eqref{eq:II.6} is of order
$T$. The first assertion follows by differentiating the logarithm at least once.
The second follows by comparing a diagonal summand on $\mathcal A$ with all the
summands on $\mathcal B$.

\begin{proof}[Proof of Lemma~\ref{thm:II.2}]
For $s\ne0$, every derivative of positive order $k$ of $\log(1+d|s|^2)$ is bounded
by $C_k|s|^{-k}$, as follows by scaling $s$ by $\sqrt d$. The logarithm itself is
bounded by $CT$ on a fixed ball. In a mixed derivative of $s^4\log(1+d|s|^2)$ or
of its conjugate, at least one differentiation falls on the logarithm. These estimates
give the stated bounds for the scalar functions, also at zero by continuity. To sum
over $v$, apply H\"older's inequality and \eqref{eq:II.3} to the four factors obtained
by pairing $v$ with $4-j$ copies of $Z$ and $j$ unit test vectors. Real derivatives
are sums of derivatives of the respective types.

For $0<|\zeta|\le1$, the change in each logarithm on replacing $|\zeta|$ by one is
at most $2|\log|\zeta||$. By \eqref{eq:II.3} the resulting error in $U(\zeta x)$
is at most $6|\zeta|^4|\log|\zeta||$, which is uniformly bounded and tends to zero
at the origin. If $x\in\mathcal A$, all summands in \eqref{eq:II.5} are nonnegative
and $v=x$ contributes $\log(1+d)$. If $x\in\mathcal B$, the two estimates in
\eqref{eq:II.3} give $m(x)\le3\log(1+CT)$. Their difference is at least $T/2$ for
sufficiently large $d$.
\end{proof}

\subsubsection{Sampling near the boundary}\label{sec:II.1.3}
It remains to prove that the values on $S_\rho$ determine $G$ with the loss
$\rho^{-1/2}$ in \eqref{eq:II.8}. We truncate the weight at $\sqrt\rho$. The
maximum principle then reduces the estimate to the annulus covered by our circles,
where the mesh is small compared with the distance to the boundary.

\begin{proof}[Proof of Lemma~\ref{thm:II.3}]
Put $V=\sup_\D\min(\sqrt h,\sqrt\rho)\,|G|$. On $h\ge\rho$ the weight is constant,
so it suffices to take the supremum over $h\le\rho$. By the radial and angular
spacings in \eqref{eq:II.7}, each such $\zeta$ has a sample $\zeta'$ at distance
at most $C\kappa h(\zeta)$. On the disk about $\zeta$ of radius $h(\zeta)/8$ the
truncated weight is comparable to $\sqrt{h(\zeta)}$. Cauchy's estimate on the
concentric half disk gives $|G'|\le CVh(\zeta)^{-3/2}$. For small $\kappa$ this
disk contains the segment from $\zeta$ to $\zeta'$, and hence
\[
 \sqrt{h(\zeta)}\,|G(\zeta)|\le 2\sqrt{h(\zeta')}\,|G(\zeta')|+C\kappa V.
\]
Choose $\kappa$ small enough to absorb the last term after taking the supremum.
On $|\zeta|\le1/2$ the truncated weight equals $\sqrt\rho$, which gives
\eqref{eq:II.8}. The final assertion follows by the identity theorem.
\end{proof}

\subsection{Separation and summation estimates for affine disks}\label{sec:II.2}

We place the disks used for sampling in $\B^q$. We will construct a tree in which
all children of a given vertex lie on disks through that vertex. The dimension
bound \eqref{eq:II.13} suffices at every depth. The neighborhoods of the vertices
will satisfy a separation property and a summation estimate, stated in
Lemmas~\ref{thm:II.5} and~\ref{thm:II.6}. These are the two properties we need to
add the functions from Section~\ref{sec:II.1} over the tree.

Fix a unit vector $p\in\C^q$ and $0<\rho_0\le\lambda$. For each vertex $a\in\B^q$
call $h_a=h(a)$ its height and denote the subspace assigned to $a$ by $E_a$.
The root is $0$, with $E_0=\C p$, disk $\zeta\mapsto\zeta p$, and children $\zeta p$
for $\zeta\in S_{\rho_0}$. At each nonroot vertex $a$ take a complex linear isometry
$J_a:\C^d\to\C^q$ onto $E_a$. The disks and the children of $a$ are given by
\begin{equation}\label{eq:II.9}
 z=a+\sqrt{h_a}\,\zeta J_a x,\qquad x\in\mathcal A\cup\mathcal B,\qquad
 \begin{cases}
 \zeta\in\D &\text{for the disks},\\
 \zeta\in S_\lambda &\text{for the children}.
 \end{cases}
\end{equation}
For each child $b$ of $a$, including at the root, require
\begin{equation}\label{eq:II.10}
 E_b\perp V_a,\qquad V_a=\C a+E_a.
\end{equation}
In particular $E_b\perp b$, $h_b=h_a h(\zeta)\le\lambda h_a$, and
$h(z)=h_a h(\zeta)$ throughout each disk in \eqref{eq:II.9}.

For $b,z\in\B^q$ write
\[
 D_b(z)=|1-\ang{z,b}|,\qquad 2D_b(z)\ge h(z)+h_b+|z-b|^2 .
\]
For each nonroot vertex put
\begin{equation}\label{eq:II.11}
 Q_b=\{z\in\B^q:D_b(z)\le2Lh_b\},\qquad
 W_b=\bigcup_{f\text{ child of }b}Q_f .
\end{equation}
We impose a second orthogonality condition on distinct children $b,c$ of the same
parent. For such siblings we require
\begin{equation}\label{eq:II.12}
 E_b\perp E_c\quad\text{if}\quad
 T^{-1}\le h_b/h_c\le T,\qquad D_b(c)\le1000L\max(h_b,h_c).
\end{equation}

\begin{lemma}\label{thm:II.4}
The subspaces can be chosen to satisfy \eqref{eq:II.10} and \eqref{eq:II.12} at all
depths provided that
\begin{equation}\label{eq:II.13}
 q\ge q_0(d)=\left\lceil 1+2d+Cd(1+\log T)(1+LT)\right\rceil
\end{equation}
for a numerical $C$, uniformly in $\rho_0$.
\end{lemma}

\begin{lemma}\label{thm:II.5}
For distinct siblings $b,c$ we have $W_b\cap W_c=\varnothing$, and $W_b\subset Q_b$
for every nonroot $b$. Fix $z\in\B^q$ and a positive depth. All vertices $b$ at
this depth for which $z\in Q_b$, if any, are children on a single disk of the
same parent. If there are such vertices at the next depth, exactly one of the
current vertices has such a child. The family of all $Q_b$ is locally finite.
\end{lemma}

Write $\mathcal I_j(z)$ for the set of vertices $b$ at depth $j\ge1$ such that
$z\in Q_b$.

\begin{lemma}\label{thm:II.6}
At a fixed depth $j$ the sum of $(h_b/D_b(z))^4$ over the members of
$\mathcal I_j(z)$ of any common height $H$ is at most $C$. If
$\mathcal E\subset\mathcal I_j(z)$ and $D_b(z)\ge c_0S$ for $b\in\mathcal E$,
where $S>0$ and $c_0>0$ is fixed, then
\[
 \sum_{b\in\mathcal E}\left(\frac{h_b}{D_b(z)}\right)^4
 \frac1{D_b(z)}\le\frac{C(c_0)}S .
\]
\end{lemma}

\noindent\emph{Idea of the proof.}
The number of siblings that require orthogonality to any given $E_b$ can be
estimated on one disk. To see why this choice suffices, we will show that a
point of $W_b$ has distance comparable to $\sqrt{h_b}$ from the subspace of
the preceding generation. An intersection of two such sets would force precisely
the height and distance conditions in \eqref{eq:II.12}. The summation estimate
will then follow by counting points on circles of one disk.

\subsubsection{Choice of subspaces}\label{sec:II.2.1}
We verify the dimension bound \eqref{eq:II.13}. For each fixed $b$ at most
$C(1+\log T)(1+LT)$ siblings occur in \eqref{eq:II.12}. We first exclude the
other disks by the separation of directions, then count the possible circles and
the points on each circle.

\begin{proof}[Proof of Lemma~\ref{thm:II.4}]
On a single disk of $a$, siblings with parameters $\zeta,\eta$ satisfy
$D_b(c)=h_a|1-\eta\bar\zeta|$. On different disks, Lemma~\ref{thm:II.1}
gives $D_b(c)\ge h_a/2$. Since $1000L\lambda<1/2$, the latter pair cannot
satisfy the two inequalities in \eqref{eq:II.12}.

For fixed $b$ the height ratio permits $O(1+\log T)$ circles of samples for $c$,
by \eqref{eq:II.7}. On a circle of relative height $t=h_c/h_a$, the angular
spacing is comparable to $t$. The permitted angular distance is at most $CLTt$,
since $|1-r e^{i\theta}|\ge c|\theta|$ for $|\theta|\le\pi$ and $1/2\le r\le1$.
Thus at most $C(1+LT)$ samples occur on each circle. The count is the same on the
root disk, independently of its initial radius.

Enumerate the children of each parent. Choose each $d$-plane orthogonal to $V_a$
and to those already chosen planes for which \eqref{eq:II.12} requires orthogonality.
Since $\dim_\C V_a\le d+1$, the dimension in \eqref{eq:II.13} suffices. The same
construction applies successively to every generation.
\end{proof}

\subsubsection{Nesting and separation}\label{sec:II.2.2}
We now show that the sets $Q_b$ are nested along a branch and that the unions
$W_b$ for distinct siblings are disjoint. We estimate the projection of $z-b$
onto the orthogonal complement of the parent subspace. Its length determines the
height of $b$ up to a fixed factor, and its direction is close to $E_b$.

\begin{proof}[Proof of Lemma~\ref{thm:II.5}]
We use
\begin{equation}\label{eq:II.14}
 D_b(c)\le3\bigl(D_b(z)+D_c(z)\bigr).
\end{equation}
Indeed, expand $1-\ang{c,b}$ about $z$ and use $h(z)+|c-z|\,|b-z|\le D_b(z)+D_c(z)$.
If $z\in Q_f$ for a child $f$ of $b$, then $D_b(f)=h_b$ and $D_f(z)\le2L\lambda h_b$.
Thus $D_b(z)\le4h_b$, which gives nesting. In addition,
\begin{equation}\label{eq:II.15}
 \begin{gathered}
 z=b+v+e,\qquad v=f-b\in E_b,\qquad
 \sqrt{(1-\lambda)h_b}\le |v|\le\sqrt{h_b},\\
 |e|\le 2\sqrt{L\lambda h_b}.
 \end{gathered}
\end{equation}
For the parent $a$ of $b$ we have $b\in V_a$ and $v\perp V_a$. Since
$L\lambda=c_*=10^{-8}$, we get
\begin{equation}\label{eq:II.16}
 \tfrac12\sqrt{h_b}\le\dist(z,V_a)\le2\sqrt{h_b}\qquad(z\in W_b).
\end{equation}

Suppose $z\in W_b\cap W_c$ for distinct children of $a$. Then $h_b/h_c\in[1/16,16]$,
and \eqref{eq:II.14} gives $D_b(c)\le24\max(h_b,h_c)$. Hence $E_b\perp E_c$ by
\eqref{eq:II.12}. Project both decompositions \eqref{eq:II.15} onto $V_a^\perp$.
The difference of the two $v$ terms has length at least $\sqrt{(1-\lambda)\max(h_b,h_c)}$,
which is larger than the sum of the two error bounds. This is a contradiction.

Starting at the first generation, nesting and disjointness give the assertions about
parents by induction. Two children on different disks cannot both contain $z$ in
their $Q$ sets, since then $h_a/2\le D_b(c)\le12L\lambda h_a$. Finally, where
$h(z)\ge h_*>0$, membership in $Q_b$ implies $h_b\ge h_* /(4L)$. This bounds the
depth and leaves finitely many children of each relevant parent. Thus the family
is locally finite.
\end{proof}

\subsubsection{Summation at a fixed depth}\label{sec:II.2.3}
The bound needed for summing derivatives is
\begin{equation}\label{eq:II.17}
 \sum_{b\in\mathcal E}\left(\frac{h_b}{D_b(z)}\right)^4
 \frac1{D_b(z)}\le\frac{C(c_0)}S
 \qquad\bigl(D_b(z)\ge c_0S,\ \mathcal E\subset\mathcal I_j(z)\bigr).
\end{equation}
We first sum over dyadic intervals of $D_b(z)$ on each circle. The resulting
estimates are summable in both ranges $H\le S$ and $H>S$ of the height.

\begin{proof}[Proof of Lemma~\ref{thm:II.6}]
On a circle of height $H$, the number of vertices in $\mathcal I_j(z)$ with
$D_b(z)\le R$ is at most $C(1+R/H)$ for $R\ge H/2$. Indeed, they lie on a single
disk by Lemma~\ref{thm:II.5}, and \eqref{eq:II.14} bounds their pairwise $D_b(c)$
by $6R$. Compare the resulting angular interval with the mesh as in
Lemma~\ref{thm:II.4}. On $R\le D_b(z)<2R$ the contribution to the first sum is
at most $C(H/R)^3$. Summing from $R=H/2$ in dyadic intervals proves the first assertion.

For \eqref{eq:II.17} start at $R=\max(H/2,c_0S)$. The extra factor $1/D_b(z)$
gives a bound $C(c_0)H^3/\max(H,S)^4$ for each circle. The heights are in geometric
progression. The sum of $H^3/S^4$ for $H\le S$ and that of $1/H$ for $H>S$ are both
bounded by $C/S$. This proves \eqref{eq:II.17}.
\end{proof}

\subsection{A weight on the ball and vanishing along a disk}\label{sec:II.3}

In this section we construct a weight $u$ on $\B^q$ which forces a holomorphic function
with the growth bound \eqref{eq:II.26} to vanish on the root disk. We need two further
properties of $u$. Its mixed derivatives through order four in ball coordinates must be
uniformly bounded for the curvature estimate in Section~\ref{sec:II.4}. Its support must
be arbitrarily close to the boundary circle of the root disk for the construction in
Section~\ref{sec:II.5}.

Use the tree of Section~\ref{sec:II.2} with $q\ge q_0(d)$. Fix a smooth cutoff
$\chi:[0,\infty)\to[0,1]$ equal to one on $[0,1]$ and zero on $[2,\infty)$. For
$\Re s>0$ take the square root with positive real part and put
$\Phi(s)=\exp(1-\sqrt s)$. For each nonroot vertex set
\begin{gather}
 s_b(z)=\frac{1-\ang{z,b}}{h_b},\qquad r_b(z)=|s_b(z)|,\qquad
 P_b(z)=\Phi(s_b(z))\frac{J_b^*z}{\sqrt{h_b}},\label{eq:II.18}\\
 u_b(z)=\chi(r_b(z)/L)U(P_b(z)),\qquad
 u(z)=\sum_{b\ne0}u_b(z).\label{eq:II.19}
\end{gather}
Here $J_b^*$ is the adjoint for the Euclidean Hermitian products. Since $\Re s_b\ge1/2$,
the map $P_b$ is holomorphic. The summands are supported in $Q_b$, so
Lemma~\ref{thm:II.5} gives a locally finite sum of smooth functions. By nesting,
$\supp u$ lies in the union of the first generation $Q_b$. For a unit vector $p$ write
$\Gamma_p=\{e^{it}p:t\in\R\}$. On a first generation $Q_b$ we have
$|z-b|\le2\sqrt{Lh_b}$ and $\dist(b,\Gamma_p)=1-|b|\le h_b\le\rho_0$. Thus
\begin{equation}\label{eq:II.20}
 \dist(z,\Gamma_p)\le3\sqrt{L\rho_0}\qquad(z\in\supp u).
\end{equation}

\begin{proposition}\label{thm:II.7}
Let $A_z$ be an automorphism of the base ball taking zero to $z$. Every mixed derivative
of $u\circ A_z$ at zero of total order at most four is bounded in operator norm by a
numerical constant independent of $z,d,q,\rho_0$.
\end{proposition}

\begin{proposition}\label{thm:II.8}
The weight $u$ vanishes on the root disk. For every nonroot vertex $a$ there is a complex
linear form $\ell_a$ on $\C^d$ such that for all $x\in\mathcal A\cup\mathcal B$ and
$|\zeta|<1$,
\[
 \big|u(a+\sqrt{h_a}\,\zeta J_a x)-u(a)-\Re\big(\zeta\ell_a(x)+\zeta^4m(x)\big)\big|
 \le C(1+T\lambda).
\]
\end{proposition}

\begin{proposition}\label{thm:II.9}
For a numerical choice of $M_*$ and all sufficiently large $d$, every holomorphic
function $f$ on $\B^q$ satisfying $\sup_{\B^q}\sqrt h\,e^{-\eps u}|f|<\infty$
vanishes on the disk $\zeta\mapsto\zeta p$.
\end{proposition}

\smallskip
\noindent\textit{Idea of the proof.}
We first estimate a mixed derivative of each $u_b$. The holomorphic factor $\Phi$ is
small where the cutoff varies, and the sum over $b$ is controlled by \eqref{eq:II.17}.
On a disk through $a$, the term $u_a$ gives the quartic in Proposition~\ref{thm:II.8}.
The later generations vanish there, and the earlier generations admit a common linear
approximation in all the directions $J_a x$. After removing the linear and quartic terms
by a holomorphic exponential on each disk, we use Lemma~\ref{thm:II.3} to estimate the
fourth Taylor coefficient. Taking the difference of the two averages in \eqref{eq:II.2}
will give a strict contraction for the supremum over all nonroot vertices.

\subsubsection{Uniform bounds for mixed derivatives}\label{sec:II.3.1}
We prove that the contribution of $u_b$ to a mixed derivative in
Proposition~\ref{thm:II.7} is bounded by $C(h_b/D_b(z))^4h(z)/D_b(z)$. Each of the
two types of differentiation gives a factor $\sqrt{h(z)/D_b(z)}$. This will allow us
to sum first at a fixed depth and then along a single branch of the tree.

\begin{proof}[Proof of Proposition~\ref{thm:II.7}]
For $r=|s|\ge1/2$ with $\Re s>0$ we have $\Re\sqrt s\ge\sqrt{r/2}$. Since
$s^j\Phi^{(j)}(s)/\Phi(s)$ is a polynomial in $\sqrt s$ of degree at most $j$,
\begin{equation}\label{eq:II.21}
 |s^j\Phi^{(j)}(s)|\le C(1+\sqrt r)^4e^{-\sqrt{r/2}}\qquad(0\le j\le4).
\end{equation}
With $A(r)=\sqrt r(1+\sqrt r)^4e^{-\sqrt{r/2}}$, this gives
\begin{equation}\label{eq:II.22}
 A(r)^4\le Cr^{-4}\quad(r\ge1/2),\qquad
 TA(r)^4\le Cr^{-4}\quad(r\ge L).
\end{equation}
For the second inequality use $T\le e^{\sqrt r}$ when $r\ge(\log T)^2$.

Fix $b,z$ and abbreviate $D=D_b(z)$, $r=D/h_b$ and $\theta=h(z)/D\le2$. All
derivatives in the next estimates are taken at zero. Up to unitary maps we may take
$z=(s,0,\ldots,0)$ with $0\le s<1$, and
\[
 A_z(Z)=\left(\frac{s+Z_1}{1+sZ_1},\frac{\sqrt{1-s^2}\,Z'}{1+sZ_1}\right).
\]
For $1\le j\le4$, the derivatives of $A_z$ are $O(\sqrt{h(z)})$ in operator norm,
and their scalar products with $b$ are $O(\sqrt{h(z)D})$. In fact the derivatives of the
first component are $O(h(z))$ and the transverse part of $b$ has length at most
$|b-z|\le\sqrt{2D}$. Also $J_b^*b=0$, so $|J_b^*z|\le\sqrt{2D}$. Consequently
\[
 \frac{\|D^j(s_b\circ A_z)(0)\|}{r}\le C\sqrt\theta,\qquad
 \frac{\|D^j(J_b^*A_z)(0)\|}{\sqrt{h_b}}\le C\sqrt r\sqrt\theta.
\]
Here $D^j$ denotes differentiation. By the product and chain rules and \eqref{eq:II.21},
\begin{equation}\label{eq:II.23}
 |P_b(z)|\le CA(r),\qquad
 \|D^j(P_b\circ A_z)(0)\|\le CA(r)\sqrt\theta\qquad(1\le j\le4).
\end{equation}
In particular all arguments of $U$ stay in a fixed ball.

When no derivative falls on $\chi$, a mixed derivative involves a mixed derivative of
$U$ and at least two differentiated factors from $P_b\circ A_z$ and its conjugate.
Lemma~\ref{thm:II.2} and \eqref{eq:II.23} bound such a term by $CA(r)^4\theta$. On
the transition $L\le r\le2L$, write the cutoff as the composition of $\chi(|\cdot|)$
with the holomorphic function $s_b\circ A_z/L$, whose value has modulus between one
and two. A derivative of positive order of the cutoff is $O(\sqrt\theta)$, and a mixed
one is $O(\theta)$ since both a holomorphic and a conjugate derivative occur. If a pure
derivative falls on the cutoff, the other type must occur on $U(P_b)$. Thus all terms
differentiating $\chi$ are bounded by $CTA(r)^4\theta$. By \eqref{eq:II.22} the contribution
of $u_b$ is zero off $Q_b$ and otherwise at most
\begin{equation}\label{eq:II.24}
 C\left(\frac{h_b}{D_b(z)}\right)^4\frac{h(z)}{D_b(z)}.
\end{equation}

If some $\mathcal I_j(z)$ is nonempty, take the largest such depth. There
$D_b(z)\ge h(z)/2$, so \eqref{eq:II.17} with $S=h(z)$ bounds the sum of
\eqref{eq:II.24} by $C$. At each earlier positive depth let $c$ be the unique vertex
there with $z\in W_c$. All $b\in\mathcal I_j(z)$ at this depth lie in $V_a$, where
$a$ is the parent of $c$. By \eqref{eq:II.16}, $D_b(z)\ge |z-b|^2/2\ge h_c/8$, also for
$b=c$. Now \eqref{eq:II.17} bounds this depth's contribution by $Ch(z)/h_c$. The vertices
$c$ form a chain with successive heights at most $\lambda$ times the preceding ones.
If $c'$ is the last of them, $h(z)\le2D_{c'}(z)\le8h_{c'}$. Hence
$\sum_c h(z)/h_c\le8/(1-\lambda)$, as required.
\end{proof}

\subsubsection{Restriction to the affine disks}\label{sec:II.3.2}
We approximate the restriction of $u$ to each disk through $a$ by a harmonic polynomial
whose quartic term is $\Re(\zeta^4m(x))$. More precisely, we prove
\begin{equation}\label{eq:II.25}
 \begin{aligned}
 u(a+\sqrt{h_a}\,\zeta J_a x)
   &=u(a)+\Re\big(\zeta\ell_a(x)+\zeta^4m(x)\big)+R_a(\zeta,x),\\
 |R_a(\zeta,x)|&\le C(1+T\lambda)\qquad(x\in\mathcal A\cup\mathcal B,\ |\zeta|<1).
 \end{aligned}
\end{equation}
The same form $\ell_a$ must work for all the indicated directions. We separate the terms
according to depth and take the differential of the entire sum over the earlier generations
at $a$.

\begin{proof}[Proof of Proposition~\ref{thm:II.8}]
On the root disk $J_b^*z=0$ for each first generation $b$ by \eqref{eq:II.10}. No
$W_b$ of that generation meets $V_0$, by \eqref{eq:II.16}. Thus $u=0$ there.

For a nonroot vertex $a$ with parent $a'$, set $z=a+\sqrt{h_a}\,\zeta J_a x$. We
have $z\in V_a$, $s_a(z)=1$ and $P_a(z)=\zeta x$. Hence $u_a(z)=U(\zeta x)$ gives
the quartic term in \eqref{eq:II.25} by \eqref{eq:II.6}.

First consider all the later generations. If $z\in W_c$ for a sibling $c\ne a$, then
by \eqref{eq:II.16}
\[
 \tfrac12\sqrt{h_c}\le\dist(z,V_{a'})=|\zeta|\sqrt{h_a}\le2\sqrt{h_c}.
\]
Since $h(z)\le8h_c$ and $h_a=h(z)+|\zeta|^2h_a$, we get $h_c\le4h_a$ and $h_a\le12h_c$.
The estimate $D_c(a)\le3(4h_c+h_a)$ now gives $E_c\perp E_a$ by \eqref{eq:II.12}.
Hence $z\perp E_c$, contradicting \eqref{eq:II.15} at $c$, since the $E_c$ component
of $v$ is larger than the error. As $z\in Q_a$, Lemma~\ref{thm:II.5} implies that
every vertex $b$ at the next depth with $z\in Q_b$ is a child of $a$. For each
such $b$, $J_b^*z=0$ and $W_b$ misses $V_a$. This proves that all deeper terms vanish.

Next, for a sibling $b\ne a$ with $z\in Q_b$, we have
\[
 2D_b(z)\ge h(z)+|z-b|^2\ge h_a,\qquad h_b\ge h_a/(4L),
\]
since $a,b\in V_{a'}$ and $z-a\perp V_{a'}$. If $h_b\le Th_a$, then $4L<T$ and
\eqref{eq:II.14} give both conditions in \eqref{eq:II.12}, so $J_b^*z=0$. If $h_b>Th_a$,
use $J_b^*a=0$ to get $|J_b^*z|\le\sqrt{h_a}$. Since $|\Phi(s)|\le C/|s|$ for
$|s|\ge1/2$ in the right half-plane, Lemma~\ref{thm:II.2} gives
\[
 |u_b(z)|\le CT\left(\frac{h_a}{h_b}\right)^2\left(\frac{h_b}{D_b(z)}\right)^4.
\]
The first assertion of Lemma~\ref{thm:II.6} and geometric summation over heights
$H>Th_a$ bound the sum by $C/T$. All siblings contribute zero at $a$.

At an earlier positive depth let $c$ be the ancestor of $a$ there. Throughout the disk
$z\in W_c$ by nesting. As in the proof of Proposition~\ref{thm:II.7}, $D_b(z)\ge h_c/8$
for the siblings of $c$ and for $c$ itself. Write $\xi=J_a x$. Since $\xi\perp a$ and
$h_a\le\lambda h_c$,
\[
 |\ang{\sqrt{h_a}\,\xi,b}|\le\sqrt{h_a}(|b-z|+|z-a|)\le C\sqrt{h_aD_b(z)}.
\]
In the parameter $\zeta$ both $s_b(z)$ and $J_b^*z$ are affine. For $j=1,2$ the
calculation of \eqref{eq:II.23} therefore gives
\[
 \|D_\zeta^j P_b(z)\|\le CA(r_b(z))\left(\frac{h_a}{D_b(z)}\right)^{j/2}.
\]
The extra power for $j=2$ follows because each differentiation of the affine maps must
be of first order. The cutoff satisfies the same derivative estimates without $A(r_b(z))$.
Using the bounds even for pure derivatives in Lemma~\ref{thm:II.2} and \eqref{eq:II.22},
we get on $Q_b$ the real Hessian bound
\[
 \|D_\zeta^2u_b(z)\|\le CT\left(\frac{h_b}{D_b(z)}\right)^4\frac{h_a}{D_b(z)}.
\]
By \eqref{eq:II.17} the sum at this depth is at most $CTh_a/h_c$. All earlier depths
together contribute at most $CT\lambda/(1-\lambda)$. Apply Taylor's formula along the
segment from $0$ to $\zeta$ to the sum over these depths. Its value at zero is $u(a)$.
Its linear term is the real part of $\zeta\ell_a(x)$ since it comes from one real
differential at $a$ restricted to $\sqrt{h_a}J_a\C^d$. This proves \eqref{eq:II.25}.
\end{proof}

\subsubsection{Vanishing on the root disk}\label{sec:II.3.3}
Let $f$ be holomorphic on $\B^q$ and assume
\begin{equation}\label{eq:II.26}
 \sup_{z\in\B^q}\sqrt{h(z)}\,e^{-\eps u(z)}|f(z)|<\infty.
\end{equation}
We prove that $f(\zeta p)=0$ on $\D$ by showing first that the supremum in
\eqref{eq:II.26} over the nonroot vertices is zero. Sampling at the children bounds
a fourth Taylor coefficient by $C/\sqrt\lambda$ times this supremum. Subtracting the
two averages then divides this bound by a factor of order $\eps T$.

\begin{proof}[Proof of Proposition~\ref{thm:II.9}]
Let $M$ denote the supremum in \eqref{eq:II.26} restricted to the nonroot vertices.
For each such vertex $a$ and $x\in\mathcal A\cup\mathcal B$ put
\[
 G_x(\zeta)=\sqrt{h_a}\,e^{-\eps u(a)}f(a+\sqrt{h_a}\,\zeta J_a x)
 \exp\big(-\eps(\zeta\ell_a(x)+\zeta^4m(x))\big).
\]
By \eqref{eq:II.25} the absolute error in the real exponent is bounded by a constant times
\begin{equation}\label{eq:II.27}
 \eps(1+T\lambda)=M_*\left(\frac{\sqrt L}{T}+\frac{c_*}{\sqrt L}\right)
 \longrightarrow0
\end{equation}
for each fixed $M_*$. Since $h(a+\sqrt{h_a}\,\zeta J_a x)=h_a h(\zeta)$, for $d$
sufficiently large the quantity $\sqrt{h(\zeta)}\,|G_x(\zeta)|$ is bounded throughout
$\D$ by twice the supremum in \eqref{eq:II.26}. On $S_\lambda$ it is at most $2M$,
since each sample is a child of $a$. Lemma~\ref{thm:II.3} and Cauchy's estimate on the
half disk give
\[
 |[\zeta^4]G_x|\le C\lambda^{-1/2}M.
\]

The function
\[
 y\longmapsto\sqrt{h_a}\,e^{-\eps u(a)}f(a+\sqrt{h_a}J_a y)e^{-\eps\ell_a(y)}
\]
is a single holomorphic germ at zero in $\C^d$. Let $P_a^{[4]}$ be its fourth
homogeneous term. On the line $y=\zeta x$, multiplication by $\exp(-\eps\zeta^4m(x))$
gives
\begin{equation}\label{eq:II.28}
 [\zeta^4]G_x=P_a^{[4]}(x)-\eps m(x)\sqrt{h_a}\,e^{-\eps u(a)}f(a).
\end{equation}
Subtract the averages of \eqref{eq:II.28} over $\mathcal A$ and $\mathcal B$. The first
term on the right cancels by \eqref{eq:II.2}. Using \eqref{eq:II.6}, we obtain
\begin{equation}\label{eq:II.29}
 \sqrt{h_a}\,e^{-\eps u(a)}|f(a)|
 \le\frac{C}{\eps T\sqrt\lambda}M=\frac{C}{M_*\sqrt{c_*}}M.
\end{equation}
The constant is independent of $M_*$ once the error in the exponent is at most $\log2$.
Choose $M_*$ so that $C/(M_*\sqrt{c_*})$ is smaller than $1/2$, then take $d$ sufficiently
large for \eqref{eq:II.27} and the preceding estimates. Taking the supremum gives $M=0$.
In particular $f$ vanishes on the first generation. On the root disk $u=0$, so
Lemma~\ref{thm:II.3} with $\rho=\rho_0$ gives the assertion. The possibly large
constant in this final application multiplies zero.
\end{proof}

\subsection{A Hartogs metric close to the ball metric}\label{sec:II.4}

We now use the weight of Section~\ref{sec:II.3} to change the radius of a one-dimensional
fiber over $\B^q$. We show that the resulting metric has real sectional curvatures within
$C\eps$ of the interval $[-2,-1/2]$, uniformly in the dimension and up to the boundary
of each fiber.

Put $\psi=-\log h$ and $\phi=\psi+2\eps u$ on $\B^q$. As in \cite{ref6}, consider the potential
\begin{equation}\label{eq:II.30}
  K(z,w)=\psi(z)-\log(1-t),\qquad
  t=e^{\phi(z)}|w|^2<1,\qquad (z,w)\in\B^q\times\C.
\end{equation}
We use the normalization of Section~\ref{sec:I.2} and rescale at the end of the proof
of Theorem~\ref{thm:C}.

\begin{proposition}\label{thm:II.10}
For sufficiently large $d$, the potential \eqref{eq:II.30} defines a K\"ahler metric
$\widetilde g$ satisfying
\begin{equation}\label{eq:II.31}
  -2-C\eps\le K_{\widetilde g}(\Pi)\le-1/2+C\eps
\end{equation}
on every real two-plane $\Pi$. The constant is independent of $q,d,\rho_0$ and the
fiber height $t$.
\end{proposition}

\noindent\emph{Idea of the proof.}
A holomorphic change of fiber coordinate removes the first and the pure second derivatives
of $\phi$ at the point of calculation. The remaining derivatives are controlled by
Proposition~\ref{thm:II.7}. We compute the curvature in a frame adapted to the fiber and
estimate each contraction by fixing the arguments of the tensors before taking the norm
of a covector. This keeps the estimates independent of $q$.

\begin{proof}
Use a ball automorphism to center the base coordinate at the point in question. The
pullback of $\psi$ differs from the centered ball potential by a pluriharmonic function.
Denote the Levi matrices of $\psi,\phi$ by $G,H_0$, respectively. Use subscripts $3,4$
for derivatives of types $(2,1)$ and $(2,2)$. For a Hermitian form $P$ put
\[
  (SP)_{i\bar j k\bar l}=P_{i\bar j}P_{k\bar l}+P_{i\bar l}P_{k\bar j}.
\]
At the center, Proposition~\ref{thm:II.7} gives
\begin{equation}\label{eq:II.32}
 \begin{aligned}
  (G,\psi_3,\psi_4)&=(I,0,SI),\\
  (H_0,\phi_3,\phi_4)&=(I+O(\eps),O(\eps),SI+O(\eps)).
 \end{aligned}
\end{equation}
These are bounds in multilinear operator norm. In particular $H_0>0$ for sufficiently
large $d$.

Write $x=t/(1-t)$, $v=x(1+x)$ and $H=G+xH_0$. For $w\ne0$ take a local logarithm
$\xi=\log w$. Differentiation of \eqref{eq:II.30} gives the Hermitian form
\begin{equation}\label{eq:II.33}
  H+v|d\xi+\partial\phi|^2=H+\frac{e^\phi}{(1-t)^2}|dw+w\partial\phi|^2.
\end{equation}
The right side is positive also at $w=0$. The change $\xi\mapsto\xi+b(z)$,
$\phi\mapsto\phi-2\Re b$ with $b$ holomorphic allows us to arrange $\phi_i=\phi_{ik}=0$
at the center and leaves \eqref{eq:II.32} unchanged. Use index $0$ for the unit vertical
vector $v^{-1/2}\partial_\xi$ and put $B_{ik\bar b}=x\phi_{ik\bar b}$.

We compute $C=-R$ as in Lemma~\ref{thm:I.4}. For $s=\xi+\bar\xi+\phi$ the first
four derivatives of $-\log(1-e^s)$ are $x,v,v(1+2x),v(1+2x)^2+2v^2$. Before vertical
normalization the third derivatives with two holomorphic indices are, up to symmetry,
\[
  K_{ik\bar b}=B_{ik\bar b},\qquad
  K_{i\xi\bar j}=v(H_0)_{i\bar j},\qquad K_{\xi\xi\bar\xi}=v(1+2x),
\]
with the others zero. The contributing fourth derivatives with four, three and two
horizontal indices, respectively, are
\begin{align*}
  (K_{ik\bar j\bar l})&=SI+x\phi_4+vSH_0,\\
  K_{ik\bar j\bar\xi}&=v\phi_{ik\bar j},\qquad
  K_{i\xi\bar j\bar\xi}=v(1+2x)(H_0)_{i\bar j}.
\end{align*}
Contracting the third derivatives with the inverse metric and then normalizing the
vertical vector gives
\begin{equation}\label{eq:II.34}
 \begin{aligned}
  C_{\mathrm{hor}}&=SI+x\phi_4+vSH_0-BH^{-1}B^*,\\
  C_{i\bar j k\bar0}
    &=\sqrt v\,\left(\phi_{ik\bar j}
       -\sum_{a,b}B_{ik\bar b}H^{a\bar b}(H_0)_{a\bar j}\right),\\
  C_{i\bar j 0\bar0}
    &=\big((1+2x)H_0-vH_0H^{-1}H_0\big)_{i\bar j},\\
  C_{i\bar0 k\bar0}&=C_{i\bar0 0\bar0}=0,\qquad C_{0\bar0 0\bar0}=2.
 \end{aligned}
\end{equation}
Here $C_{\mathrm{hor}}$ is the restriction to horizontal vectors, and $BH^{-1}B^*$
pairs the last covector slots using $H^{-1}$.

Uniformly in $x\ge0$ we have $H^{-1}=(1+x)^{-1}(I+O(\eps))$. Fixing two unit
horizontal arguments of $B$ gives a covector of norm at most $Cx\eps$. Thus
$\|BH^{-1}B^*\|\le Cx^2\eps^2/(1+x)$, with no dimension factor. Using
$1+x+v=(1+x)^2$ and $v/(1+x)=x$ in \eqref{eq:II.34} gives
\begin{align*}
  \|C_{\mathrm{hor}}-(1+x)^2SI\|&\le C\eps(1+x)^2,\\
  \|(C_{i\bar j 0\bar0})-(1+x)I\|&\le C\eps(1+x),\\
  \|(C_{i\bar j k\bar0})\|&\le C\eps\sqrt v.
\end{align*}
Indeed on an eigenspace of $H_0$ with eigenvalue $y>0$ the second estimate follows from
\[
  \frac{(1+2x)y-vy^2/(1+xy)}{1+x}-1=(y-1)\frac{1+x+x^2y}{(1+x)(1+xy)}.
\]
The fraction multiplying $y-1$ is at most one. For the third estimate use
$x\|H^{-1}\|\le C$ in the second line of \eqref{eq:II.34}.

Rescale each horizontal vector by $(1+x)^{-1/2}$. Since $\sqrt v/(1+x)^{3/2}\le1$,
all errors are now $O(\eps)$. The metric in this frame is $I+O(\eps)$, so passing
to a unitary frame costs another $O(\eps)$ in operator norm. To recover the full tensor
we expand each of four arguments into its horizontal and vertical parts. This gives
$C=SI+O(\eps)$ on the full space with a numerical constant.

For real orthonormal vectors with holomorphic parts $Z,T'$ in this unitary frame,
\eqref{eq:I.18} gives
\[
  -K_{\widetilde g}(\Pi)=2\big(C(Z,\bar Z,T',\overline{T'})
    -\Re C(Z,\overline{T'},Z,\overline{T'})\big).
\]
For $SI$ the right side is $1/2+6(\Im\ang{Z,T'})^2\in[1/2,2]$, since
$|Z|^2=|T'|^2=1/2$ and $\Re\ang{Z,T'}=0$. The operator norm error gives
\eqref{eq:II.31} for $w\ne0$. The metric is smooth and positive at $w=0$, so the
bounds extend there by continuity.
\end{proof}

\subsection{The metric and its bounded holomorphic functions}\label{sec:II.5}

We use Proposition~\ref{thm:II.9} in countably many hyperplanes of one ball to show
that all homogeneous terms of positive degree in the Taylor expansion of a bounded
holomorphic function vanish. We will obtain, for each sufficiently large $n$, a
complete K\"ahler manifold $(X^n,J,g)$ diffeomorphic to the real open $2n$-ball with
\[
  -4-C\frac{\log\log n}{\log n}\le K_g(\Pi)\le-1,\qquad H^\infty(X)=\C.
\]

\noindent\emph{Idea of the proof.}
We first select lines and normal directions which determine homogeneous polynomials.
We then change the complex coordinates near the boundary circles of these lines.
The changes will be disjoint, so the local curvature estimate in
Proposition~\ref{thm:II.10} applies everywhere. For each selected hyperplane we will
retain a holomorphic neighborhood of its entire unit ball in which we can estimate
the normal derivative by Cauchy's inequality.

\subsubsection{Directions determining the Taylor coefficients}\label{sec:II.5.1}
We need the normal derivatives along our lines to determine every homogeneous
polynomial of positive degree. At the same time each hyperplane must stay a positive
distance from the changes made near all the other lines. For a unit vector $v\in\C^n$
write $H_v=v^\perp$.

\begin{lemma}\label{thm:II.11}
For $n\ge2$ there are orthogonal unit pairs $(p_j,v_j)$ in $\C^n$ and radii
$a_j\downarrow0$ with the following properties.
\begin{enumerate}
\item The closed Euclidean $a_j$-neighborhoods $N_j$ of $\Gamma_{p_j}$ are pairwise
disjoint. For each $j$ the distance of $H_{v_j}$ from $\bigcup_{i\ne j}N_i$ is positive.
\item If a homogeneous holomorphic polynomial $P$ of positive degree satisfies
$dP_{p_j}(v_j)=0$ for all $j$, then $P=0$.
\end{enumerate}
\end{lemma}

For any fixed degree, full rank is an open dense condition on a suitable finite
collection of pairs. We choose such collections converging to one pair. Avoiding
its line and hyperplane at every finite stage will give the required distances.

\begin{proof}
In a fixed positive degree, the functionals $P\mapsto dP_p(v)$ over all orthogonal
unit pairs have common kernel zero. Indeed, if they all vanish on $P$, homogeneity
implies that $dP_z$ annihilates $z^\perp$ for every $z\ne0$. Thus for $i\ne k$,
$\bar z_kP_{z_i}=\bar z_iP_{z_k}$. Differentiating in $\bar z_k$ gives $P_{z_i}=0$.
This proves the claim since $n\ge2$.

Choose as many functionals as the dimension of this polynomial space so that
their matrix in a basis is invertible. The squared modulus of its determinant
is real analytic on the product of the spaces of orthogonal unit pairs. Each
pair space is a connected unitary orbit. Thus the full rank condition is open and dense.

Fix a limit pair $(p_\infty,v_\infty)$. For each degree in increasing order, choose a
finite collection of full rank in successively smaller neighborhoods shrinking to the
limit pair. Require also that the projective lines $[p_i]$ be distinct and that
$\ang{p_i,v_j}\ne0$ for $i\ne j$, including the limit pair and all earlier pairs.
At each stage these requirements remove only finitely many proper real analytic
subsets. Enumerating the collections gives the required sequence of functionals.

For fixed $i$, convergence to the limit pair gives
\[
  \inf_{j\ne i}\dist(\Gamma_{p_i},\Gamma_{p_j})>0,\qquad
  \inf_{j\ne i}|\ang{p_i,v_j}|>0.
\]
Choose $a_i$ smaller than a quarter of each infimum, less than $1/4$, and decreasing
to zero. This gives disjointness. For fixed $j$ we also have
$\inf_{i\ne j}|\ang{p_i,v_j}|>0$ by convergence of $p_i$. Since
$\dist(\Gamma_{p_i},H_{v_j})=|\ang{p_i,v_j}|$, subtracting $a_i$ leaves at least
three quarters of this last lower bound.
\end{proof}

\subsubsection{The complex structure and the complete metric}\label{sec:II.5.2}
We construct a complex structure on the smooth unit ball for which
$K(Z)=-\log(1-|Z|^2)$ defines a complete K\"ahler metric $\widetilde g$ satisfying
\eqref{eq:II.31}. In each of the disjoint regions from Lemma~\ref{thm:II.11}, a
change of the fiber coordinate will put $K$ in the form \eqref{eq:II.30}. The same
potential will give a proper exhaustion with bounded differential.

Take $d$ to be the largest power of two at most $\sqrt n$. Then $T\asymp\log n$
and the right side of \eqref{eq:II.13} is $O(\sqrt n\log n\,(\log\log n)^3)=o(n)$.
Thus $q=n-1$ suffices for all the trees below. Fix $M_*$ as in
Proposition~\ref{thm:II.9} and take $n$ large enough for all the preceding estimates.

In the smooth unit ball in $\C^n$ decompose $Z=z+w_{\mathrm{old}}v_j$, $z\in H_{v_j}$,
for each pair in Lemma~\ref{thm:II.11}. Choose $0<b_j<a_j^2/4$ and construct the
weight $u_j$ of \eqref{eq:II.19} on the full base ball in $H_{v_j}$ with root
direction $p_j$. By \eqref{eq:II.20} we can choose the initial $\rho_0$ so small
that the support lies in $\dist(z,\Gamma_{p_j})<b_j/2$. The preceding bounds are
uniform in this choice.

On the open region $\mathcal U_j$ given by $\dist(z,\Gamma_{p_j})<b_j$ in the
smooth ball, declare the complex coordinates to be
\begin{equation}\label{eq:II.35}
  (z,w),\qquad w=e^{-\eps u_j(z)}w_{\mathrm{old}}.
\end{equation}
This is a smooth positive rescaling of the fiber with open image. On the relative
closure of $\mathcal U_j$,
\[
  \dist(Z,\Gamma_{p_j})^2=1+|Z|^2-2|\ang{z,p_j}|<2b_j<a_j^2.
\]
Thus these closures lie in the disjoint $N_j$ and are locally finite in the open
ball since $a_j\to0$. On the complement of the union of the smaller closed regions
with base distance at most $b_j/2$, use the original complex coordinates. The changes
of chart on the overlaps are the fixed unitary identifications since $u_j=0$ there.
This defines an integrable complex structure.

The single function $K(Z)=-\log(1-|Z|^2)$ has expression \eqref{eq:II.30} on
$\mathcal U_j$, since $e^{\psi+2\eps u_j}|w|^2=e^\psi|w_{\mathrm{old}}|^2$. It
defines a K\"ahler metric $\widetilde g$ satisfying \eqref{eq:II.31} everywhere by
Proposition~\ref{thm:II.10}. In the coframe of \eqref{eq:II.33},
$\partial K=\partial\psi+x(d\xi+\partial\phi)$. Hence
\begin{equation}\label{eq:II.36}
  |\partial K|^2_{\widetilde g}=|\partial\psi|^2_H+\frac{x^2}{v}
  \le|\partial\psi|^2_G+1=|z|^2+1\le2.
\end{equation}
Here $H\ge G$ and $x^2/v=t$ extends to zero. The bound holds also in the unchanged
region. Since $K$ is a proper exhaustion with bounded real differential, the metric
is complete.

\subsubsection{Vanishing of the homogeneous terms of positive degree}\label{sec:II.5.3}
We finish the proof by showing that every bounded holomorphic function $F$ is constant.
For each $j$ we will find a holomorphic map from a neighborhood of the zero section
over $H_{v_j}\cap\B^n$ whose fiber radius gives exactly the weight in \eqref{eq:II.26}.
Proposition~\ref{thm:II.9} will then force the derivative in direction $v_j$ to vanish
along the line $\C p_j$ near zero.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:C}]
Let $F\in H^\infty(X)$. Fix $j$ and choose $c_j\in(0,1)$ less than the distance
of $H_{v_j}$ from $\bigcup_{i\ne j}N_i$. Consider
\begin{equation}\label{eq:II.37}
 \begin{gathered}
  \iota_j(z,w)=z+e^{\eps u_j(z)}w v_j,\\
  z\in H_{v_j},\qquad |z|<1,\qquad |w|<c_j\sqrt{h(z)}\,e^{-\eps u_j(z)}.
 \end{gathered}
\end{equation}
The image lies in the ball and has distance less than $c_j$ from $H_{v_j}$, so it
misses all other modified regions. Over the part mapping to $\mathcal U_j$ this
is the inverse of \eqref{eq:II.35}. Elsewhere it is ordinary inclusion in the chosen
frame, with agreement on the open overlap. Thus $\iota_j$ is holomorphic over the
entire base ball.

The function $f_j(z)=\partial_w(F\circ\iota_j)(z,0)$ is holomorphic. Cauchy's estimate gives
\[
  \sqrt{h(z)}\,e^{-\eps u_j(z)}|f_j(z)|\le c_j^{-1}\|F\|_\infty.
\]
We use this bound separately for each $j$, so $c_j$ may tend to zero.
Proposition~\ref{thm:II.9} gives $f_j(\zeta p_j)=0$ throughout $\D$. In the unchanged
neighborhood of zero this implies $\partial_{v_j}F(\zeta p_j)=0$ for small $\zeta$.
Expand $F=\sum_{k\ge0}F_k$ there in homogeneous terms. The coefficient of $\zeta^{k-1}$
in this derivative is $d(F_k)_{p_j}(v_j)$, so Lemma~\ref{thm:II.11} gives $F_k=0$
for every $k\ge1$. The identity theorem proves $H^\infty(X)=\C$.

Finally, let $C_0$ be the constant in \eqref{eq:II.31}. Put
$g=(1/2-C_0\eps)\widetilde g$ for $n$ sufficiently large. Then
\[
  -\frac{2+C_0\eps}{1/2-C_0\eps}\le K_g\le-1,\qquad
  \frac{2+C_0\eps}{1/2-C_0\eps}-4
    =\frac{5C_0\eps}{1/2-C_0\eps}\le C\frac{\log\log n}{\log n}
\]
by \eqref{eq:II.1} and $T\asymp\log n$. This proves \eqref{eq:1.3}.
\end{proof}

\clearpage
\begin{remark}
For the qualitative conclusion one can also take $\Phi(s)=s^{-32}$ in \eqref{eq:II.18},
with $L=T^{1/8}$, $\lambda=T^{-3/2}$ and $\eps=T^{-1/8}$. Indeed $L\lambda\to0$ and
eventually $4L<T$. The bound \eqref{eq:II.23} now holds with $A(r)=r^{1/2-32}$, since
$|s^j\Phi^{(j)}(s)|\le C_j r^{-32}$. Then $A(r)^4=r^{-126}$ satisfies \eqref{eq:II.22},
and $|\Phi(s)|\le C/r$ on $r\ge1/2$. The error in \eqref{eq:II.25} is bounded since
$T\lambda\to0$. The factor $C/(\eps T\sqrt\lambda)$ in \eqref{eq:II.29} is now
$CT^{-1/8}$. The same dimension choice gives examples with $b/a\le4+C(\log n)^{-1/8}$.
\end{remark}

\section*{Acknowledgments}
The second and third authors were supported by the National Key Research and Development
Program of China (No.~2022YFA1005500), the National Natural Science Foundation of China
(Grant Nos.~12125105 and 12071140), the New Cornerstone Science Foundation through the
New Cornerstone Investigator Program, the Xplorer Prize, and the Science and Technology
Commission of Shanghai Municipality (No.~22DZ2229014).

\bigskip
\begingroup
\small
\contact{Jiwei Dai}{jiweidaimath@gmail.com}
\contact{Wenshuai Jiang}{wsjiang@zju.edu.cn}
\contact{Gang Liu}{gliu@math.ecnu.edu.cn}
\contact{Yincheng Yi}{yiyincheng@outlook.com}
\endgroup
\end{document}